\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[hmargin=1.04in,top=0.94in,bottom=1in]{geometry}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{calc}
\usepackage{enumitem}
\definecolor{ink}{HTML}{184D63}
\definecolor{dualc}{HTML}{B4472E}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,pdftitle={Near-critical percolation and the minimal spanning tree on the square lattice},pdfauthor={Yan Ru Pei},pdfkeywords={near-critical percolation, dynamical percolation, minimal spanning tree, scaling limit, square lattice, pivotal measure, conformal loop ensemble}}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\Tr}{\mathbb T}
\newcommand{\1}{\mathbf 1}
\newcommand{\cH}{\mathcal H}
\newcommand{\cQ}{\mathcal Q}
\newcommand{\cU}{\mathcal U}
\newcommand{\cB}{\mathcal B}
\newcommand{\cA}{\mathcal A}
\newcommand{\cK}{\mathcal K}
\newcommand{\cT}{\mathcal T}
\newcommand{\cM}{\mathcal M}
\newcommand{\cG}{\mathcal G}
\newcommand{\cR}{\mathcal R}
\newcommand{\cW}{\mathcal W}
\newcommand{\cE}{\mathcal E}
\newcommand{\sB}{B}
\newcommand{\Oo}{\mathsf O}
\newcommand{\Cc}{\mathsf C}
\newcommand{\rr}{\mathrm r}
\newcommand{\re}{\rr_\eta}
\newcommand{\Sk}{\mathrm{Sk}}
\newcommand{\MST}{\mathrm{MST}}
\newcommand{\MSF}{\mathrm{MSF}}
\newcommand{\Conn}{\mathrm{Conn}}
\newcommand{\Gr}{\mathrm{Gr}}
\newcommand{\Cardy}{\mathrm{Cardy}}
\newcommand{\eps}{\varepsilon}
\newcommand{\lra}{\leftrightarrow}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\inte}{int}
\DeclareMathOperator{\area}{area}
\newcommand{\cl}[1]{\overline{#1}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\setlist{itemsep=1.5pt,topsep=3pt,parsep=0pt}
\tikzset{every picture/.append style={line width=0.6pt}}
\title{\bfseries Near-critical percolation and\\ the minimal spanning tree on the square lattice}
\author{Yan Ru Pei\\[2pt]\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}}
\date{December 23, 2026\\[3pt]\small\url{https://doi.org/10.5281/zenodo.25566933}}
\begin{document}
\maketitle
\begin{abstract}
We prove scaling limits for bond percolation on the square lattice near its critical point. The near-critical ensemble, in which the edge probability moves through the critical window, and critical dynamical percolation both converge, as processes in the space of quad crossings. The limits are those which Garban, Pete and Schramm constructed for site percolation on the triangular lattice, with the parameter and the time multiplied by an explicit constant, the ratio \(\sqrt3\) of the numbers of edges and sites per unit area. The minimal spanning tree of the square lattice with independent uniform labels converges to the same limit as the one on the triangular lattice, and here no constant appears. Garban, Pete and Schramm expected such results once the critical scaling limit is known on the square lattice. For that we take as given a theorem on the interface loops of critical percolation in the plane, from a recent preprint of OpenAI. It is not yet refereed, and a public audit disputes its proof. From this theorem we derive the convergence of all quad crossings and of the measures that count pivotal edges. The passage to the critical window then uses estimates at the critical point only. Along the way we add a missing case to the proof of Garban, Pete and Schramm for the minimal spanning tree on the triangular lattice. Their theorem stands.
\end{abstract}

\section{Introduction}

\subsection{Results}\label{sec:results}

Declare each edge of the lattice \(\eta\Z^2\) open with probability \(p\), independently. This is bond percolation, and it is critical at \(p=\frac12\) \cite{Kesten80}. When \(p\) moves away from \(\frac12\) at the right speed as \(\eta\to0\), large clusters change by an amount of order one, and one sees a nontrivial family of random configurations. We identify its limit, and the limits of two related objects, by comparison with critical site percolation on the triangular lattice \(\eta\Tr\), where these limits were constructed by Garban, Pete and Schramm \cite{GPSpiv,GPSnc,GPSmst}. An \emph{element} is a site of \(\eta\Tr\) or an edge of \(\eta\Z^2\).

\paragraph{The rate.} An element matters at a macroscopic scale if four arms of alternating colours lead from it to a macroscopic distance. For an element \(e\) and a configuration \(\omega\), let \(Z_\omega(e)\) be the largest \(d\) such that \(\omega\) has four such arms from \(e\) to \(\partial\sB(e,d)\), where \(\sB(e,d)\) is the square with centre \(e\) and side \(2d\). On \(\Z^2\) this means that the two endpoints of \(e\) have open arms to \(\partial\sB(e,d)\) which belong to different open clusters of \(\sB(e,d)\setminus\{e\}\). Then the two ends of the dual edge have closed arms. On \(\Tr\) it is the same with two open neighbours of the site \(e\). \(Z_\omega(e)\) does not depend on the state of \(e\). At criticality let
\begin{equation}\label{eq:rate}
 \alpha_4(\eta,1)=\Prob(Z(e)\ge1),\qquad \re=\frac{\eta^2}{\alpha_4(\eta,1)} .
\end{equation}
So \(1/\re\) is the order of the number of important elements in a unit square, and a change of \(p\) by \(\re\) changes a number of order one of them. Each lattice has its own \(\re\).

\paragraph{The processes.} Give the elements independent labels \(U_e\), uniform on \([0,1]\). The \emph{near-critical ensemble} is
\[
 \omega^\lambda_\eta=\{e:U_e\le\tfrac12+\lambda\re\},\qquad\lambda\in\R .
\]
In \emph{dynamical percolation} \(\omega_\eta(0)\) is critical, and each element is refreshed at rate \(\re\) by a fair coin, independently of the others. \(\omega_\eta(t)\) is the configuration at time \(t\ge0\). We regard configurations as elements of the space \(\cH_D\) of Schramm and Smirnov \cite{SS}, which records the quads (topological rectangles) in \(D\) that are crossed by open paths. \(\Sk\) is the space of c\`adl\`ag paths in \(\cH_D\) with the Skorokhod metric. Precise definitions are in Section~\ref{sec:quadspace}.

\begin{theorem}\label{th:main}
Let \(D=(-M,M)^2\), let \(D_\Tr\) be the number of sites of \(\Tr\) per unit area at mesh \(1\), and let \(\kappa=2/D_\Tr\). For nearest-neighbour distance \(1\), \(\kappa=\sqrt3\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item On \(\eta\Tr\), \(\lambda\mapsto\omega^\lambda_\eta\) converges in law in \(\Sk(\R)\) to a process \(W\), and \(t\mapsto\omega_\eta(t)\) converges in law in \(\Sk([0,\infty))\) to a process \(W^{\mathrm{dyn}}\).
\item On \(\eta\Z^2\), \(\lambda\mapsto\omega^\lambda_\eta\) converges in law in \(\Sk(\R)\) to \(\lambda\mapsto W(\kappa\lambda)\), and \(t\mapsto\omega_\eta(t)\) converges in law in \(\Sk([0,\infty))\) to \(t\mapsto W^{\mathrm{dyn}}(\kappa t)\).
\item For each fixed \(\lambda\) or \(t\) the configuration \(\omega^\lambda_\eta\) or \(\omega_\eta(t)\) converges in law in \(\cH_D\) to the value of the limit process at \(\lambda\) or \(t\).
\end{enumerate}
\end{theorem}

Part (a) is the theorem of Garban, Pete and Schramm \cite[Theorems 1.4, 1.5, 1.8]{GPSnc}. We prove it again, since (b) needs that both limits are the same function of the same critical data. The constant \(\kappa\) is the ratio of the numbers of elements per unit area. If the triangular lattice is scaled to have one site per unit area, then \(\kappa=2\).

For the tree give the edges of \(\eta\Z^2\) independent uniform labels. \(\MST_\eta\) is the set of edges that do not have the largest label in any cycle. On \(\eta\Tr\) the sites carry the labels \(U_x\), the edge \(xy\) has the label \((U_x\vee U_y,U_x\wedge U_y)\) in lexicographic order, and \(\MST_\eta\) is defined in the same way. Almost surely \(\MST_\eta\) is a tree that contains all vertices. We use the space \((\Omega,d_\Omega)\) of essential spanning forests, introduced by Aizenman, Burchard, Newman and Wilson \cite{ABNW} and used in \cite{GPSmst}. It records, for each \(\ell\), all subtrees spanned by \(\ell\) points, up to uniformly small errors. See Section~\ref{sec:treespace}.

\begin{theorem}\label{th:tree}
\(\MST_\eta\) on \(\eta\Z^2\) and \(\MST_\eta\) on \(\eta\Tr\) converge in law in \((\Omega,d_\Omega)\) to the same limit.
\end{theorem}

On \(\eta\Tr\) this is \cite[Theorem~1.1]{GPSmst}. There is no constant in Theorem~\ref{th:tree}, because the tree depends on the order of the labels only.

The two theorems rest on two statements about critical percolation. Let \(\Gamma_\eta\) be the collection of all interface loops between open and closed clusters.

\begin{theorem}\label{th:quads}
On \(\eta\Z^2\) the critical configurations \(\omega^0_\eta\) converge in law in \(\cH_D\), for every bounded open set \(D\). The limit \(\omega_\infty\) has the same law as the limit on \(\eta\Tr\). More precisely, let \(\Gamma\) be the nested whole-plane \(\mathrm{CLE}_6\) and \(c\) a fair sign independent of \(\Gamma\). For each quad \(Q\) of a countable dense family there is a measurable function \(F_Q\), the same for both lattices, such that jointly for finitely many quads
\[
 (\Gamma_\eta,\1\{Q_1\text{ crossed}\},\dots,\1\{Q_p\text{ crossed}\})\longrightarrow(\Gamma,F_{Q_1}(\Gamma,c),\dots,F_{Q_p}(\Gamma,c))\quad\text{in law.}
\]
\end{theorem}

For an annulus \(A\) with horizontal and vertical sides and inside face \(\Delta\), an element \(e\in\Delta\) is \(A\)-\emph{important} if it has four alternating arms to the outer boundary of \(A\). Let
\[
 \mu^A_\eta=\re\sum_{e\in\Delta\ A\text{-important}}\delta_e
\]
for the critical configuration. On \(\eta\Tr\), Garban, Pete and Schramm proved that \((\omega^0_\eta,\mu^A_\eta)\) converges in law to \((\omega_\infty,\mu^A(\omega_\infty))\), where \(\mu^A\) is a measurable function of \(\omega_\infty\) \cite[Theorem~4.3]{GPSpiv}.

\begin{theorem}\label{th:pivotal}
On \(\eta\Z^2\), in every coupling with \(\omega^0_\eta\to\omega_\infty\) almost surely, \(\mu^A_\eta(\varphi)\to\kappa\,\mu^A(\omega_\infty)(\varphi)\) in \(L^2\) for every continuous \(\varphi\) on \(\cl\Delta\). Here \(D\) is a square that contains \(\cl A\cup\Delta\) in its interior.
\end{theorem}

\subsection{Background and credit}

Kesten \cite{Kesten87} found the size of the critical window and its relation to the four-arm probability. Garban, Pete and Schramm constructed the limits in the window from the critical scaling limit and a Poisson process on its pivotal points \cite{GPSpiv,GPSnc,GPSmst}, following a programme of Schramm and Smirnov and of Camia, Fontes and Newman \cite{CFN}. Their work is for the triangular lattice because there the critical scaling limit is known, by Smirnov \cite{Smirnov} and by Camia and Newman \cite{CN}.

They also said what should happen on the square lattice. In \cite{GPSpiv} (end of the introduction) they explain that along each subsequence of meshes for which critical percolation on \(\eta\Z^2\) converges, the pivotal measures, dynamical percolation and near-critical percolation converge as well. In \cite{GPSmst} (end of Section~1.3) they write that Cardy's formula on \(\eta\Z^2\) would imply the critical scaling limit and that one ``would also immediately get'' the same near-critical limit, and they say that this extends to the tree. So the results of this paper were expected, and the route from the critical limit to the window is theirs. We add the following.
\begin{itemize}
\item \emph{A written proof from one critical theorem.} The only input on \(\Z^2\) which was missing is the convergence of the critical loops. We take it from \cite{OAI}, whose status is discussed below. The passage from loops to quads and to pivotal measures on \(\Z^2\) is written out.
\item \emph{The constant.} When each lattice uses its own rate \(\re\), the limit on \(\eta\Z^2\) is the one on \(\eta\Tr\) up to the factor \(\kappa=2/D_\Tr\) in \(\lambda\) and in \(t\).
\item \emph{A shorter argument for the window.} In \cite{GPSnc} the limit is built through networks of mesoscopic connections and their stabilization. We read each crossing of a configuration in the window from finitely many connections of the critical configuration between small boxes (Lemma~\ref{le:graph}). As in \cite{GPSnc}, the bounds in the window follow from critical estimates (Lemma~\ref{le:stab}).
\item \emph{A repair.} One step in the proof of \cite[Lemma~4.6]{GPSmst} misses a case. We describe it in Section~\ref{sec:gap} and close it by a two-point estimate. The lemma and the theorems that use it stand.
\end{itemize}

The critical input is Theorem~1.1(ii) of the preprint \cite{OAI} for cluster weight \(q=1\): on \(\eta\Z^2\) the interface loops \(\Gamma_\eta\) of critical bond percolation converge in law to the nested whole-plane \(\mathrm{CLE}_6\). This preprint was produced with an AI system and has not been refereed. We take the theorem as given. From the same preprint we use two facts about the limit: each loop has a nonempty interior (Lemma~15.1), and the limit of Camia and Newman on \(\Tr\) is the same \(\mathrm{CLE}_6\) (end of Section~16.2). The proofs of these two facts do not use the estimate that is disputed below. We use neither rates of convergence nor the critical exponents in \cite{OAI}. An AI-assisted check of its proof, which took the published results used there for granted, found several points that need repairs, none of which in our view affects the theorem. The main ones are the proof of Lemma~14.1 there, which is circular in the order in which it is printed, and some steps in Section~9 which are not written out.

A public audit \cite{Jardine}, carried out with AI agents, concludes that the main theorem of \cite{OAI} is not established by the proof as written. The objection concerns the power saving in (9.7) of \cite{OAI} (Section~9.3 there, Section~7.3 in the numbering of the audit), which is used to estimate mixed second differences of a certain function. According to the audit, its derivation never uses the differences. The same argument would then also bound the function itself, which contradicts other statements of \cite{OAI}, so that some step would have to be false. We considered this objection, again with AI assistance, and do not agree with it. The function contains two insertions. Each of them is a sum over the position of a marked step on a lattice path which starts at a boundary point \(p\). After taking differences only finitely many positions remain, all far from \(p\), and the path from \(p\) to them carries a plain string. So an insertion then costs only a constant. For the function itself the number of positions is of the order of the inverse mesh size. In the copies which are reflected an odd number of times the text gives no bound for this sum, because there the rule for deforming the path holds only in the other winding expansion. So the argument, as written, does not give a power saving for the function itself. The point is disputed, and all results of this paper on \(\Z^2\) depend on it. Our check does not replace peer review. \emph{Change since version 1.} In this account of the audit a wrong statement about the point \(p\) in (9.7) is removed. The theorems and proofs are the same.

Two other preprints, by Tsai, Yam and Zhou \cite{TYZ} and by Zhou \cite{ZhouSLE}, claim that the critical exploration path on \(\Z^2\) converges to \(\mathrm{SLE}_6\). We have not assessed them and do not use them.

\subsection{How the proof goes}

\emph{From loops to quads} (Section~\ref{sec:quads}). Whether a polygonal quad is crossed is decided by the finitely many pieces of loops in it whose two end points are not close to each other along the boundary, together with the colours on their two sides. This is a deterministic fact at each mesh. These pieces converge, so the crossing converges to a function of the loops and one sign. The function does not depend on the lattice.

\emph{Pivotal measures} (Section~\ref{sec:pivotal}). We follow \cite{GPSpiv}: the number of important elements in a small square is replaced by a constant \(\beta\) times the indicator of a macroscopic four-arm event. On \(\Tr\) the proof uses a colour switch. On \(\Z^2\) it can be replaced by duality and a rotation by \(90^\circ\), as noted in \cite[Remark~3.5]{GPSpiv}. We rotate about the midpoint of an edge, which gives an exact symmetry. The computation also shows that the lattice enters only through the number of elements per unit area.

\emph{The window} (Sections \ref{sec:stab}--\ref{sec:window}). Only elements \(e\) with \(|U_e-\frac12|\le L\re\) change for \(|\lambda|\le L\). They are independent of the critical configuration and rare. This gives bounds, uniform over all configurations that can be reached by such changes, from the critical four-arm probability alone. Up to a small error only the changed elements of importance at least \(\eps\) in the critical configuration matter, and there are finitely many. Around each of them exactly two large critical clusters come close, and a crossing after the changes is a path in a finite graph whose edges are critical connections. By Theorem~\ref{th:quads} these connections converge, by Theorem~\ref{th:pivotal} the changed elements converge to a Poisson process, and only its intensity contains the lattice constant.

\emph{The tree} (Sections \ref{sec:tree}--\ref{sec:end}). For \(\lambda\) very negative the clusters of \(\omega^\lambda\) are small, and the tree is close to a tree on these clusters which uses only the important elements with labels between two levels. This finite tree is again a function of critical connections and of the order of the labels. Multiplying \(\lambda\) by \(\kappa\) does not change the order.

\subsection{Which known results are used}\label{sec:used}

Besides \cite{OAI} we use refereed results, listed in Section~\ref{sec:critical} (arm estimates at criticality), in Section~\ref{sec:quads} (the scaling limit on \(\Tr\) and the space \(\cH_D\)) and in Section~\ref{sec:pivotal} (statements of \cite{GPSpiv} for \(\Tr\)).

Near-critical estimates on \(\Z^2\) are often quoted from Kesten \cite{Kesten87}, or from Nolin's survey \cite{Nolin}, which is written for the triangular lattice and refers to \cite{Kesten87} for other lattices. We do not need them on \(\Z^2\). The two facts of this kind that we use are proved here: the one-arm bound in the window follows from critical estimates (Lemma~\ref{le:onearm}), and the fact that crossings become likely as \(\lambda\to\infty\) follows from Theorem~\ref{th:main} and the same fact on \(\Tr\) (Lemma~\ref{le:high}). On \(\Tr\), for site percolation, we quote for the latter Theorem~2, Proposition~32 and Lemma~37 of \cite{Nolin}.
\section{Conventions and critical estimates}\label{sec:prelim}

\subsection{Lattices, colours and arms}

\(\eta\Tr\) is the triangular lattice with nearest-neighbour distance \(\eta\), and \(D_\Tr=2/\sqrt3\) is the number of its sites per unit area at \(\eta=1\). An \emph{element} is a site of \(\eta\Tr\) or an edge of \(\eta\Z^2\). All statements hold for both lattices, with the same proof, unless one lattice is named. A configuration declares each element open or closed. At criticality the elements are open with probability \(\frac12\), independently. We write \(\omega^0_\eta\), or \(\omega^0\), for the critical configuration.

On \(\eta\Tr\) we identify a site with its hexagon in the dual honeycomb lattice. Open and closed paths are paths of neighbouring open or closed sites. On \(\eta\Z^2\) an open path is a path of open edges. The dual edge \(e^*\) crosses \(e\), and a \emph{closed path} is a path in the dual lattice \(\eta\Z^2+(\frac\eta2,\frac\eta2)\) all of whose edges cross closed edges. We count \(e\) and \(e^*\) as one element. An \emph{arm} in an annulus is an open or closed path that joins its two boundary curves. We write \(\Oo\) for an open and \(\Cc\) for a closed arm and list arms in cyclic order. Arms are \emph{disjoint} if they have no common element. On \(\Z^2\) two disjoint neighbouring arms of the same colour may share vertices, and we say so when this is excluded. Two arms of the same colour which are separated on both sides by arms of the other colour never share a vertex.

\(|\cdot|\) is the sup norm, \(\sB(z,s)=z+[-s,s]^2\), \(A(z;s,t)=\sB(z,t)\setminus\sB(z,s)\) and \(D_M=(-M,M)^2\). Constants \(C,c>0\) may change from line to line. An index names the parameters on which a constant depends. \emph{Dyadic} numbers are of the form \(k2^{-n}\) with integers \(k,n\), and dyadic scales are powers of \(2\). Sums over dyadic \(s\) are over dyadic scales. Distances and radii which are not multiples of \(\eta\) are understood up to a bounded number of lattice steps.

\(\alpha_4(s,t)\) is the critical probability of four arms \(\Oo\Cc\Oo\Cc\) in \(A(z;s,t)\), the supremum over \(z\). \(\alpha_4(\eta,t)\) is the critical probability that \(Z_{\omega^0}(e)\ge t\), with \(Z\) as in Section~\ref{sec:results}. It is the same for horizontal and vertical edges, because the reflection \((x,y)\mapsto(y,x)\) exchanges the two classes and keeps the squares.

\subsection{The space of quad crossings}\label{sec:quadspace}

We use the space of Schramm and Smirnov \cite{SS}. A \emph{quad} \(Q\) in an open set \(D\) is a homeomorphism from \([0,1]^2\) onto a set \([Q]\subset D\). Its sides are \(\partial_1Q=Q(\{0\}\times[0,1])\), \(\partial_3Q=Q(\{1\}\times[0,1])\), and \(\partial_2Q\), \(\partial_4Q\) are the images of the bottom and the top. A \emph{crossing} of \(Q\) is a connected closed subset of \([Q]\) that meets \(\partial_1Q\) and \(\partial_3Q\). We write \(Q'\le Q\) if each crossing of \(Q\) contains a crossing of \(Q'\), so \(Q'\) is easier to cross, and \(Q'<Q\) if this holds for all quads in some neighbourhoods of \(Q'\) and \(Q\) (for the uniform distance). \(\cH_D\) is the space of closed sets \(\omega\) of quads in \(D\) which are hereditary: \(Q\in\omega\) and \(Q'<Q\) imply \(Q'\in\omega\). A configuration defines the element \(\{Q:Q\text{ is crossed by an open path}\}\) of \(\cH_D\), which we denote by the same letter. The topology of \(\cH_D\) is generated by the sets \(\{\omega:Q\notin\omega\}\), \(Q\) a quad, and \(\{\omega:\omega\cap\cU\ne\emptyset\}\), \(\cU\) an open set of quads. So \(\{\omega:Q\in\omega\}\) is closed. \(\cH_D\) is compact and metrizable \cite[Theorem~1.13]{SS}. We fix a metric \(d_\cH\).

\(\Sk\) is the space of c\`adl\`ag paths in \((\cH_D,d_\cH)\) with the Skorokhod metric, as in \cite[Section~4]{GPSnc}.

\subsection{Critical estimates}\label{sec:critical}

Everything in this section is about critical percolation. The constants do not depend on the mesh, and \(\eta\le s\le t\le u\). There are \(\beta\in(0,1)\) and \(C,c>0\) such that the following holds on both lattices.

\begin{itemize}[leftmargin=2.6em]
\item[(E1)] (Russo--Seymour--Welsh \cite{Russo,SW78}.) For \(s\ge10\eta\) the annulus \(A(z;s,2s)\) contains an open circuit around \(z\) with probability \(\ge c\), and the same holds for closed circuits. An arm of a given colour in \(A(z;s,t)\) has probability \(\le C(s/t)^{\beta}\).
\item[(E2)] \(c\,\alpha_4(s,u)\le\alpha_4(s,t)\alpha_4(t,u)\le C\alpha_4(s,u)\), and \(\alpha_4(s,t)\ge c(s/t)^{2-\beta}\).
\item[(E3)] Three arms \(\Oo\Cc\Oo\), or three arms \(\Cc\Oo\Cc\), in \(A(z;s,t)\cap H\), where \(H\) is a half-plane with a horizontal or vertical boundary line through \(z\), have probability \(\le C(s/t)^{1+\beta}\).
\item[(E4)] Five pairwise vertex-disjoint arms \(\Oo\Cc\Oo\Cc\Oo\) in \(A(z;s,t)\) have probability \(\le C(s/t)^2\).
\item[(E5)] Six disjoint arms \(\Oo\Cc\Oo\Cc\Oo\Cc\) in \(A(z;s,t)\) have probability \(\le C(s/t)^{2+\beta}\). The same holds for \(\Oo\Oo\Cc\Oo\Oo\Cc\) if the four open arms are pairwise vertex-disjoint.
\end{itemize}

\emph{Sources.} On \(\Z^2\) the random-cluster model with cluster weight \(1\) is bond percolation, so (E2) is contained in Propositions 6.3 and 6.8 of \cite{DMT}, and (E3), (E4) in Proposition~6.6 there. On \(\Tr\) see \cite[Proposition~16, Theorem~23]{Nolin} for (E2) and (E4), with the four-arm exponent \(5/4\) of \cite{SmW}, and \cite[proof of Lemma~6.1]{CN} for (E3), for half-planes in every direction. For (E5) remove one arm. If \(\Oo\Cc\Oo\Cc\Oo\Cc\) occurs, the arms are pairwise vertex-disjoint, since each is separated from the others of its colour, and without one closed arm they are of the type in (E4). In \(\Oo\Oo\Cc\Oo\Oo\Cc\) remove the first open arm. The remaining cyclic word \(\Oo\Cc\Oo\Oo\Cc\) is the word \(\Oo\Cc\Oo\Cc\Oo\), read from another starting point, and the arms are vertex-disjoint. In both cases the removed arm uses other elements. So Reimer's inequality \cite{Reimer}, (E4) and (E1) give the bound \(C(s/t)^2(s/t)^\beta\).

We use the \emph{separation of arms}: conditionally on four alternating arms, and also conditionally on a given configuration outside, the end points of the interfaces between them are at distance of the order of the scale with probability \(\ge c\). This is Proposition A.1, Lemma 3.3 and Lemma A.3 of \cite{GPSpiv}, whose Appendix~A is written for \(\Z^2\) and \(\Tr\). We also use the inequality of van den Berg and Kesten \cite{BK} and that of Harris and FKG.

There is also an upper bound: there is \(c_0>0\) with
\begin{equation}\label{eq:upper4}
 \alpha_4(s,t)\le C(s/t)^{1+c_0}\qquad(\eta\le s\le t\le1).
\end{equation}
On \(\Tr\) the exponent is \(5/4\) \cite{SmW}. On \(\Z^2\) this is \cite[Lemma~B.1]{SS}, by Garban, stated for \(s>\eta\). For \(s=\eta\) use \(\alpha_4(\eta,t)\le\alpha_4(2\eta,t)\).

\emph{Consequences of} (E2). Since \(s^2/\alpha_4(s,1)\le C\,(s/\rho)^{\beta}\rho^2/\alpha_4(\rho,1)\) for \(s\le\rho\le1\),
\begin{equation}\label{eq:sum}
 \sum_{\text{dyadic }s\le\rho}\frac{s^2}{\alpha_4(s,1)}\le C\frac{\rho^2}{\alpha_4(\rho,1)}\le C\rho^{\beta}.
\end{equation}
In particular \(\re=\eta^2/\alpha_4(\eta,1)\le C\eta^\beta\to0\).
\section{From interface loops to quad crossings}\label{sec:quads}

\subsection{What is used}

Let \(\Gamma_\eta\) be the collection of all interface loops in the plane, unoriented. On \(\Z^2\) they are the loops of the medial lattice that separate open clusters from dual closed clusters. Two loops are compared by the uniform distance, in the spherical metric, after reparametrization and reversal. In the \emph{matching topology} \cite[Section~1.2]{OAI} two collections are close if for a small \(\eps\) there is a partial bijection between them that covers all loops of diameter \(>\eps\) and moves matched loops by at most \(\eps\). We use the following facts.

\begin{itemize}[leftmargin=2.6em]
\item[(L1)] On \(\eta\Z^2\), \(\Gamma_\eta\) converges in law in the matching topology to the nested whole-plane \(\mathrm{CLE}_6\) \cite[Theorem~1.1(ii), \(q=1\)]{OAI}, called \(\Gamma\).
\item[(L2)] On \(\eta\Tr\), \(\Gamma_\eta\) converges in law, for the Hausdorff distance between collections of loops, to a limit \cite[Theorem~1]{CN} which is the nested whole-plane \(\mathrm{CLE}_6\) (\cite[Section~1.1]{Sheffield}, \cite[end of Section~16.2]{OAI}). Both the limit in \cite[Theorems 1 and 6]{CN} and the nested whole-plane \(\mathrm{CLE}_6\) are the limits, on bounded sets, of the corresponding collections in discs of radius \(R\to\infty\). For the first see \cite[Theorem~6]{CN}, for the second the references in the proof of Theorem~15.8 of \cite{OAI}.
\item[(L3)] On \(\eta\Tr\) four alternating arms in \(A(z;s,t)\) have probability at most \(C(s/t)^{1+c_0}\) \cite{SmW}. The probability that a quad is crossed converges to Cardy's formula \cite{Smirnov}, which is continuous in the quad.
\item[(L4)] Almost surely a given point lies on no loop of \(\Gamma\), and it is surrounded by loops of arbitrarily small and of arbitrarily large diameter \cite[Theorem~2]{CN}. Each loop \(\ell\) has nonempty interior \(\inte\ell=\{x:\ell\text{ has winding number}\ne0\text{ around }x\}\). For subsequential limits of the critical loops in a fixed square this is \cite[Lemma~15.1(iii)]{OAI}. For \(q=1\) the measure is a product measure, so a loop of \(\Gamma_\eta\) that does not come near the boundary of the square is the same loop in the square and in the plane. Every loop of \(\Gamma\) is bounded, so the property holds for \(\Gamma\). For each \(\eps>0\) finitely many loops have spherical diameter \(>\eps\).
\item[(L5)] For subsequential limits of models that satisfy Assumptions 1.1 of \cite{SS}, which include \(\eta\Z^2\) and \(\eta\Tr\), the joint probabilities of crossing events converge to those of the limit \cite[Corollary~5.2]{SS}. The crossing events of a dense family of quads generate the Borel \(\sigma\)-field of \(\cH_D\) \cite[Theorem~1.13(2)]{SS}.
\end{itemize}

(L1) and the lemma of \cite{OAI} quoted in (L4) are the only facts about \(\Z^2\) that go beyond Section~\ref{sec:critical}.

\paragraph{Family of quads.} In this section \(\cQ\) is the family of quads whose image is a closed Jordan domain bounded by a polygon with horizontal and vertical sides and rational vertices, with four distinct rational marks on the boundary. For \(Q\in\cQ\) let \(L=\partial_1Q\), \(R=\partial_3Q\), and let \(S\), \(N\) be the other two boundary arcs, so that \(L,S,R,N\) is the cyclic order. We write \(Q\) also for the domain \([Q]\). A \emph{corner} is a vertex of the polygon or a mark. The family \(\cQ\) is dense. For \(p,q\in\partial Q\) let \(s(p,q)\) be the length of the shorter boundary arc between them. Let \(\ell_0(Q)>0\) be the smallest of the lengths of \(L,S,R,N\). So \(\ell_0(Q)\le|\partial Q|/4\).

\subsection{Big chords decide the crossing}

Draw the loops with rounded turns, so that they are simple, disjoint, transverse to \(\partial Q\) and avoid the corners. To achieve this we replace \(Q\) by \(Q+v_\eta\) with \(|v_\eta|<\eta/100\). Almost every \(v_\eta\) works, and Section~\ref{sec:proofquads} takes the shift into account. Each component of the plane minus all loops is a thickening of one open cluster (an \emph{open region}) or of one closed cluster (a \emph{closed region}), and the two sides of a loop have different colours.

A \emph{chord} is a component of (union of the loops) \(\cap\inte Q\) that is not a whole loop. Chords are disjoint simple arcs with two end points on \(\partial Q\), and there are finitely many. The \emph{size} of a chord with end points \(p,q\) is \(s(p,q)\). Let \(E(Q)\) be the event that some component of \(\inte Q\) minus all loops is open and has points of \(L\) and of \(R\) in its closure.

\begin{lemma}\label{le:chords}
Let \(0<\eps<\ell_0(Q)\) and call the chords of size \(>\eps\) big. Each component \(G\) of \(\inte Q\) minus the big chords has a colour, and the colours alternate across big chords. The event \(E(Q)\) holds if and only if some open \(G\) has points of \(L\) and of \(R\) in its closure. So \(\1_{E(Q)}\) is a function of the end points of the big chords, their pairing, the colours on their sides and, if there is no big chord, one colour.
\end{lemma}

\begin{proof}
Call the other chords small. For a small chord \(a\) let \(J_a\subset\partial Q\) be the closed arc of length \(\le\eps\) between its end points, which is unique as \(\eps<|\partial Q|/4\), and \(D_a\) the closed region bounded by \(a\cup J_a\).

(i) A chord with one end point in \(J_a\) has both there, by disjointness, so it is small. Hence big chords do not enter \(D_a\), and \(D_a\) lies in the closure of one \(G\). Two arcs \(J_a,J_b\) of small chords are nested or disjoint, because the chords do not cross, their end points are different, and \(J_a\cup J_b\ne\partial Q\) as \(2\eps<|\partial Q|\).

(ii) Fix \(G\). Let \(a_1,\dots,a_k\) be the small chords in \(G\) whose arcs \(J\) are maximal for inclusion. Then \(G\) minus the union of the \(D_{a_i}\) is a Jordan domain which no chord enters. The remaining loops in it are whole loops. Remove the closed discs bounded by the outermost ones. What is left is a connected set \(V_G\), which lies in one component of \(\inte Q\) minus all loops, so it has one colour. This is the colour of \(G\). \(V_G\) is adjacent to every big chord on \(\partial G\), so colours alternate across big chords.

(iii) If one of the four arcs, called \(A\), meets \(\cl G\), then it meets \(\cl{V_G}\). Indeed, \(\cl G\cap\partial Q\) is \(\partial Q\) or a union of closed arcs \(I\) whose end points are end points of big chords. By (i) each \(J_{a_i}\) lies in the interior of one \(I\) or in \(\partial Q\). Let \(I\) meet \(A\). An end point of \(I\) that lies in \(A\) belongs to \(\cl{V_G}\). If there is none, \(A\subset I\) since \(A\) is connected. The arcs \(J_{a_i}\) are disjoint, closed and shorter than \(A\). A connected set is not covered by finitely many disjoint closed sets unless one of them contains it. So some point of \(A\) is outside all \(J_{a_i}\), and it lies in \(\cl{V_G}\).

(iv) If an open \(G\) has points of \(L\) and \(R\) in its closure, so does \(V_G\) by (iii), and \(E(Q)\) holds. Conversely let \(E(Q)\) hold through a component \(V\). It meets no chord, so it lies in one \(G\). It is not inside a region \(D_a\): its closure meets \(L\) and \(R\), while \(J_a\) has length \(\le\eps<\min(|S|,|N|)\) and cannot meet both. It is not inside a whole loop, as its closure meets \(\partial Q\). So \(V\supset V_G\), and \(G\) is open.
\end{proof}

\subsection{Properties of the limit}

We parametrize the loops of \(\Gamma\) without constant pieces. A \emph{chord} of \(\Gamma\) in \(Q\) is \(\ell\) restricted to a component \((a,b)\) of \(\{t:\ell(t)\in\inte Q\}\), where \(\ell\in\Gamma\) is not contained in \(\inte Q\). Its size is \(s(\ell(a),\ell(b))\).

\begin{lemma}\label{le:limitloops}
Almost surely the following holds for all loops of \(\Gamma\) and all \(Q\in\cQ\).
\begin{itemize}[leftmargin=2.6em]
\item[\textup{(P0)}] No loop contains a corner of \(Q\) or a rational point.
\item[\textup{(P1)}] There are no loop \(\ell\), time \(t\) and \(\rho>0\) with \(\ell(t)\in\partial Q\) and \(\ell([t-\rho,t+\rho])\subset Q\).
\item[\textup{(P2)}] Each chord has \(\ell(a)\ne\ell(b)\), and different chords, of the same or of different loops, have no common end point.
\item[\textup{(P3)}] For each \(\eps>0\) there are finitely many chords of size \(\ge\eps\).
\item[\textup{(P4)}] For two different loops some rational point lies in the interior of exactly one of them. Two interiors are disjoint or one contains the other.
\end{itemize}
\end{lemma}

\begin{proof}
These are properties of the law of \(\Gamma\), so by (L2) we may prove them on \(\Tr\).

(P0) is (L4). For (P3), finitely many loops of diameter \(\ge r\) meet a bounded set, each is uniformly continuous, and a chord of size \(\ge\eps\) has end points at distance \(\ge r(Q,\eps)>0\).

(P1). By (P0) and countability it is enough to fix \(Q\), one side \(\Sigma\) of the polygon and a rational \(r>0\), smaller than half the distance from \(\Sigma\) to the sides not adjacent to it, and to exclude such \(t\) with \(z=\ell(t)\in\Sigma\) at distance \(>2r\) from the corners, where both \(\ell([t-\rho,t])\) and \(\ell([t,t+\rho])\) leave the disc of radius \(r\) around \(z\). Suppose that this has probability \(\ge p>0\). Couple configurations on \(\eta\Tr\) so that \(\Gamma_\eta\to\Gamma\) almost surely, and let \(\delta<r/10\). For small \(\eta\), with probability \(\ge p/2\) a discrete loop is within \(\delta\) of \(\ell\). Its piece on \([t-\rho,t+\rho]\) stays in the \(\delta\)-neighbourhood of \(Q\), comes within \(\delta\) of \(z\), and goes to distance \(r-\delta\) from \(z\) before and after. So the part of \(\{2\delta<|x-z|<r/2\}\) on the inner side of \(\Sigma\), shifted outward by \(\delta\), contains two disjoint radial crossings by interfaces, hence three disjoint radial arms with alternating colours. Cover \(\Sigma\) by \(C/\delta\) discs of radius \(\delta\). By (E3) the probability is at most \(C\delta^{-1}(\delta/r)^{1+\beta}\) for small \(\eta\). Let \(\delta\to0\) to get a contradiction.

(P2). If a chord has \(\ell(a)=\ell(b)=z\), then \(\ell\) on \([a,a+\rho]\) and on \([b-\rho,b]\) are two radial pieces in \(Q\) from \(z\) to a positive distance, on disjoint time intervals. If two different chords have a common end point \(z\), then they are consecutive pieces \((a,t)\), \((t,b)\) of one loop with \(\ell(t)=z\), which (P1) excludes, or there are again two radial pieces in \(Q\) from \(z\), on different loops or on disjoint time intervals of one loop. The discrete approximations give two disjoint radial interface crossings as in (P1), and the same bound applies.

(P4), first part. Suppose that \(\inte\ell\) and \(\inte\ell'\), \(\ell\ne\ell'\), contain the same rational points. Both sets are open, so they have the same closure \(K\). Then \(\partial K\subset\cl{\inte\ell}\setminus\inte\ell\subset\ell\), because the winding number is locally constant off \(\ell\), and also \(\partial K\subset\ell'\). \(K\) contains a disc of some width \(w>0\), and every vertical line through it meets \(\partial K\). So \(\partial K\) meets at least \(w/\delta\) cells of side \(\delta\) in a bounded window. The discrete partners of \(\ell\) and \(\ell'\) are different loops of diameter \(\ge r>0\) that come within \(\delta\) of each point of \(\partial K\). So each of these cells has four disjoint interface pieces from distance \(O(\delta)\) to distance \(r/4\), hence four alternating arms. By (L3) the expected number of such cells is \(O(\delta^{-2}(\delta/r)^{1+c_0})\). By Markov's inequality the probability is \(O(\delta^{c_0}/w)\to0\). Take the union over rational \(w\), \(r\) and windows.

Second part. The interiors of two discrete loops are nested or disjoint, and one of the three relations holds for the partners along a subsequence. Suppose that the discrete interiors are disjoint. Winding numbers at rational points are stable, so no rational point lies in \(\inte\ell\cap\inte\ell'\), and this open set is empty. Suppose that the partner of \(\ell'\) surrounds that of \(\ell\). Then the rational points of \(\inte\ell\) lie in \(\inte\ell'\). No point \(\ell'(t)\) lies in \(\inte\ell\), since otherwise the partner of \(\ell\) would wind around a point of the partner of \(\ell'\) for small \(\eta\). So \(\inte\ell\) misses the curve \(\ell'\), and \(\inte\ell\subset\inte\ell'\).
\end{proof}

\paragraph{Matching on \(\Tr\).} (L2) is stated for the Hausdorff distance. It implies convergence in the matching topology. If two different discrete loops of diameter \(\ge r\) that meet a fixed bounded set are at distance \(\le\delta\), then the first one meets at least \(cr/\delta\) cells of side \(\delta\), each with four alternating arms from distance \(O(\delta)\) to \(r/4\). The expected number of such cells in a bounded set is \(O(\delta^{-2}(\delta/r)^{1+c_0})\), so the probability is \(O(\delta^{c_0})\). Hence for small \(\delta\) the map that sends a discrete loop of diameter \(>\eps\) to a loop of \(\Gamma\) within \(\delta\) is injective. The finitely many loops of \(\Gamma\) of diameter \(>\eps/2\) are at positive distance from each other, so those not yet reached can be sent to different discrete loops within \(\delta\). This is an \(\eps\)-matching.

\subsection{Orientation}

Orient each discrete loop with the open side on its left, and let \(o(\ell)=+1\) if this is counterclockwise, that is, if the inner side is open, and \(o(\ell)=-1\) otherwise.

\begin{lemma}\label{le:orient}
On both lattices the oriented collections converge in law to the same limit \((\Gamma,o)\). For a reference loop \(\ell_*(\Gamma)\), chosen measurably, \(o(\ell)=c\,(-1)^{|A(\ell)\triangle A(\ell_*)|}\), where \(A(\ell)\) consists of \(\ell\) and all loops that surround it, and \(c\) is a fair sign independent of \(\Gamma\).
\end{lemma}

\begin{proof}
In the discrete plane the regions just inside \(\ell\) and just inside \(\ell'\) are separated by exactly the loops of \(A(\ell)\triangle A(\ell')\), and colours alternate across loops. So \(o(\ell)o(\ell')=(-1)^{|A(\ell)\triangle A(\ell')|}\). The set is finite, since almost surely some loop surrounds both, and its loops have diameter at least \(\min(\diam\ell,\diam\ell')\).

The oriented collections are tight, because the unoriented ones are and there are two orientations. Take a subsequential limit, realized with \(\Gamma_\eta\to\Gamma\) almost surely, matched, and with converging orientations of matched loops. By (P4) the relations \emph{inside}, \emph{outside} and \emph{disjoint} of two loops of \(\Gamma\) are told apart by finitely many rational points. Winding numbers there are stable, so for small \(\eta\) the discrete partners are in the same relation. A loop in the symmetric difference has diameter bounded below, so it has a partner. So the parity rule passes to the limit. Put \(c=o(\ell_*)\).

On \(\Z^2\) the exchange of primal and dual, with a translation by \((\frac\eta2,\frac\eta2)\), preserves the law, preserves the unoriented loops up to this translation and reverses all orientations. On \(\Tr\) exchange the colours. So \((\Gamma,o)\) and \((\Gamma,-o)\) have the same law, hence also \((\Gamma,c)\) and \((\Gamma,-c)\), and \(c\) is fair and independent of \(\Gamma\). So the law of \((\Gamma,o)\) is determined and does not depend on the lattice or the subsequence.
\end{proof}

\subsection{Proof of Theorem~\ref{th:quads}}\label{sec:proofquads}

By Skorokhod's theorem take a coupling, on \(\eta\Z^2\) or \(\eta\Tr\), in which the oriented loops converge to \((\Gamma,o)\) almost surely. The discrete oriented loops determine the configuration. Fix \(Q\in\cQ\) and a sequence \(\eps_k\to0\), \(\eps_k<\ell_0(Q)\), such that almost surely no chord of \(\Gamma\) in \(Q\) has size exactly \(\eps_k\). All but countably many values are allowed. \(E(Q)\) means \(E(Q+v_\eta)\). The chords of \(\Gamma_\eta\) in \(Q+v_\eta\) are translates of those of \(\Gamma_\eta-v_\eta\) in \(Q\), and \(\Gamma_\eta-v_\eta\to\Gamma\). Below we write \(\Gamma_\eta\) for \(\Gamma_\eta-v_\eta\).

\emph{Step 1: big chords converge.} Let \(\eps=\eps_k\). We claim that for small \(\eta\) there is a bijection between the chords of size \(>\eps\) of \(\Gamma_\eta\) and of \(\Gamma\), such that the end points of matched chords converge and the colours on their sides agree. Only the finitely many loops of \(\Gamma\) of diameter \(\ge r(Q,\eps)/2\) that meet a neighbourhood of \(Q\) matter. Let \(\ell\) be one and \(\ell_\eta\to\ell\) uniformly its partner.

Let \((a,b)\) be a chord of \(\ell\) of size \(>\eps\) and \(\tau>0\) small. On \([a+\tau,b-\tau]\) the loop \(\ell\) has positive distance from \(\partial Q\), so \(\ell_\eta\) is in \(\inte Q\) there. By (P1) at time \(a\), and since \(\ell((a,a+\tau))\subset\inte Q\), there is \(t\in(a-\tau,a)\) with \(\ell(t)\notin Q\), so \(\ell_\eta(t)\notin Q\) for small \(\eta\). So the chord of \(\ell_\eta\) that contains \([a+\tau,b-\tau]\) starts in \((a-\tau,a+\tau)\), at a point close to \(\ell(a)\). The same holds at \(b\).

Conversely let \((a_\eta,b_\eta)\) be chords of \(\ell_\eta\) of size \(>\eps\). Along a subsequence they converge to \((a,b)\) with \(\ell([a,b])\subset Q\), \(\ell(a),\ell(b)\in\partial Q\) and \(s(\ell(a),\ell(b))\ge\eps\), so \(a<b\). By (P1) \(\ell\) does not visit \(\partial Q\) in \((a,b)\). So \((a,b)\) is a chord of size \(\ge\eps\), hence \(>\eps\). Different chords of \(\ell_\eta\) are disjoint time intervals, so they do not converge to the same \((a,b)\), and chords of different loops go to chords of different loops.

\emph{Step 2: the diagram converges.} By (P0) and (P2) the end points of the big chords of \(\Gamma\) are finitely many different points, none of them a corner. So for small \(\eta\) the cyclic order of the end points and of the four marks, the pairing and the colours, which are given by \(o\), are those of \(\Gamma\). These are the data in Lemma~\ref{le:chords}.

\emph{Step 3: the function \(F_Q\).} Almost surely \(\Gamma\) has a chord in \(Q\): a small loop around a rational point of \(\partial Q\) that is not a corner meets \(\inte Q\) and the outside of \(Q\), so it has a chord, of positive size by (P2). Let \(k\) be the first index for which \(\Gamma\) has a chord of size \(>\eps_k\), and let \(F_Q(\Gamma,c)\) be the outcome of Lemma~\ref{le:chords} for the diagram of \(\Gamma\) at \(\eps_k\). By Steps 1 and 2 \(\1_{E(Q)}\to F_Q(\Gamma,c)\) almost surely.

\emph{Step 4: from \(E(Q)\) to the crossing.} For small rational \(\tau>0\) let \(Q^{\tau}\in\cQ\) be the quad obtained from \(Q\) by pushing \(L\) and \(R\) outward by \(\tau\) and \(S\) and \(N\) inward by \(\tau\). The steps between them are placed on \(L\) and on \(R\), at distance \(\tau\) from the marks along \(\partial Q\), so near a mark the piece of \(L\) or \(R\) next to it is pushed inward together with \(S\) or \(N\), and the marks of \(Q^\tau\) are at the outer ends of the steps. Let \(Q^{-\tau}\) be obtained by pushing \(L\) and \(R\) inward and \(S\) and \(N\) outward, with the steps on \(S\) and \(N\). So \(Q^\tau\) is harder and \(Q^{-\tau}\) easier to cross, and both tend to \(Q\) as \(\tau\to0\). For \(P,Q\in\cQ\) write \(P\succ Q\) if \(P\) meets \(\partial Q\) only in \(L(Q)\cup R(Q)\), at positive distance from the marks of \(Q\), and if \(P\setminus Q\) is the union of two sets at positive distance from each other, one containing \(L(P)\) and adjacent to \(\partial Q\) only along \(L(Q)\), the other containing \(R(P)\) and adjacent to \(\partial Q\) only along \(R(Q)\). By construction \(Q^\tau\succ Q\succ Q^{-\tau}\).

\emph{Claim. If \(P\succ Q\), then for small \(\eta\) each of the events ``\(P\) is crossed'' and \(E(P)\) implies both ``\(Q\) is crossed'' and \(E(Q)\).} In both cases there is an open lattice path in the \(2\eta\)-neighbourhood of \(P\) from within \(2\eta\) of \(L(P)\) to within \(2\eta\) of \(R(P)\). For small \(\eta\) this neighbourhood meets \(\partial Q\) only inside \(L(Q)\) and \(R(Q)\), and its part outside \(Q\) consists of two pieces at positive distance, one next to \(L(Q)\) and one next to \(R(Q)\). The path starts in the first and ends in the second. Take its first visit to \(R(Q)\) and the last visit to \(L(Q)\) before it. Between them the path does not meet \(\partial Q\), so it runs in \(\inte Q\) and is a crossing of \(Q\). It consists of open elements, so it lies in one component of \(\inte Q\) minus the loops, whose closure meets \(L(Q)\) and \(R(Q)\). So \(E(Q)\) holds. All distances are positive, so the claim also holds with \(Q+v_\eta\) in place of \(Q\), and for every change of order \(\eta\) in the definition of a crossing.

The claim has three consequences. First, \(E(Q^\tau)\subset E(Q)\subset E(Q^{-\tau})\) for small \(\eta\), so \(F_{Q^\tau}\le F_Q\le F_{Q^{-\tau}}\) almost surely. Second, for small \(\eta\)
\begin{equation}\label{eq:sandwich}
 \1_{E(Q^\tau)}\le\1\{Q\text{ crossed}\}\le\1_{E(Q^{-\tau})},
\end{equation}
and the outer terms tend to \(F_{Q^\tau}\) and \(F_{Q^{-\tau}}\). Third, \(\1\{P^\tau\text{ crossed}\}\le\1_{E(P)}\le\1\{P^{-\tau}\text{ crossed}\}\) for every \(P\in\cQ\). On \(\Tr\) this gives \(\Cardy(P^\tau)\le\E F_P\le\Cardy(P^{-\tau})\), and \(\tau\to0\) gives \(\E F_P=\Cardy(P)\). The law of \((\Gamma,c)\) is the same on both lattices, so this also holds on \(\Z^2\). Hence \(\E F_{Q^{-\tau}}-\E F_{Q^\tau}=\Cardy(Q^{-\tau})-\Cardy(Q^\tau)\to0\) as \(\tau\to0\), and with \eqref{eq:sandwich} \(\1\{Q\text{ crossed}\}\to F_Q(\Gamma,c)\) in probability on both lattices.

\emph{Step 5: conclusion.} So \((\Gamma_\eta,\1\{Q_1\text{ crossed}\},\dots,\1\{Q_p\text{ crossed}\})\) converges in law to \((\Gamma,F_{Q_1}(\Gamma,c),\dots,F_{Q_p}(\Gamma,c))\), with the same limit on both lattices. \(\cH_D\) is compact, so the laws of \(\omega^0_\eta\) are tight. By (L5) the joint laws of the crossing events of a dense family determine each subsequential limit. So \(\omega^0_\eta\) converges in law, and the limit is the one on \(\Tr\). \qed

\medskip
On \(\Tr\) the uniqueness of the quad limit, and the fact that it is a function of the oriented loops, are known \cite[Section~2.3]{GPSpiv}, \cite{CN}. The converse, that the quad crossings determine the loops, is shown in \cite{HS}. Camia and Newman already use, for each \(\eps\), the finitely many directed loop segments in a domain that join two boundary parts, and then pass to the limit \(\eps\to0\) \cite[after Theorem~7]{CN}. Lemma~\ref{le:chords} removes this limit and is what we need to compare the lattices. As a by-product we recover from the loops Cardy's formula on \(\Z^2\) for the quads in \(\cQ\). For general Jordan domains it is Theorem~1.2 of \cite{OAI}, which we do not use.
\section{The pivotal measure}\label{sec:pivotal}

This section proves Theorem~\ref{th:pivotal}. The plan is that of \cite[Section~4]{GPSpiv}. We add a proof of the convergence of arm events on \(\Z^2\) through the loops (Section~\ref{sec:arms}), an exact form of the symmetry which replaces the colour switch (Section~\ref{sec:switch}), and a normalization that makes the comparison of the two lattices explicit (Section~\ref{sec:beta}).

\subsection{The tiling, boxes and annuli}

For bond percolation on \(\eta\Z^2\) use the tiling \(\cB\) of \cite[Section~1.2]{SS} (Figure~\ref{fig:tiling}). It has a regular octagon for each edge, centred at its midpoint, a small square for each vertex (\emph{site tile}, always open) and a small square for each face (\emph{face tile}, always closed). The octagons are open or closed like their edges. At most three tiles meet at a point. Two octagons with a common side belong to edges with a common endpoint and a common face. So clusters of open tiles are the open clusters, clusters of closed tiles are the dual closed clusters, and interfaces are simple paths along sides of tiles. In a disc made of tiles, with four marked boundary points, either there is an open crossing between two opposite boundary arcs or a closed crossing between the other two, and not both. Paths that have no tile in common use disjoint sets of octagons, so Reimer's inequality applies to them.

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=1.9]
\pgfmathsetmacro{\q}{0.14645}
\clip (-0.42,-0.42) rectangle (3.42,1.92);
\foreach \x in {-1,0,1,2,3,4} \foreach \y in {-1,0,1,2} {
  \draw[ink!70,line width=0.4pt,dashed] (\x+\q,\y) -- (\x+1-\q,\y);
  \draw[ink!70,line width=0.4pt,dashed] (\x,\y+\q) -- (\x,\y+1-\q);
  \draw[black!55,fill=ink!28] (\x-\q,\y-\q) rectangle (\x+\q,\y+\q);
  \draw[black!55,fill=dualc!28] (\x+0.5-\q,\y+0.5-\q) rectangle (\x+0.5+\q,\y+0.5+\q);
  \draw[black!55] (\x+\q,\y+\q) -- (\x+0.5-\q,\y+0.5-\q);
  \draw[black!55] (\x-\q,\y+\q) -- (\x-0.5+\q,\y+0.5-\q);
  \draw[black!55] (\x+\q,\y-\q) -- (\x+0.5-\q,\y-0.5+\q);
  \draw[black!55] (\x-\q,\y-\q) -- (\x-0.5+\q,\y-0.5+\q);
}
\fill[black] (1.5,1) circle (1pt);
\node[below left,font=\small,inner sep=1.5pt] at (1.5,1) {\(a\)};
\draw[->,black] (1.7,1) arc (0:85:0.2);
\end{tikzpicture}
\caption{The tiling \(\cB\). Site tiles (blue) lie on the vertices and are open, face tiles (red) lie on the faces and are closed, and there is one octagon for each edge (dashed). The rotation by \(90^\circ\) about the midpoint \(a\) of an edge exchanges site tiles and face tiles.}
\label{fig:tiling}
\end{figure}

An edge \(e\) has four alternating arms to some distance if and only if its octagon has: the four neighbours of the octagon in the directions \(0^\circ,90^\circ,180^\circ,270^\circ\) are its two endpoints and its two faces.

\paragraph{Boxes.} Let \(a\) be the midpoint of an edge and \(r>0\). \(B(a,r)\) also denotes the component containing the octagon at \(a\) of the union of all tiles with centre in the closed square \(a+[-r,r]^2\), with holes filled. It is a closed disc within distance \(2\eta\) of that square. Choose the point of \(\partial B(a,r)\) that is closest to one corner of the square, and take its images under rotation by \(90^\circ\) about \(a\) as the other three marked points. They cut \(\partial B(a,r)\) into a right, a top, a left and a bottom arc. On \(\Tr\) use hexagons in the same way.

\paragraph{Annuli.} \(\cA\) is the set of topological annuli whose two boundary curves \(\partial_1A\) (inner) and \(\partial_2A\) (outer) consist of finitely many horizontal and vertical segments. For small \(t\) let \(A_t\) be \(A\) with both boundary curves moved by \(t\) into \(A\), and \(A^{+t}\) the same with both curves moved out of \(A\). For \(A\in\cA\), \(\cA_4(A)\) is the event that \(A\) contains four alternating arms. For \(\omega\in\cH_D\) and \(\delta>0\) it is defined in \cite[Section~2.4]{GPSpiv} through quads that are crossed or not crossed with a margin \(\delta\), as an event \(\cA_4^\delta(A)\), and \(\cA_4(A)=\bigcup_\delta\cA_4^\delta(A)\). \(P_0\) is the law of \(\omega_\infty\), which by Theorem~\ref{th:quads} is the same for both lattices, and \(\Gamma\) is the limiting collection of loops.

\begin{lemma}\label{le:threearms}
Let \(A\in\cA\). There are \(d_0,c,C>0\), depending on \(A\), such that on both lattices, for \(\eta\le s\le d_0\), the following event has probability at most \(Cs^c\): for some ball \(b\) of radius \(4s\) with centre within \(4s\) of \(\partial_1A\cup\partial_2A\) there are three arms of alternating colours from \(b\) to distance \(d_0\), inside \(A^{+s}\).
\end{lemma}

\begin{proof}
Cover the boundary curves by \(O(1/s)\) balls. If \(b\) has distance \(d\ge10s\) from the nearest corner, there are three arms in a half-plane between scales \(s\) and \(d\), with probability \(\le C(s/d)^{1+\beta}\), and one arm from distance \(d\) to \(d_0\), with probability \(\le Cd^{\beta/2}\), and these are independent. The number of balls with \(d\in[2^js,2^{j+1}s]\) is \(O(2^j)\). So the sum is at most \(C\sum_j2^{-\beta j}(2^js)^{\beta/2}\le Cs^{\beta/2}\). The \(O(1)\) balls with \(d<10s\) have one arm between \(10s\) and \(d_0\).
\end{proof}

\subsection{Convergence of arm events on \texorpdfstring{\(\Z^2\)}{Z2}}\label{sec:arms}

For \(\Tr\) the convergence of arm events is \cite[Lemma~2.9]{GPSpiv}, whose proof uses exponents that are known there. On \(\Z^2\) the main estimate of that proof is stated without details \cite[after Corollary~2.10]{GPSpiv}. We give another proof, through the loops. For \(A\in\cA\) let \(N_\eta(A)\) be the number of segments of interfaces that cross \(A\), that is, subpaths inside \(A\) from \(\partial_1A\) to \(\partial_2A\). Then \(\{N_\eta(A)\ge2k\}\) is the event of \(2k\) arms of alternating colours in \(A\): between two consecutive arms of different colours there is a crossing interface, and conversely the region between two consecutive crossing interfaces contains an arm along its side.

\begin{proposition}\label{pr:arms}
Let \(A\in\cA\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item For \(k\ge1\), \(\lim_{\eta\to0}\Prob(N_\eta(A)\ge2k)\) exists and is the same on \(\Tr\) and on \(\Z^2\).
\item On \(\Z^2\), \(\Prob(\omega^0_\eta\in\cA_4(A))\to P_0(\cA_4(A))\). In every coupling with \(\omega^0_\eta\to\omega_\infty\) almost surely, \(\Prob(\{\omega^0_\eta\in\cA_4(A)\}\triangle\{\omega_\infty\in\cA_4(A)\})\to0\). This remains true if the boundary curves in the discrete event are moved by at most \(10\eta\).
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Step 1: moving the boundary.} For \(t\ge\eta\), on both lattices, \(\Prob(N_\eta(A_t)\ge2k,\ N_\eta(A)<2k)\le Ct^c\).

Let \(J_1,\dots,J_m\), \(m\ge2k\), be the interface segments that cross \(A_t\). Follow the interface of \(J\) beyond its end on \(\partial_2A_t\) until it meets \(\partial_2A\) or \(\partial_1A_t\), and beyond its end on \(\partial_1A_t\) until it meets \(\partial_1A\) or \(\partial_2A_t\). Each interface is a loop, so one of them is met.

\emph{Case 1.} For every \(J\) the outer continuation meets \(\partial_2A\) first and the inner one meets \(\partial_1A\) first. Then \(J\) with its two continuations is a segment \(\hat J\) that crosses \(A\). Before \(J\) it does not meet \(\partial_2A_t\) and after \(J\) it does not meet \(\partial_1A_t\), so \(J\) is the only segment in \(\hat J\) that crosses \(A_t\). So \(J\mapsto\hat J\) is injective and \(N_\eta(A)\ge2k\).

\emph{Case 2.} For some \(J\), say, the outer continuation \(K\) meets \(\partial_1A_t\) before \(\partial_2A\). The inner case is the same. Then \(J\cup K\) is a simple path in \(A\) from \(\partial_1A_t\) to \(\partial_1A_t\) that reaches \(\partial_2A_t\) and does not touch \(\partial_2A\). Let \(z\) be its point closest to \(\partial_2A\) and \(z'\) the point of \(\partial_2A\) closest to \(z\). So \(|z-z'|\le t\), and the segment \([z,z']\) meets \(J\cup K\) only in \(z\). Let \(S_1,S_2\) be the two strands of \(J\cup K\) from \(z\) to distance \(d_0\). In the simply connected set \(A\cap\{|\cdot-z|<d_0\}\) the tripod \(S_1\cup S_2\cup[z,z']\) has three complementary parts. The part between \(S_1\) and \(S_2\) away from \(z'\) has one colour along the strands, and the other two parts have the other colour along \(S_1\) and along \(S_2\). Outside the ball of radius \(4t\) at \(z\) these three paths of tiles are disjoint. So there are three alternating arms from this ball to distance \(d_0\) in \(A\), up to \(O(\eta)\). Use Lemma~\ref{le:threearms}.

\emph{Step 2: different loops stay apart.} Let \(\cB_\sigma\) be the event that two different discrete loops are at distance \(\le\sigma\) and one of them contains a segment crossing \(A\). Then \(\Prob(\cB_\sigma)\le C\sigma^c\) for \(\eta\le\sigma\). Let \(J\) be the crossing segment of the first loop and \(x\) its end on \(\partial_1A\). The second loop contains a segment \(J'\) within \(\sigma\) of \(J\), in parametrization, which is disjoint from \(J\), lies in \(A^{+\sigma}\) and also joins the ball of radius \(2\sigma\) at \(x\) to distance \(d_0\). Two disjoint interfaces in this one-sided region have at least three arms of alternating colours along their sides. Use Lemma~\ref{le:threearms}. Near \(A\) the spherical and the Euclidean metric are comparable.

\emph{Step 3: from the lattice to the limit.} For a collection of loops let \(\cE_{2k}(A)\) be the event that there are \(2k\) pairs \((\ell_i,I_i)\), \(\ell_i\) a loop and \(I_i\) an arc of its parameters, such that arcs of the same loop have disjoint interiors and \(\ell_i\) restricted to \(I_i\) crosses the closed annulus \(A\). Couple \(\omega^0_\eta\) on a lattice \(\mathbb L\) so that \(\Gamma_\eta\to\Gamma\) almost surely, and fix \(\sigma>0\). For small \(\eta\) the distance of \(\Gamma_\eta\) and \(\Gamma\) is at most \(\sigma/4\) with probability \(\ge1-\sigma\). Let \(N_\eta(A)\ge2k\) and suppose that \(\cB_\sigma\) fails. Match each loop that carries one of the \(2k\) segments with a loop of \(\Gamma\) at distance \(\le\sigma/4\). Two different loops are not matched with the same one, since their distance would be \(\le\sigma/2\). The parametrizations carry disjoint segments of one loop to arcs with disjoint interiors, each of which contains an arc that crosses \(A_\sigma\). So
\[
 \limsup_{\eta\to0}\Prob_{\mathbb L}(N_\eta(A)\ge2k)\le\Prob(\Gamma\in\cE_{2k}(A_\sigma))+\sigma+C\sigma^c .
\]

\emph{Step 4: from the limit to the lattice.} Let \(\mathbb L'\) be a lattice, possibly the same, coupled so that \(\Gamma'_\eta\to\Gamma\) almost surely. If \(\Gamma\in\cE_{2k}(A_\sigma)\), choose loops of \(\Gamma'_\eta\) that converge to the finitely many \(\ell_i\). Different \(\ell_i\) get different discrete loops for small \(\eta\), and these contain \(2k\) disjoint segments that cross \(A_{2\sigma}\). So with Step 1
\[
 \Prob(\Gamma\in\cE_{2k}(A_\sigma))\le\liminf_{\eta\to0}\Prob_{\mathbb L'}(N_\eta(A_{2\sigma})\ge2k)\le\liminf_{\eta\to0}\Prob_{\mathbb L'}(N_\eta(A)\ge2k)+C\sigma^c .
\]

Steps 3 and 4 with \(\sigma\to0\) give (a), since \(\mathbb L\) and \(\mathbb L'\) are arbitrary.

(b) On \(\Tr\) the limit for \(k=2\) is \(P_0(\cA_4(A))\) by \cite[Lemma~2.9]{GPSpiv}, so by (a) it is the same on \(\Z^2\). Take a coupling with \(\omega^0_\eta\to\omega_\infty\) almost surely on \(\Z^2\). If \(\omega_\infty\in\cA_4(A)\), then \(\omega_\infty\in\cA^\delta_4(A)\) for some \(\delta\), and \(\omega^0_\eta\in\cA_4(A)\) for small \(\eta\) by \cite[Lemma~2.5]{GPSpiv}. This lemma is topological, and a quad not crossed by open tiles is crossed in the other direction by closed tiles. So \(\Prob(\omega_\infty\in\cA_4(A),\,\omega^0_\eta\notin\cA_4(A))\to0\). As the probabilities converge to \(P_0(\cA_4(A))\), the probability of the other difference also tends to \(0\). Moving the curves by \(10\eta\) changes the event with probability \(\le C\eta^c\), by Step 1 for \(A\) and for \(A^{+10\eta}\).
\end{proof}

\subsection{The symmetry that replaces the colour switch}\label{sec:switch}

Garban, Pete and Schramm already note that on \(\Z^2\) the colour switch can be replaced by duality and a rotation by \(90^\circ\), with boxes of size \(r\times(r+1)\) \cite[Remark~3.5]{GPSpiv}. We use boxes centred at the midpoint of an edge, which are exactly invariant.

Let \(a\) be the midpoint of an edge and \(R_a\) the rotation by \(90^\circ\) about \(a\). For \(a=\eta(\frac12,0)\), \(R_a(x,y)=(\frac\eta2-y,\,x-\frac\eta2)\). So \(R_a\) maps vertices to face centres, face centres to vertices, and midpoints of horizontal edges to midpoints of horizontal edges. It maps the tiling \(\cB\) to itself and exchanges site tiles and face tiles. Define
\[
 \Phi_a(\omega)(R_aP)=1-\omega(P)\qquad\text{for every tile }P ,
\]
where \(1\) means open. Site tiles go to face tiles and conversely, so \(\Phi_a\) maps configurations to configurations, and it preserves the critical law. In words, rotate the dual configuration by \(90^\circ\) about \(a\). It has the following effects.
\begin{itemize}
\item Open paths from \(X\) to \(Y\) become closed paths from \(R_aX\) to \(R_aY\), and conversely.
\item \(R_aB(a,r)=B(a,r)\) exactly, for every \(r\). The four boundary arcs are permuted cyclically.
\item The event that there are open arms from \(B(a,r)\) to the right and left arcs of \(\partial B(a,R)\) and closed arms to the top and bottom arcs is mapped to itself.
\item If \(U\) is the indicator of an open left--right crossing of \(B(a,R)\), then \(U\circ\Phi_a=1-U\).
\end{itemize}
On \(\Tr\) the exchange of colours alone preserves the law, but a rotation by \(90^\circ\) is not a symmetry.

\subsection{Faces and the coupling}

We recall the notions of \cite[Section~3]{GPSpiv}, with tiles in place of hexagons. \emph{A configuration of faces} \(\Theta=(\theta_1,\dots,\theta_4)\) around \(B(a,R)\) consists of four simple paths of tiles outside \(B(a,R)\), in cyclic order, that together surround it, consecutive ones sharing an end point; \(\theta_1,\theta_3\) are open and \(\theta_2,\theta_4\) are closed. \(D_\Theta\) is the bounded component of the complement of the faces. \(U_\Theta=1\) if \(\theta_1\) and \(\theta_3\) are joined by an open path in \(D_\Theta\). Otherwise \(U_\Theta=0\), and then \(\theta_2\) and \(\theta_4\) are joined by a closed path. For \(r<R\), \(A_\Theta(r,R)\) is the event that in \(D_\Theta\) there are open arms from \(B(a,r)\) to \(\theta_1\) and \(\theta_3\) and closed arms to \(\theta_2\) and \(\theta_4\). If instead of faces the four arcs of \(\partial B(a,1)\) are given, we write \(A_0(r,1)\) and \(U_0\). By Section~\ref{sec:switch}, \(\Phi_a\) maps \(\Theta\) to a configuration of faces \(\Phi\Theta\) around the same box, \(A_\Theta(r,R)\) to \(A_{\Phi\Theta}(r,R)\), and \(\{U_\Theta=0\}\) to \(\{U_{\Phi\Theta}=1\}\).

\(\cG(r,R)\) is the event that there are four alternating arms from \(B(a,r)\) to \(\partial B(a,R)\) and no fifth arm of any colour that has no tile in common with them. On \(\cG(r,R)\) exactly four interfaces cross, and consecutive ones share a tile, since otherwise their sides give a fifth arm. So the interfaces determine faces around \(B(a,r)\).

\begin{proposition}\label{pr:coupling}
Let \(a\) be the midpoint of an edge of \(\eta\Z^2\), \(100\eta<10r<R\le1\), and \(\Theta\) a configuration of faces around \(B(a,R)\). For \(\tau\in\{0,1\}\) let \(\nu^\tau_\Theta\) be the law in \(D_\Theta\) given \(A_\Theta(r,R)\) and \(U_\Theta=\tau\), and \(\nu_0\) the law in \(B(a,1)\) given \(A_0(r,1)\) and \(U_0=1\). There are absolute constants \(k,C>0\) such that:
\begin{enumerate}[label=\textup{(\roman*)}]
\item \(\nu^1_\Theta\) and \(\nu_0\) can be coupled so that with probability \(\ge1-C(r/R)^k\) the interfaces induce the same faces around some box \(B(a,r')\), \(r'\ge r\), and the configurations inside these faces are equal;
\item \(\nu^0_\Theta\) and \(\nu_0\) can be coupled so that the same holds after \(\Phi_a\) is applied to the first configuration.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) This is the proof of \cite[Proposition~3.1]{GPSpiv} for \(\tau=1\), with tiles of \(\cB\). We go through its steps. The second configuration lives in \(B(a,1)\). In it first explore the four interfaces from \(\partial B(a,1)\) to radius \(R\). This gives faces around \(B(a,R)\) of arbitrary quality, which is all that the next steps need. Then explore the interfaces from the ends of the faces inwards, in both configurations through the same radii \(r_i=8^{-i}R\), \(i\ge0\), stopping two scales before \(r\).

\emph{Exploration.} The interfaces down to radius \(r_i\) reveal only the tiles along them. The other octagons stay independent and fair, so the rest has the law in \(D_{\Theta_i}\) given \(A_{\Theta_i}(r,r_i)\) and \(U_{\Theta_i}=1\) for the new faces \(\Theta_i\).

\emph{Separation.} At radius \(0.45\,r_i\) the interfaces are well separated with probability \(\ge c\) in both configurations, independently (Lemma~3.3 there).

\emph{Comparison.} Let \(\cR_i\) be the event that at scale \(r_i\) the interfaces pass through an annulus in which there are at most two disjoint arms of each colour and the interfaces are joined there with separated ends. For a possible set \(S\) of coloured tiles along the interfaces with \(\cR_i\), the unconditioned probability that the explored set is \(S\) is \(2^{-m_S}\), where \(m_S\) is the number of octagons in \(S\): if the tiles in \(S\) have their colours, the four interfaces are there and no further interface crosses, as consecutive ones share a tile. The conditional probabilities of \(A_{\Theta_i}(r,r_i)\cap\{U_{\Theta_i}=1\}\), with and without the information \(S\), are both of the order of \(\alpha_4(r,r_i)\), by RSW, FKG for arms of both colours, and separation at radius \(r\). No symmetry between the colours is used.

\emph{Positive probability of} \(\cR_i\). This is Lemma~3.4 there, by its second proof, which uses only RSW and FKG. On \(\cB\): explore the uppermost open left--right crossing of a square from the top. Every open tile next to the interface touches the closed side above it. By RSW a closed path from below reaches such a tile \(t\), so all open left--right crossings use \(t\), and there are no two disjoint ones. Do this in four sectors, with the colours exchanged in two of them, and join by RSW an open circuit with exactly two closed tiles, a closed circuit with exactly two open tiles, and arms with separated ends.

\emph{After a success} at some scale the faces agree with their colours, and both conditional laws inside are given by the same event \(A_{\Theta^*}\cap\{U_{\Theta^*}=1\}\), so they are equal. Here it matters that \(\tau=1\) for both. Each scale succeeds with probability \(\ge c\) whatever happened before. This proves (i).

(ii) The image of \(\nu_\Theta^0\) under \(\Phi_a\) is \(\nu^1_{\Phi\Theta}\) for the faces \(\Phi\Theta\) around the same box, with the same \(r\) and \(R\). Apply (i) to \(\Phi\Theta\).
\end{proof}

On \(\Tr\) the analogue of (ii), with the exchange of colours in place of \(\Phi_a\), is part of \cite[Proposition~3.1]{GPSpiv}.

\subsection{The factor \texorpdfstring{\(\beta_\eta(\eps)\)}{beta}}\label{sec:beta}

Fix \(a=\eta(\frac12,0)\), let \(100\eta\le\eps\le1/100\), \(Q_0=B(a,\eps)\), and let \(x_0\) be the number of octagons in \(Q_0\) with four alternating arms to \(\partial B(a,1)\), \emph{without prescribed arcs}. Let \(\cA_*\) be the event of four alternating arms from \(B(a,5\eps)\) to \(\partial B(a,1)\), also without arcs, and
\[
 \beta_\eta(\eps)=\E[x_0\mid\cA_*],\qquad\hat\beta_\eta(\eps)=\E[x_0^\square\mid A_0(5\eps,1),\,U_0=1],
\]
where \(x_0^\square\) counts the octagons in \(Q_0\) with open arms to the right and left arcs of \(\partial B(a,1)\) and closed arms to the top and bottom arcs. The quantity \(\hat\beta\) is auxiliary. Write \(\beta_\eta=\beta_\eta(\eps)\) and \(\hat\beta=\hat\beta_\eta(\eps)\).

\begin{lemma}\label{le:beta}
There are \(c,k,C>0\) such that for all \(100\eta\le\eps\le1/100\) the following holds.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let \(10\eps\le\gamma\le1\), \(\Theta\) a configuration of faces around \(B(a,\gamma)\) and \(x_0^\Theta\) the number of octagons in \(Q_0\) with four arms to \(\Theta\). For \(\tau\in\{0,1\}\) the expectation of \(x_0^\Theta\) given \(A_\Theta(5\eps,\gamma)\), \(U_\Theta=\tau\) and the interfaces from \(\Theta\) down to radius \(5\eps\) is at most \(C(\eps/\eta)^2\alpha_4(\eta,\eps)\). Moreover \(\beta_\eta,\hat\beta\ge c(\eps/\eta)^2\alpha_4(\eta,\eps)\).
\item \(\bigl|\E[x_0^\Theta\mid A_\Theta(5\eps,\gamma),U_\Theta=\tau]-\hat\beta\bigr|\le C(\eps/\gamma)^k\hat\beta\) for \(\tau=0\) and \(\tau=1\).
\item \(|\beta_\eta-\hat\beta|\le C\eps^c\hat\beta\).
\item \(\displaystyle\re\,\beta_\eta=\frac{8\eps^2}{\alpha_4(5\eps,1)}\bigl(1+O(\eps^c+\eta/\eps)\bigr)\), where \(\alpha_4(5\eps,1)=\Prob(\cA_*)\).
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let \(\tilde x_0\) be the number of octagons in \(Q_0\) with four arms to \(\partial B(a,2\eps)\), and \(\cA'\) the event that the faces induced by \(\Theta\) and the interfaces down to radius \(5\eps\) are joined by four arms to radius \(2\eps\). Then \(x_0^\Theta\le\tilde x_0\1_{\cA'}\), and \(\tilde x_0\) is independent of \(\cA'\) and of everything outside \(B(a,2\eps)\). Given \(\cA'\) the ends at radius \(2\eps\) are well separated with probability \(\ge c\), and then RSW gives \(\Prob(U=\tau\mid\cdot,\cA')\ge c\) for each \(\tau\). So the expectation is at most \(c^{-1}\E\tilde x_0\). The lower bounds follow from the same facts.

(b) For \(\gamma\le50\eps\) use (a). Let \(\gamma>50\eps\). For \(\tau=1\) use Proposition~\ref{pr:coupling}(i), and (a) on the event that the coupling fails. If it succeeds, both counts are the same function of the inside, because \(U\) is determined by the common faces and the common inside. For \(\tau=0\) the expectation equals \(\E[x_0^{\Phi\Theta}\mid A_{\Phi\Theta}(5\eps,\gamma),U_{\Phi\Theta}=1]\), since \(Q_0\), \(B(a,5\eps)\) and \(B(a,\gamma)\) are invariant under \(\Phi_a\). Use the case \(\tau=1\).

(c) Let \(\gamma=\sqrt\eps\) and \(\cG=\cG(\gamma,1)\). If \(x_0>0\) then \(\cA_*\) holds. On \(\cA_*\setminus\cG\) there are five disjoint arms from \(\gamma\) to \(1\), four of them alternating. By Reimer's inequality their probability is at most \(C\gamma^{\beta}\alpha_4(\gamma,1)\). So by independence and (E2), \(\E[x_0;\cA_*\setminus\cG]\le C\gamma^\beta\alpha_4(\gamma,1)\alpha_4(5\eps,\gamma)\E\tilde x_0\le C\eps^c\,\Prob(\cA_*)\hat\beta\), and \(\Prob(\cA_*\setminus\cG)\le C\eps^c\,\Prob(\cA_*)\). On \(\cG\) let \(\Theta\) be the faces at radius \(\gamma\). Then \(\cA_*=A_\Theta(5\eps,\gamma)\) and \(x_0=x_0^\Theta\). Split according to \(U_\Theta\) and use (b) to get \(\E[x_0;\cA_*\cap\cG]=\hat\beta(1+O(\eps^{k/2}))\Prob(\cA_*\cap\cG)\).

(d) \(\beta_\eta\Prob(\cA_*)=\sum_x\Prob(x\text{ has four arms to }\partial B(a,1))\) over the octagons \(x\) in \(Q_0\). For such \(x\), \(B(x,1-2\eps)\subset B(a,1)\subset B(x,1+2\eps)\). So the probability lies between those for \(\partial B(x,1+2\eps)\) and for \(\partial B(x,1-2\eps)\), and so does \(\alpha_4(\eta,1)\). If \(x\) has arms to \(\partial B(x,1-2\eps)\) but not to \(\partial B(x,1+2\eps)\), then it has four arms to \(\partial B(x,\frac14)\), and near \(\partial B(x,1)\) there is a three-arm event as in Lemma~\ref{le:threearms} with \(s=4\eps\) and \(d_0=\frac14\), by Step 1 of the proof of Proposition~\ref{pr:arms}, where the inner boundary is the octagon \(x\) and is not moved. These two events are independent. So the difference is at most \(\alpha_4(\eta,\frac14)\cdot C\eps^c\le C\eps^c\alpha_4(\eta,1)\). Hence each term equals \(\alpha_4(\eta,1)(1+O(\eps^c))\), for horizontal and for vertical edges. A square of side \(2\eps\) contains \(2(2\eps)^2\eta^{-2}(1+O(\eta/\eps))\) midpoints. Divide by \(\Prob(\cA_*)\) and multiply by \(\re=\eta^2/\alpha_4(\eta,1)\).
\end{proof}

On \(\Tr\) the same computation gives \(4D_\Tr\eps^2\) in place of \(8\eps^2\), since a square of side \(2\eps\) contains about \(4\eps^2D_\Tr\eta^{-2}\) sites. For \(\tau=0\) use the exchange of colours.

\subsection{The \texorpdfstring{\(L^2\)}{L2} estimate}

Let \(A\in\cA\) with inside face \(\Delta\). Take the squares \(S_i\subset\Delta\) of a grid of half-open squares of side \(2\eps\) with horizontal and vertical sides. Let \(c_i\) be the centre of \(S_i\) and \(q_i\) the midpoint of a \emph{horizontal} edge closest to \(c_i\), so \(|q_i-c_i|\le\eta\). The \(q_i\) are translates of \(a\) by vectors of \(\eta\Z^2\), so the boxes \(B(q_i,\cdot)\) and the maps \(\Phi_{q_i}\) are translates of \(B(a,\cdot)\) and \(\Phi_a\). Let \(x_i\) be the number of \(A\)-important edges with midpoint in \(S_i\), and \(y_i\) the indicator of four alternating arms from \(B(q_i,5\eps)\) to \(\partial_2A\). If \(x_i>0\) then \(y_i=1\).

\begin{proposition}\label{pr:L2}
For all real numbers \(|\varphi_i|\le1\),
\[
 \re^2\,\E\Bigl(\sum_i\varphi_i(x_i-\beta_\eta(\eps)y_i)\Bigr)^2\le\xi(\eta,\eps),
\]
where \(\xi(\eta,\eps)\to0\) as \(\eps\to0\) and \(\eta/\eps\to0\), uniformly in the \(\varphi_i\).
\end{proposition}

\begin{proof}
We bound \(|\E(x_i-\beta_\eta y_i)(x_j-\beta_\eta y_j)|\) as in \cite[Proposition~4.6]{GPSpiv}. Fix \(\delta>0\).

\emph{Near pairs}, \(\dist(S_i,S_j)\le\varrho\). Let \(d=\max(\eps,\dist(S_i,S_j))\). By (E2)
\[
 \E x_ix_j,\quad\beta_\eta\E x_iy_j,\quad\beta_\eta^2\E y_iy_j\quad\text{are at most}\quad C\Bigl(\frac\eps\eta\Bigr)^4\frac{\alpha_4(\eta,1)^2}{\alpha_4(d,1)} .
\] By \eqref{eq:sum} the sum over these pairs is at most
\[
 C\,\frac{\varrho^2}{\alpha_4(\varrho,1)}\Bigl(\frac{\alpha_4(\eta,1)}{\eta^2}\Bigr)^2\le C\varrho^{\beta}\re^{-2}.
\] Choose \(\varrho=\varrho(\delta)\).

\emph{Far pairs}, \(l=\dist(S_i,S_j)>\varrho\). Let \(d_A=\dist(\partial_1A,\partial_2A)\) and \(l'=\frac14\min(l,d_A)\), so \(l'\ge c_Al\). Take \(\varrho\le d_A\) and \(50\eps<\gamma<\varrho/16\). The boxes \(B(q_i,l')\) and \(B(q_j,l')\) are disjoint and lie inside \(\partial_2A\) and inside \(B(m,2l)\), \(m=\frac12(q_i+q_j)\). \(S_j\) and \(B(q_j,5\eps)\) are outside \(B(q_i,l')\). Let \(M_{ij}=(\eps/\eta)^4\alpha_4(\eta,1)^2/\alpha_4(l,1)\). Let \(\cW\) be the event \(\cG\) between \(\partial B(q_i,\gamma)\) and \(\partial B(q_i,l')\), with the ends of the interfaces on \(\partial B(q_i,\gamma)\) at distance \(\ge a_0\gamma\), and let \(\cW'\) be the event of four alternating arms there without \(\cW\).

\emph{On \(\cW'\).} By Reimer's inequality a fifth arm costs a factor \((\gamma/l)^\beta\), and two ends closer than \(a_0\gamma\) cost a factor \(h(a_0)\to0\) as \(a_0\to0\) \cite[Lemma~A.3]{GPSpiv}. With independence of disjoint sets of octagons the contribution is at most \(C_A((\gamma/l)^\beta+h(a_0))M_{ij}\).

\emph{On \(\cW\)} let \(\Theta\) be the faces around \(B(q_i,\gamma)\), \(\mathcal F_\Theta\) the \(\sigma\)-field of the tiles outside \(D_\Theta\), and \(X_\Theta\) the event that the faces have arms to \(\partial_2A\) outside \(D_\Theta\). Then \(x_j\) and \(y_j\) are functions of \(\mathcal F_\Theta\) and \(U_\Theta\), since inside \(D_\Theta\) either \(\theta_1,\theta_3\) are joined by an open path or \(\theta_2,\theta_4\) by a closed path. With \(A_\Theta=A_\Theta(5\eps,\gamma)\) we have \(y_i=\1_{A_\Theta}\1_{X_\Theta}\). So
\[
 \E[x_i-\beta_\eta y_i\mid\mathcal F_\Theta,U_\Theta=\tau]=\1_{X_\Theta}\Prob(A_\Theta\mid U_\Theta=\tau)\bigl(\E[x_i\mid\mathcal F_\Theta,A_\Theta,U_\Theta=\tau]-\beta_\eta\bigr).
\]
Here \(\Prob(A_\Theta\mid U_\Theta=\tau)\le C(a_0)\alpha_4(\eps,\gamma)\), as \(\Prob(U_\Theta=\tau)\ge c(a_0)\) by RSW. Replacing \(S_i\) by the box \(B(q_i,\eps)\) changes at most \(C\eps/\eta\) octagons, each of which contributes at most \(C\alpha_4(\eta,\eps)\) by the argument for Lemma~\ref{le:beta}(a), so the error is at most \(C(\eta/\eps)\beta_\eta\). By Lemma~\ref{le:beta}(b), (c) for the centre \(q_i\), for \(\tau=0\) and for \(\tau=1\), the count in \(B(q_i,\eps)\) has conditional expectation \(\beta_\eta(1+O((\eps/\gamma)^k+\eps^c))\). Together with \(\Prob(\cW)\le C\alpha_4(\gamma,l)\) and \(\E[x_j+\beta_\eta y_j\mid\cW]\le C_A(\eps/\eta)^2\alpha_4(\eta,1)\) the contribution is at most \(C(a_0)((\eps/\gamma)^k+\eps^c+\eta/\eps)M_{ij}\).

Choose first \(a_0\) and then \(\gamma\) so that the part on \(\cW'\) is at most \(\delta M_{ij}\). Then let \(\eps\) and \(\eta/\eps\) be small. Finally \(\sum_{\text{far}}M_{ij}\le C_A\re^{-2}\) by \eqref{eq:sum}.
\end{proof}

\emph{Second moment.} Let \(N_\Delta\) be the number of \(A\)-important elements in \(\Delta\). By (E2),
\begin{equation}\label{eq:second}
 \E N_\Delta^2\le\sum_{x,y\in\Delta}\frac{C_A\alpha_4(\eta,1)^2}{\alpha_4(|x-y|\vee\eta,1)}\le C_A\eta^{-4}\alpha_4(\eta,1)^2\sum_{\text{dyadic }d}\frac{d^2}{\alpha_4(d,1)}\le C_A\re^{-2}.
\end{equation}

\subsection{Proof of Theorem~\ref{th:pivotal}}

Let \(A_i\) be the annulus between \(\partial(c_i+[-5\eps,5\eps]^2)\) and \(\partial_2A\). For \(\omega\in\cH_D\) put
\[
 Z_\eps(\omega)=\frac{4\eps^2}{\alpha_4^0(5\eps,1)}\sum_i\varphi(c_i)\1\{\omega\in\cA_4(A_i)\},
\]
where \(\alpha^0_4(5\eps,1)\) is the \(P_0\)-probability of four alternating arms between the concentric squares of radius \(5\eps\) and \(1\). \(Z_\eps\) is a Borel function on \(\cH_D\) whose definition contains no lattice. Let \(|\varphi|\le1\), and let the lattice be \(\Z^2\) or \(\Tr\), with \(D_{\mathbb L}\) elements per unit area at mesh \(1\), so \(D_{\Z^2}=2\).

\begin{enumerate}
\item \(|\mu^A_\eta(\varphi)-\re\sum_i\varphi(c_i)x_i|\le\varpi_\varphi(2\eps)\mu^A_\eta(\Delta)+\re N_{\mathrm{ext}}\), where \(\varpi_\varphi\) is the modulus of continuity and \(N_{\mathrm{ext}}\) counts the \(A\)-important elements in \(\Delta\) outside the \(S_i\), which lie within \(3\eps\) of \(\partial_1A\). \(\E\mu^A_\eta(\Delta)^2\le C\) by \eqref{eq:second}. In the same way \(\re^2\E N_{\mathrm{ext}}^2\le C\sum_{d\le\eps}\eps d^2/\alpha_4(d,1)+C\sum_{d>\eps}\eps^2d/\alpha_4(d,1)\le C\eps^{1+c}\), with sums over dyadic \(d\).
\item \(\re\sum_i\varphi(c_i)x_i-\re\beta_\eta\sum_i\varphi(c_i)y_i\) has \(L^2\)-norm at most \(\xi(\eta,\eps)^{1/2}\), by Proposition~\ref{pr:L2}.
\item \(\re\beta_\eta=4D_{\mathbb L}\eps^2(1+O(\eps^c+\eta/\eps))/\alpha_4(5\eps,1)\), by Lemma~\ref{le:beta}(d).
\item Fix \(\eps\) and let \(\eta\to0\). By Proposition~\ref{pr:arms}(b), \(y_i\to\1\{\omega_\infty\in\cA_4(A_i)\}\) in probability, as the boxes \(B(q_i,5\eps)\) differ from the squares by at most \(10\eta\), and \(\alpha_4(5\eps,1)\to\alpha^0_4(5\eps,1)\). For fixed \(\eps\) all variables are bounded. So the limit superior of the \(L^2\)-distance between \(\re\beta_\eta\sum_i\varphi(c_i)y_i\) and \(D_{\mathbb L}Z_\eps(\omega_\infty)\) is at most \(C\eps^c\|Z_\eps(\omega_\infty)\|_2\).
\end{enumerate}
By 1, 2 and 3, \(\re\beta_\eta\sum_i\varphi(c_i)y_i\) is bounded in \(L^2\) uniformly in \(\eps\) and small \(\eta/\eps\), so by 4 \(\sup_\eps\|Z_\eps(\omega_\infty)\|_2<\infty\). Altogether
\begin{equation}\label{eq:Zeps}
 \limsup_{\eta\to0}\|\mu^A_\eta(\varphi)-D_{\mathbb L}Z_\eps(\omega_\infty)\|_2\le\zeta(\eps),\qquad\zeta(\eps)\to0\text{ as }\eps\to0 .
\end{equation}
So \(Z_\eps\) is a Cauchy sequence in \(L^2(P_0)\) and has a limit \(Z\). On \(\Tr\) the same holds with \(D_\Tr\): the convergence of the \(y_i\) is \cite[Lemma~2.9]{GPSpiv}, and the exchange of colours replaces \(\Phi_a\). So on \(\Tr\), \(\mu^A_\eta(\varphi)\to D_\Tr Z(\omega_\infty)\) in \(L^2\), and \((\omega^0_\eta,\mu^A_\eta(\varphi))\) converges in law to \((\omega_\infty,D_\Tr Z(\omega_\infty))\). By \cite[Theorem~4.3]{GPSpiv} it also converges in law to \((\omega_\infty,\mu^A(\omega_\infty)(\varphi))\). Two functions \(f,g\) of \(\omega_\infty\) for which \((\omega_\infty,f)\) and \((\omega_\infty,g)\) have the same law are equal almost surely. So \(Z=\mu^A(\varphi)/D_\Tr\) almost surely under \(P_0\).

The law of \(\omega_\infty\) on \(\Z^2\) is the same \(P_0\). So \eqref{eq:Zeps} with \(D_{\Z^2}=2\) gives \(\mu^A_\eta(\varphi)\to2\mu^A(\omega_\infty)(\varphi)/D_\Tr=\kappa\,\mu^A(\omega_\infty)(\varphi)\) in \(L^2\) on \(\Z^2\). \qed

\medskip
Applied to a countable dense set of functions \(\varphi\) containing \(1\), the theorem gives weak convergence \(\mu^A_\eta\to\kappa\mu^A(\omega_\infty)\) in probability. The constant depends on the normalization \eqref{eq:rate}, in which both lattices use the square of radius \(1\) with horizontal and vertical sides. The only lattice-dependent parts in the proof are the factor \(\re\beta_\eta\) and the indicators \(y_i\). The indicators converge to those of the same Borel sets, and the factors have the ratio \(\kappa\).
\section{Flips and stability in the window}\label{sec:stab}

\begin{lemma}[flips]\label{le:flip}
Let changing the state of \(e\) change one of the following events. Then the configuration has four alternating arms from \(e\) to the stated distance, up to \(2\eta\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item ``\(\partial_1Q\) and \(\partial_3Q\) are joined by an open path in the \(r\)-neighbourhood \(Q^r\) of the quad \(Q\)'', where \(e\) meets \(Q\) and is not contained in the \(r\)-neighbourhood of \(\partial_1Q\cup\partial_3Q\). Distance \(r\).
\item ``The annulus \(A\) is crossed by at least two disjoint open clusters of \(A\)'', that is, there are four alternating arms in \(A\). Distance \(\dist(e,\partial A)\).
\item ``\(Z(f)\ge R\)'', where \(f\ne e\) and \(|e-f|\le R/4\). Distance \(|e-f|/2\).
\end{enumerate}
\end{lemma}

\begin{proof}
Let \(\sigma^+\) and \(\sigma^-\) be the configurations with \(e\) open and closed. We write the proof for \(\Z^2\). On \(\Tr\) replace the endpoints of \(e\) by two open neighbours of \(e\).

(a) The event holds in \(\sigma^+\) and not in \(\sigma^-\). A joining path of \(\sigma^+\) uses \(e\). Its two halves join the endpoints of \(e\) to \(\partial_1Q\) and to \(\partial_3Q\), so they reach distance \(\ge r-\eta\) from \(e\). As \(e\) meets \(Q\), \(\sB(e,r-2\eta)\subset Q^r\). If the endpoints were joined in \(\sB(e,r-2\eta)\setminus\{e\}\), the event would hold in \(\sigma^-\).

(b) Suppose that the event holds in \(\sigma^-\) only. Then \(e\) joins two crossing clusters of \(\sigma^-\cap A\). The endpoints of \(e\) lie in them, and both have open arms to \(\partial A\). Suppose that it holds in \(\sigma^+\) only. Then the cluster \(\cK\) of \(e\) in \(\sigma^+\cap A\) crosses \(A\), and no cluster of \(\cK\setminus\{e\}\) does. So a crossing path in \(\cK\) uses \(e\), its halves join the endpoints of \(e\) to \(\partial_1A\) and to \(\partial_2A\), and the endpoints are in different clusters of \(\sigma^-\cap A\).

(c) Consider \(\sB(f,R)\setminus\{f\}\). While \(Z(f)\ge R\), the endpoints of \(f\) are in different clusters \(U_1\ne U_2\), and both reach \(\partial\sB(f,R)\). On \(\Tr\) fix two neighbours of \(f\) with this property. If opening \(e\) destroys this, \(e\) joins \(U_1\) to \(U_2\). Its endpoints lie in \(U_1\) and \(U_2\), and each \(U_i\) contains an endpoint of \(f\), so both have open arms to distance \(\ge|e-f|-\eta\). If closing \(e\) destroys it, an open path from an endpoint of \(f\) to \(\partial\sB(f,R)\) uses \(e\). One endpoint of \(e\) is joined to an endpoint of \(f\), the other one to \(\partial\sB(f,R)\), at distance \(\ge3R/4-\eta\) from \(e\), and the endpoints of \(e\) are not joined without \(e\).
\end{proof}

\paragraph{Window and set of changes.} In the near-critical case let \(V_e=(U_e-\frac12)/\re\). The variables \(|V_e|\) are independent of \(\omega^0\), and independent and uniform on \([0,1/(2\re)]\). An element is open in \(\omega^\lambda\), \(\lambda>0\), if and only if it is open in \(\omega^0\) or \(|V_e|\le\lambda\). For \(\lambda<0\) it is closed if and only if it is closed in \(\omega^0\) or \(|V_e|<|\lambda|\), almost surely. Fix \(L>0\) and let \(X=\{e:|V_e|\le L\}\). In the dynamical case \(X\) is the set of elements refreshed in \([0,L]\). In both cases the events \(\{e\in X\}\) are independent of each other and of \(\omega^0\), and have probability \(q\le2L\re\). Let \(\Omega_L\) be the set of configurations that agree with \(\omega^0\) off \(X\). All \(\omega^\lambda\) with \(|\lambda|\le L\) and all \(\omega_\eta(t)\) with \(t\le L\) are in \(\Omega_L\). An event of the form ``some \(\sigma\in\Omega_L\) has four arms in \(A\)'' is a function of the independent pairs \((\omega^0(z),\1\{z\in X\})\), \(z\in A\).

\begin{lemma}[stability of four arms]\label{le:stab}
There is \(C_1=C_1(L)\) such that for all \(z\) and \(\eta\le s<t\le1\)
\[
 \Prob(\text{some }\sigma\in\Omega_L\text{ has four alternating arms in }A(z;s,t))\le C_1\alpha_4(s,t).
\]
\end{lemma}

This is \cite[Lemma~8.4]{GPSnc} for \(\Tr\). The proof there uses critical estimates only and works for both lattices. We repeat it.

\begin{proof}
Let \(r_i=2^i\eta\), \(N=\lfloor\log_2(1/\eta)\rfloor\), \(W_z(i,j)\) the event for \(s=r_i\), \(t=r_j\), and \(b_i^j=\sup_z\Prob(W_z(i,j))\). It is enough to bound \(b_i^j\). Let \(\mathcal D\) be the event that \(\omega^0\) has no four arms in \(A(z;r_{i+1},r_{j-1})\). So \(\Prob(\mathcal D^c)\le C\alpha_4(r_i,r_j)\).

On \(W_z(i,j)\cap\mathcal D\) let \(\sigma\in\Omega_L\) have four arms in \(A(z;r_i,r_j)\), and let \(\sigma_0\) agree with \(\omega^0\) in \(A(z;r_{i+1},r_{j-1})\) and with \(\sigma\) elsewhere. Then \(\sigma_0\) has no four arms in \(A(z;r_i,r_j)\). Change \(\sigma_0\) into \(\sigma\) at the elements of \(X\) in \(A(z;r_{i+1},r_{j-1})\), one after the other. Let \(x\) be the first element after whose change there are four arms in \(A(z;r_i,r_j)\), and let \(x\in A(z;r_n,r_{n+1})\), \(i+1\le n\le j-2\). By Lemma~\ref{le:flip}(b) \(x\) has four arms to distance \(r_{n-1}\) in a configuration of \(\Omega_L\). The same configuration has four arms in \(A(z;r_i,r_{n-1})\) and in \(A(z;r_{n+2},r_j)\), where an annulus whose inner radius is not smaller than the outer one gives no condition. These three events and \(\{x\in X\}\) depend on disjoint sets of elements, if for the first one we use \(A(x;2\eta,r_{n-1})\). So
\[
 \Prob(W_z(i,j)\cap\mathcal D)\le\sum_nC(r_n/\eta)^2\,q\,b_1^{n-1}\,b_i^{n-1}\,b_{n+2}^{j}.
\]
We claim that \(b_i^j\le C_1\alpha_4(r_i,r_j)\), by induction on \(j\) and, for fixed \(j\), on \(j-i\). For \(j-i\le5\) this holds if \(C_1\) is large. In general, by induction, \(q\le2L\eta^2/\alpha_4(\eta,1)\) and (E2),
\[
 b_i^j\le C_2\alpha_4(r_i,r_j)\Bigl(1+LC_1^3\sum_{n<j}\frac{r_n^2}{\alpha_4(r_n,1)}\Bigr),
\]
with \(C_2\) independent of \(L\) and \(C_1\). Put \(C_1=2C_2\), after enlarging \(C_2\) if needed. By \eqref{eq:sum} there is \(m=m(L)\) such that the second term in the bracket is \(\le1\) for \(j\le N-m\). This proves the claim for these \(j\). For \(j>N-m\) use \(b_i^j\le b_i^{N-m}\) and enlarge the constant once more.
\end{proof}

\begin{lemma}[one arm in the window]\label{le:onearm}
There are \(\beta_L\in(0,\beta]\) and \(C(L)\) such that for \(\eta\le s\le t\le1\) and each colour the probability that some \(\sigma\in\Omega_L\) has an arm of this colour in \(A(z;s,t)\) is at most \(C(L)(s/t)^{\beta_L}\).
\end{lemma}

\begin{proof}
Let \(\omega^+\in\Omega_L\) be \(\omega^0\) with all elements of \(X\) opened. If some \(\sigma\in\Omega_L\) has an open arm, so does \(\omega^+\). For \(20\eta\le\rho\le\frac14\) let \(\sigma_0\) agree with \(\omega^0\) in \(A(z;\frac32\rho,3\rho)\) and with \(\omega^+\) elsewhere. By (E1), with probability \(\ge2c_1\) it has a closed circuit around \(z\) in \(A(z;\frac32\rho,3\rho)\). Change \(\sigma_0\) into \(\omega^+\) by opening the elements of \(X\) in this annulus, one after the other. If \(\omega^+\) has no closed circuit around \(\sB(z,\rho)\) in \(A(z;\rho,4\rho)\), there is a first element \(x\) whose opening destroys the last such circuit. Before the change \(x\) lies on a closed circuit around \(\sB(z,\rho)\), which contains a point at distance \(\ge\rho\) from \(x\). So \(x\) has two closed arms to distance \(\rho/3\). After the change an open path crosses \(A(z;\rho,4\rho)\) through \(x\). So \(x\) has two open arms to distance \(\rho/3\), on different sides of the circuit. By Lemma~\ref{le:stab} and since \(\{x\in X\}\) is independent of these arms, the probability is at most
\[
 C(\rho/\eta)^2\cdot q\cdot C(L)\alpha_4(\eta,\rho)\le C(L)\frac{\rho^2}{\alpha_4(\rho,1)}\le C(L)\rho^\beta .
\]
So there is \(\rho_0=\rho_0(L)\) such that for \(20\eta\le\rho\le\rho_0\) \(\omega^+\) has a closed circuit around \(\sB(z,\rho)\) in \(A(z;\rho,4\rho)\) with probability \(\ge c_1\). For \(\rho=4^k\cdot20s\) these events are independent, and an open arm in \(A(z;s,t)\) excludes those with \(4\rho\le t\). So its probability is at most \(C(s/\min(t,\rho_0))^{\beta_L}\le C(L)(s/t)^{\beta_L}\). For closed arms exchange the colours.
\end{proof}

\begin{lemma}[stability of importance]\label{le:importance}
Let \(0<r_0\le1\) and \(4\eta\le r_1\le r_0/64\). Then
\[
 \Prob\bigl(\exists\,e\in X\cap D_M,\ \sigma',\sigma''\in\Omega_L:\ Z_{\sigma'}(e)\ge r_0,\ Z_{\sigma''}(e)<r_1\bigr)\le\frac{C(L)M^2r_1^2}{\alpha_4(r_1,1)\alpha_4(r_0,1)}\le\frac{C(L)M^2r_1^\beta}{\alpha_4(r_0,1)} .
\]
\end{lemma}

\begin{proof}
Change \(\sigma'\) into \(\sigma''\) at the elements of \(X\) in \(\sB(e,2r_1)\setminus\{e\}\), one after the other. At the start \(Z(e)\ge r_0>r_0/2\). At the end the configuration in \(\sB(e,2r_1)\) is \(\sigma''\), up to the state of \(e\), which does not matter. So then \(Z(e)<r_1<r_0/2\). Let \(z\) be the first element whose change destroys \(Z(e)\ge r_0/2\), and \(s=|z-e|\le2r_1\le r_0/32\). By Lemma~\ref{le:flip}(c) \(z\) has four arms to distance \(s/2\), up to \(2\eta\), in a configuration of \(\Omega_L\). In the configuration before the change \(e\) has four arms to distance \(s/3\), and there are four arms in \(A(e;2s,r_0/2)\). These events depend on \(\sB(z,s/3)\setminus\{z\}\), \(\sB(e,s/3)\setminus\{e\}\) and \(A(e;2s,r_0/2)\), which are disjoint, and not on whether \(e,z\in X\). For \(s\) of order \(\eta\) the first two events are not needed. By Lemma~\ref{le:stab} the expected number of such \(e\) is at most
\[
 \frac{CM^2q^2}{\eta^2}\sum_{\text{dyadic }s\le2r_1}\Bigl(\frac s\eta\Bigr)^2C_1^3\alpha_4(\eta,s)^2\alpha_4(s,r_0)\le C(L)M^2\sum_s\frac{s^2\alpha_4(s,r_0)}{\alpha_4(s,1)^2}\le\frac{C(L)M^2}{\alpha_4(r_0,1)}\sum_s\frac{s^2}{\alpha_4(s,1)} .
\]
Use \eqref{eq:sum}.
\end{proof}
\section{Crossings and connections}\label{sec:conn}

\subsection{Crossings in the window depend on important elements only}

A configuration \(\sigma\) \(r\)-\emph{almost crosses} a quad \(Q\) if it has an open path in the \(r\)-neighbourhood \(Q^r\) of \([Q]\) that comes within distance \(r\) of \(\partial_1Q\) and of \(\partial_3Q\).

\begin{lemma}\label{le:cross}
Let \(Q\) be a quad in \(D_M\), \(0<r<\frac14\dist(\partial_1Q,\partial_3Q)\), \(r\le1\) and \(4\eta\le\eps\le r/200\). The probability that there are \(\sigma',\sigma''\in\Omega_L\) which agree at every \(e\) with \(Z_{\omega^0}(e)\ge\eps\) and such that \(Q\) is crossed by \(\sigma'\) and not \(r\)-almost crossed by \(\sigma''\) is at most \(C(L)M^2\eps^\beta/\alpha_4(r,1)\).
\end{lemma}

This is \cite[Proposition~8.6]{GPSnc} with a constant that does not depend on \(Q\).

\begin{proof}
Let \(\sigma_0\) agree with \(\sigma'\) at the elements that meet \([Q]\) and with \(\sigma''\) elsewhere. \(\sigma_0\) crosses \(Q\). Change \(\sigma_0\) into \(\sigma''\) at the elements that meet \([Q]\) and are not contained in the \(r\)-neighbourhood of \(\partial_1Q\cup\partial_3Q\), one after the other. Suppose that at the end \(\partial_1Q\) and \(\partial_3Q\) are still joined by an open path in \(Q^r\). Let \(f_j\) be its first element that is contained in the \(r\)-neighbourhood of \(\partial_3Q\), and \(f_i\), \(i<j\), the last one before it that is contained in the \(r\)-neighbourhood of \(\partial_1Q\). The elements between them are contained in neither neighbourhood. So each of them either meets \([Q]\) and has been changed, or does not meet \([Q]\), and in both cases it is in the state of \(\sigma''\). This part of the path lies in \(Q^r\) and comes within distance \(r\) of \(\partial_1Q\) and of \(\partial_3Q\). So \(\sigma''\) \(r\)-almost crosses \(Q\), a contradiction.

So the connection in \(Q^r\) is destroyed at some first element \(e\). By Lemma~\ref{le:flip}(a) \(Z_\sigma(e)\ge r/2\) for some \(\sigma\in\Omega_L\). As \(\sigma'(e)\ne\sigma''(e)\), \(e\in X\) and \(Z_{\omega^0}(e)<\eps\). Use Lemma~\ref{le:importance} with \(r_0=r/2\) and \(r_1=\eps\).
\end{proof}

\begin{corollary}\label{co:metric}
Let \(D=D_M\). For each \(\delta>0\) there is a function \(\psi_\delta(\eps)\to0\) as \(\eps\to0\), depending on \(L\) and \(M\), such that for \(4\eta\le\eps\), with probability \(\ge1-\psi_\delta(\eps)\), the following holds for all pairs \(\sigma',\sigma''\in\Omega_L\) at the same time: if \(\sigma'\) and \(\sigma''\) agree at every \(e\in D_M\) with \(Z_{\omega^0}(e)\ge\eps\), then \(d_\cH(\sigma',\sigma'')\le\delta\).
\end{corollary}

\begin{proof}
Let \(Q_1,Q_2,\dots\) be a dense sequence of quads in \(D\).

\emph{Claim.} For each \(\delta\) there is \(n\) such that \(d_\cH(\sigma',\sigma'')\le\delta\) whenever for all \(k\le n\): if one of \(\sigma',\sigma''\) crosses \(Q_k\), the other one \((1/n)\)-almost crosses it.

If not, there are for each \(n\) such \(\sigma'_n,\sigma''_n\), on some meshes, with \(d_\cH(\sigma'_n,\sigma''_n)>\delta\). By compactness \(\sigma'_n\to\sigma'\) and \(\sigma''_n\to\sigma''\) along a subsequence, with \(d_\cH(\sigma',\sigma'')\ge\delta\). Let \(Q\in\sigma'\) and \(Q'<Q\). Choose \(k\) with \(Q'<Q_k<Q\). Then \(Q_k\in\sigma'_n\) for large \(n\), because the set of \(\omega\) that contain a quad of a given open set is open and \(\omega\) is hereditary. So \(\sigma''_n\) \((1/n)\)-almost crosses \(Q_k\). We show below that then \(Q'\in\sigma''_n\) for large \(n\). So \(Q'\in\sigma''\), as \(\{\omega:Q'\in\omega\}\) is closed. This holds for all \(Q'<Q\) and \(\sigma''\) is closed, so \(Q\in\sigma''\). By symmetry \(\sigma'=\sigma''\), a contradiction.

\emph{If \(Q'<Q_k\) and \(n\) is large, a \((1/n)\)-almost crossing of \(Q_k\) contains a crossing of \(Q'\).} By Schoenflies' theorem \(Q_k\) is the restriction to \([0,1]^2\) of a homeomorphism \(\phi\) of the plane. For small \(t>0\) let \(\hat Q_t\) be the quad with image \(\phi([t,1-t]\times[-t,1+t])\). \(\hat Q_t\to Q_k\) as \(t\to0\), so \(Q'\le\hat Q_t\) for some \(t>0\). For large \(n\) the \((1/n)\)-neighbourhood of \([Q_k]\) is in \(\phi([-t,1+t]^2)\), and those of \(\partial_1Q_k\) and \(\partial_3Q_k\) are in \(\phi(\{u<t\})\) and \(\phi(\{u>1-t\})\), where \(u\) is the first coordinate. So the almost crossing crosses \(\hat Q_t\), and hence \(Q'\). This proves the claim.

Now let \(n=n(\delta)\) and \(r_k=\min(\frac1n,\frac15\dist(\partial_1Q_k,\partial_3Q_k))\) for \(k\le n\). An \(r_k\)-almost crossing is a \((1/n)\)-almost crossing. The proof of Lemma~\ref{le:cross} changes only elements that meet \([Q_k]\). \([Q_1],\dots,[Q_n]\) are compact subsets of \(D_M\), so there is \(\eps_0(\delta)\le\min_kr_k/200\) such that for \(4\eta\le\eps\le\eps_0(\delta)\) all elements that meet them lie in \(D_M\). Use Lemma~\ref{le:cross} for these quads with \(r=r_k\). For \(\eps>\eps_0(\delta)\) put \(\psi_\delta(\eps)=1\).
\end{proof}

\subsection{Connections are functions of the quad configuration}

From now on the critical configurations \(\omega^0_\eta\) and their limit \(\omega_\infty\) are considered in \(\cH=\cH_{D_{M+3}}\), so that all events near \(\partial D_M\) are functions of \(\omega_\infty\). The restriction map to \(\cH_D\), \(D=D_M\), is continuous.

Let \(U\) be an open set with \(\cl U\subset D_{M+3}\) whose boundary consists of finitely many horizontal and vertical dyadic segments, and which is the interior of its closure. It may have holes. Let \(S\) and \(S'\) be disjoint closed discs in \(\cl U\), each with a boundary of the same kind and with interior in \(U\). \(\Conn_\eta(S,S';U)\) is the event that an open path of \(\omega^0_\eta\) in \(U\cup S\cup S'\) joins \(S\) to \(S'\). It does not depend on the elements inside \(S\) and \(S'\). For \(\omega\in\cH\), \(\Conn_\infty(S,S';U)\) is the event that there is a quad \(R\in\omega\) with \([R]\subset U\), \(\partial_1R\subset\inte S\) and \(\partial_3R\subset\inte S'\).

\begin{lemma}\label{le:conn}
If \(\omega^0_\eta\to\omega_\infty\) in probability, then \(\1[\omega^0_\eta\in\Conn_\eta(S,S';U)]\to\1[\omega_\infty\in\Conn_\infty(S,S';U)]\) in probability.
\end{lemma}

\begin{proof}
\emph{Step 1: from the limit to the lattice.} The quads \(R\) with \([R]\subset U\), \(\partial_1R\subset\inte S\) and \(\partial_3R\subset\inte S'\) form an open set \(\cU\), and \(\{\omega:\omega\cap\cU\ne\emptyset\}\) is open. So \(\Prob(\omega_\infty\in\Conn_\infty,\ \omega^0_\eta\cap\cU=\emptyset)\to0\). If \(R\in\omega^0_\eta\cap\cU\), an open path in \([R]\) joins \(S\) to \(S'\).

\emph{Step 2: distance from the walls.} Let \(U_\zeta=\{x\in U:\dist(x,\partial U)>\zeta\}\). We show that for \(\eta\le\zeta\)
\begin{equation}\label{eq:walls}
 \Prob\bigl(\Conn_\eta(S,S';U)\setminus\Conn_\eta(S,S';U_\zeta)\bigr)\le C\zeta^{\beta/2},\qquad C=C(U,S,S').
\end{equation}
Call \emph{corners} the vertices of \(\partial U\), \(\partial S\), \(\partial S'\) and the end points of the segments of \(\partial U\cap\partial S\) and \(\partial U\cap\partial S'\). Let \(b_1,b_2,\dots\) be \(O(1/\zeta)\) squares of side \(4\zeta\) with centres on \(\partial U\setminus(S\cup S')\) whose union covers the \(\zeta\)-neighbourhood of \(\partial U\) in \(U\setminus(S\cup S')\). Close them one after the other. When all are closed, a connection from \(S\) to \(S'\) gives one in \(U_\zeta\): take a piece of it that has only its end points in \(S\cup S'\). So on the event in \eqref{eq:walls} there is a first \(b_j\) whose closing destroys the connection.

Let \(\pi\) be a path from \(S\) to \(S'\) that is open when \(b_1,\dots,b_{j-1}\) are closed, with only its end points in \(S\cup S'\). It visits \(b_j\). Let \(\pi_1\) be the part before the first visit and \(\pi_2\) the part after the last visit. Both are open in \(\omega^0_\eta\) and avoid \(b_1,\dots,b_{j-1}\). Let \(t\) be the distance from \(b_j\) to the nearest corner and \(t'=\min(t,t_0)\), with \(t_0=t_0(U,S,S')\) small and \(\dist(S,S')\ge4t_0\). If \(t\ge20\zeta\), then \(S\) and \(S'\) do not meet \(\sB(b_j,t'/2)\), and \(\pi_1\) and \(\pi_2\) both reach \(\partial\sB(b_j,t'/2)\). In the half-disc \(\sB(b_j,t'/2)\cap U\) consider the sector between \(\pi_1\) and \(\pi_2\) that does not touch \(\partial U\). No \(b_i\), \(i<j\), meets it, since \(b_i\cap U\) is connected, touches \(\partial U\) and does not meet \(\pi_1\cup\pi_2\). If no closed path of \(\omega^0_\eta\) in this sector joined \(b_j\) to \(\partial\sB(b_j,t'/2)\), an open path in it would join \(\pi_1\) to \(\pi_2\), and \(S\) and \(S'\) would still be joined after \(b_j\) is closed. So there are three arms \(\Oo\Cc\Oo\) in a half-plane from scale \(4\zeta\) to scale \(t'/2\).

In all cases at least one of \(\pi_1,\pi_2\) reaches distance \(t_0\) from \(b_j\). This gives one arm from scale \(2t'\) to \(t_0\). There are \(O(2^m)\) squares with \(t\in[2^m\zeta,2^{m+1}\zeta)\). So by (E3) and (E1) the probability is at most
\[
 C\sum_{m\ge0:\,2^m\zeta\le t_0}2^m\,2^{-m(1+\beta)}\Bigl(\frac{2^m\zeta}{t_0}\Bigr)^{\beta/2}+C\zeta^{-1}\Bigl(\frac\zeta{t_0}\Bigr)^{1+\beta}\le C\zeta^{\beta/2}.
\]

\emph{Step 3: entering \(S\) and \(S'\).} Let \(\xi\le\zeta/100\), \(S_\xi=\{x\in S:\dist(x,\partial S)\ge\xi\}\), and \(S'_\xi\) in the same way. We show that for \(\eta\le\xi\)
\begin{equation}\label{eq:enter}
 \Prob\bigl(\Conn_\eta(S,S';U_\zeta)\setminus\Conn_\eta(S_\xi,S'_\xi;U_{\zeta/2})\bigr)\le\phi_\zeta(\xi),\qquad\phi_\zeta(\xi)\to0\text{ as }\xi\to0,
\end{equation}
where \(\zeta\) is small compared with \(t_0\) and the widths of \(S\) and \(S'\). Replace first \(S\) by \(S_\xi\) and \(U_\zeta\) by \(U_{3\zeta/4}\), then \(S'\) by \(S'_\xi\) and \(U_{3\zeta/4}\) by \(U_{\zeta/2}\). We write the first replacement, with \(U_{\zeta/2}\) for \(U_{3\zeta/4}\).

Let \(b_1,b_2,\dots\) be \(O(1/\xi)\) squares of side \(8\xi\) with centres on \(\partial S\) that cover the points of \(\partial S\) at distance \(\ge\zeta\) from \(\partial U\). Each \(b_i\) meets \(S_\xi\) and lies in \(U_{\zeta/2}\). Open them one after the other. When all are open, \(S_\xi\) and \(S'\) are joined in \(U_{\zeta/2}\), since a path from \(S'\) to \(S\) in \(U_\zeta\) arrives in some \(b_i\). So on the event in question there is a first \(b_j\) whose opening joins \(S_\xi\) to \(S'\) in \(U_{\zeta/2}\). Take a joining path. The last of the squares \(b_1,\dots,b_j\) that it visits before it reaches \(S'\) is \(b_j\), because for \(i<j\) \(b_i\) meets \(S_\xi\) and is open. So a path \(\pi\), open in \(\omega^0_\eta\), goes from \(b_j\) to \(S'\) in \(U_{\zeta/2}\) and avoids \(S_\xi\) and \(b_1,\dots,b_{j-1}\).

Let \(t\) be the distance from \(b_j\) to the nearest vertex of \(\partial S\), \(t'=\min(t,\zeta/8)\) and \(G=\sB(b_j,t'/2)\setminus S_\xi\), a half-disc if \(t\ge50\xi\). \(\pi\) cuts \(G\setminus b_j\) into two sides. On each side a closed path of \(\omega^0_\eta\) joins \(b_j\) to \(\partial\sB(b_j,t'/2)\). Otherwise an open path in \(G\) joins \(\pi\) to \(S_\xi\) or to some \(b_i\), \(i<j\), and \(S_\xi\) is joined to \(S'\) already when \(b_1,\dots,b_{j-1}\) are open. So there are three arms \(\Cc\Oo\Cc\) in a half-plane from scale \(8\xi\) to \(t'/2\), and one arm, contained in \(\pi\), from \(2t'\) to \(\zeta/8\). Summing as in Step 2 we get the bound \(C(\xi/\zeta)^{\beta/2}+C\xi^{-1}(\xi/\zeta)^{1+\beta}\).

\emph{Step 4: compactness.} Suppose that \(\Prob(\omega^0_\eta\in\Conn_\eta,\ \omega_\infty\notin\Conn_\infty)\ge3p>0\) along a sequence \(\eta\to0\). Choose \(\zeta\) and then \(\xi\) such that the bounds in \eqref{eq:walls} and \eqref{eq:enter} are at most \(p\). Then
\[
 \cG_\eta=\{\omega^0_\eta\in\Conn_\eta(S_\xi,S'_\xi;U_{\zeta/2}),\ \omega_\infty\notin\Conn_\infty(S,S';U)\}
\]
has probability \(\ge p\). On \(\cG_\eta\) let \(\gamma_\eta\) be an open self-avoiding path from \(S_\xi\) to \(S'_\xi\) in \(U_{\zeta/2}\), chosen by a fixed rule, and otherwise a constant path.

By the BK inequality \(k\) disjoint open crossings of \(A(z;s,t)\) have probability \(\le C^k(s/t)^{\beta k}\). So the laws of the curves \(\gamma_\eta\), suitably parametrized, are tight for the uniform distance \cite[Theorem~1.2]{AB}. Along a subsequence \((\omega^0_\eta,\omega_\infty,\gamma_\eta,\1_{\cG_\eta})\) converges in law. An element of \(\cH\) does not determine the lattice configuration, so we carry the latter along: apply Skorokhod's theorem to this quadruple and then take the conditional law of the lattice configuration given the quadruple. So we may assume that on some probability space
\[
 (\omega^0_\eta,\omega_\infty^{(\eta)},\gamma_\eta,\1_{\cG_\eta})\to(\omega_\infty,\omega_\infty,\gamma_\infty,\1_{\cG})\quad\text{almost surely},
\]
where \(\omega_\infty^{(\eta)}\) is the copy of \(\omega_\infty\) at mesh \(\eta\). Both first components have the same limit, since \(\omega^0_\eta\to\omega_\infty\) in probability. \(\Prob(\cG)\ge p\). In Step 5 we show that on \(\cG\), up to probability \(p/2\), \(\gamma_\infty\) gives a quad \(R\in\omega_\infty\) as in the definition of \(\Conn_\infty\). So \(\Prob(\cG,\ \omega_\infty\in\Conn_\infty)\ge p/2\). \(\Conn_\infty\) is open, so \(\Prob(\cG_\eta,\ \omega^{(\eta)}_\infty\in\Conn_\infty)\ge p/4\) for some \(\eta\) of the sequence. This contradicts the definition of \(\cG_\eta\).

\emph{Step 5: the limit curve is in a crossed quad.} On \(\cG\), \(\gamma_\infty\) is a curve from a point \(y\in S_\xi\) to a point \(y'\in S'_\xi\), at distance \(\ge\zeta/2\) from \(\partial U\). Its trace is a locally connected continuum, so it contains a simple arc from \(y\) to \(y'\). Let \(x\) be the last point of this arc on \(\partial\sB(y,\xi/2)\), and \(x'\) the first point after \(x\) on \(\partial\sB(y',\xi/2)\). Let \(\gamma'\) be the closed part of the arc from \(x\) to \(x'\). So \(x\in\inte S\), \(x'\in\inte S'\), and \(\gamma'\) has distance \(\ge\xi/2\) from \(y\) and \(y'\).

Let \(\cT\subset U\) be a closed topological disc with polygonal boundary that contains \(\gamma'\) in its interior, so thin that there are disjoint cross-cuts \(c_1\subset\inte S\) and \(c_3\subset\inte S'\) of \(\cT\) which separate \(x\) from \(x'\) in \(\cT\), in the order \(x,c_1,c_3,x'\). Let \(R\) be the quad cut out of \(\cT\) by \(c_1\) and \(c_3\), with \(\partial_1R=c_1\) and \(\partial_3R=c_3\). We take \(\cT,c_1,c_3\) polygonal with rational vertices. Let \(w>0\) be rational and so small that \(8w<\xi\), the \(4w\)-neighbourhood of \(\gamma'\) is in \(\cT\), and \(\sB(x,4w)\) and \(\sB(x',4w)\) do not meet \([R]\). Each path in the \(4w\)-neighbourhood of \(\gamma'\) from \(\sB(x,w)\) to \(\sB(x',w)\) crosses \(R\).

The choice can be made measurably. Let \(w^*\) be the supremum of the \(w\) for which an arc and rational \(\cT,c_1,c_3\) with these properties exist. \(\{w^*>u\}\) is a projection of a Borel set, so it is universally measurable, and \(w^*>0\) on \(\cG\). Let \(w\) be the first element of a fixed enumeration of the rationals in \((0,1)\) with \(w^*/2<w<w^*\).

Cut \(\gamma_\infty\) into finitely many closed pieces \(I_1,\dots,I_m\) of diameter \(\le w/10\), and \(\gamma_\eta\) into the corresponding pieces \(I_i^\eta\). Let \(J=\{i:I_i\cap\gamma'\ne\emptyset\}\). The closed sets \(I_i\cap\gamma'\), \(i\in J\), cover the connected set \(\gamma'\). So the graph on \(J\) in which \(i\sim k\) if \(I_i\cap I_k\cap\gamma'\ne\emptyset\) is connected. For each such pair fix a point \(z\) in the intersection. Let \(\delta\) be much smaller than \(w\). For small \(\eta\) both \(I_i^\eta\) and \(I_k^\eta\) come within \(\delta/4\) of \(z\), say at parameters \(u<v\) of \(\gamma_\eta\).

\emph{Claim. If no square of the grid \((\delta/2)\Z^2\), enlarged to side \(2\delta\), has six arms \(\Oo\Oo\Cc\Oo\Oo\Cc\) to distance \(w/2\) with pairwise vertex-disjoint open arms, then \(I_i^\eta\) and \(I_k^\eta\) are joined by an open path in \(\sB(z,w)\).} If \(\gamma_\eta\) stays in \(\sB(z,w/2)\) between \(u\) and \(v\), this is clear. Otherwise \(\gamma_\eta\) has four pieces that join the \(\delta\)-square at \(z\) to \(\partial\sB(z,w/2)\): before \(u\), after \(u\), before \(v\) and after \(v\), since \(y\) and \(y'\) are at distance \(>w\) from \(z\). They belong to one self-avoiding path, so outside the square no two share a vertex. Let \(\cK\) and \(\cK'\) be the open clusters of \(\sB(z,w/2)\) that contain \(\gamma_\eta(u)\) and \(\gamma_\eta(v)\). If \(\cK=\cK'\) we are done. If not, \(\cK\) contains the first two pieces and \(\cK'\) the last two. Two disjoint clusters cannot cross each other, so the two pieces of \(\cK\) are neighbours in the cyclic order. A closed path separates \(\cK\) from \(\cK'\) in \(\sB(z,w/2)\). It passes between \(\gamma_\eta(u)\) and \(\gamma_\eta(v)\), so through the square, and has one arm in each of the two sectors between a piece of \(\cK\) and a piece of \(\cK'\). These are the six arms.

By (E5) the probability that some such square in \(U\) has these arms is at most \(C_U\delta^{-2}(\delta/w)^{2+\beta}\). Choose a deterministic \(w_0\) with \(\Prob(\cG,w<w_0)\le p/4\), and then \(\delta\) so small that this bound with \(w_0\) in place of \(w\) is \(\le p/8\). So with probability \(\ge\Prob(\cG)-p/2\) the following holds for infinitely many \(\eta\) of the sequence: \(\cG\) occurs and all pairs \(i\sim k\) in \(J\) are joined as in the claim. Then an open path of \(\omega^0_\eta\) in the \(2w\)-neighbourhood of \(\gamma'\) goes from \(\sB(x,w)\) to \(\sB(x',w)\), so \(R\in\omega^0_\eta\). As \(\{\omega:R\in\omega\}\) is closed, \(R\in\omega_\infty\).
\end{proof}

\paragraph{Quads and conventions at the boundary.} Let \(\cQ^*\) be the set of quads in \(D\) whose boundary consists of finitely many horizontal and vertical dyadic segments, with the four marked points in the interiors of sides. It is dense. For \(Q\in\cQ^*\) let \(S_1,S_3\) be thin closed collars outside \([Q]\) along \(\partial_1Q\) and \(\partial_3Q\), which touch \([Q]\) only along these arcs, and let \(U\) be the interior of \([Q]\cup S_1\cup S_3\). Then ``\(Q\) is crossed by \(\omega^0_\eta\)'' is the event \(\Conn_\eta(S_1,S_3;U)\), up to conventions: \(\partial Q\) may lie on lattice lines, and on \(\Tr\) a crossing may use hexagons that are partly outside \([Q]\).

These conventions do not matter in the limit. Call \emph{outer crossing} an open path within \(2\eta\) of \([Q]\) that comes within \(2\eta\) of \(\partial_1Q\) and of \(\partial_3Q\). Every convention for ``\(Q\) is crossed'' lies between the event \(\Conn_\eta((S_1)_\xi,(S_3)_\xi;U_{\zeta/2})\), whose paths pass through \(\partial_1Q\) and \(\partial_3Q\) and stay at distance \(\ge\zeta/2\) from \(\partial U\), and the outer crossing. Steps 2 and 3 hold for the outer crossing with the same proof, as all arms start at a scale \(\ge\xi\ge2\eta\). In Step 2 replace \(S_1,S_3\) by their unions with the \(2\eta\)-neighbourhoods of \(\partial_1Q,\partial_3Q\), and shift the wall by \(2\eta\). A path that ends within \(2\eta\) of \(\partial_1Q\), at distance \(\ge\zeta\) from \(\partial U\), enters one of the squares of side \(8\xi\) of Step 3. So all conventions agree up to probability \(C\zeta^{\beta/2}+\phi_\zeta(\xi)\) for small \(\eta\), that is, up to \(o(1)\). The same holds for paths that run along the boundary of one of the boxes \(B(e_k)\) in the next section.
\section{The near-critical and dynamical limits}\label{sec:window}

\subsection{Marks}

For dyadic \(\eps\) an element \(e\) is \(\eps\)-\emph{important} in \(\omega\) if it lies in a half-open square \(\square_e\) of the grid \(\eps\Z^2\) and has four alternating arms to \(\partial\widetilde\square_e\), where \(\widetilde\square_e\) is the concentric square of side \(3\eps\). \(P^\eps(\omega)\) is the set of \(\eps\)-important elements. So \(Z_\omega(e)\ge3\eps\) implies \(e\in P^\eps(\omega)\), which implies \(Z_\omega(e)\ge\eps-\eta\). Also \(P^{2\eps}(\omega)\subset P^\eps(\omega)\), because the square of side \(6\eps\) for the coarser grid contains the one of side \(3\eps\) for the finer grid. Let
\[
 \mu^\eps_\eta=\re\sum_{e\in P^\eps(\omega^0_\eta)}\delta_e .
\]
By Theorem~\ref{th:pivotal} for the annuli \(\widetilde\square\setminus\square\) on \(\Z^2\), and by \cite[Theorem~4.3]{GPSpiv} on \(\Tr\), there is a measurable map \(\mu^\eps\) from \(\cH\) to measures on \(\cl{D_M}\), the same for both lattices, such that in every coupling with \(\omega^0_\eta\to\omega_\infty\) almost surely
\begin{equation}\label{eq:pivlimit}
 \mu^\eps_\eta\to c_{\mathbb L}\,\mu^\eps(\omega_\infty)\ \text{ weakly on }\cl{D_M},\text{ in probability},\qquad c_{\Tr}=1,\quad c_{\Z^2}=\kappa .
\end{equation}
On \(\Tr\) the theorem is stated as joint convergence in law of \((\omega^0_\eta,\mu^\eps_\eta)\) to \((\omega_\infty,\mu^\eps(\omega_\infty))\). As the second component of the limit is a function of the first, this gives convergence in probability in every such coupling. By (E2), \(\Prob(e\in P^\eps(\omega^0_\eta))\le C\alpha_4(\eta,\eps)\), so
\begin{equation}\label{eq:first}
 \E\mu^\eps_\eta(V)\le C_\eps\,\area(V^{\eta}),\qquad C_\eps=C/\alpha_4(\eps,1),
\end{equation}
where \(V^\eta\) is the \(\eta\)-neighbourhood of \(V\).

Fix the window \(L\). In the near-critical case let
\[
 \Pi^\eps_\eta=\{(e,|V_e|):e\in P^\eps(\omega^0_\eta)\cap D_M,\ |V_e|\le L\} .
\]
In the dynamical case \(\Pi^\eps_\eta\) is the set of \((e,u,\chi)\) such that \(e\in P^\eps(\omega^0_\eta)\cap D_M\) is refreshed at time \(u\le L\) with the result \(\chi\in\{\text{open},\text{closed}\}\). The points of \(\Pi^\eps_\eta\) are called \emph{marks}.

\begin{lemma}\label{le:poisson}
\((\omega^0_\eta,(\Pi^\eps_\eta)_\eps)\) converges in law to \((\omega_\infty,(\Pi^\eps_\infty)_\eps)\). Given \(\omega_\infty\), \(\Pi^\eps_\infty\) is a Poisson process on \(D_M\times[0,L]\) with intensity \(2c_{\mathbb L}\mu^\eps(\omega_\infty)\otimes dv\) in the near-critical case, and with intensity \(c_{\mathbb L}\mu^\eps(\omega_\infty)\otimes du\otimes(\text{fair coin})\) in the dynamical case. For \(\eps'<\eps\), \(\Pi^\eps_\infty\) and \(\Pi^{\eps'}_\infty\setminus\Pi^\eps_\infty\) are independent given \(\omega_\infty\), and the second one has the intensity with \(\mu^{\eps'}-\mu^\eps\) in place of \(\mu^\eps\).
\end{lemma}

\begin{proof}
Given \(\omega^0_\eta\) the variables \(|V_e|\) are independent and uniform on \([0,1/(2\re)]\). So for continuous \(f\ge0\) on \(\cl{D_M}\times[0,L]\)
\[
 \E\Bigl[e^{-\sum_{\Pi^\eps_\eta}f}\Bigm|\omega^0_\eta\Bigr]=\prod_{e}\Bigl(1-2\re\int_0^L(1-e^{-f(e,v)})\,dv\Bigr)=\exp\Bigl(-2\iint(1-e^{-f})\,dv\,d\mu^\eps_\eta+o(1)\Bigr)
\]
in probability, with the product over \(e\in P^\eps(\omega^0_\eta)\cap D_M\), since \(\re\to0\) and \(\mu^\eps_\eta(D_M)\) is tight. By \eqref{eq:pivlimit} this converges in probability to the Laplace functional of the claimed process. For finitely many \(\eps\) use the disjoint sets \(P^{\eps'}\setminus P^\eps\) in the same way. The dynamical case is the same, since the probability that an element of \(P^\eps(\omega^0_\eta)\cap D_M\) is refreshed twice is at most \(C_\eps M^2\eta^{-2}\alpha_4(\eta,1)(L\re)^2\to0\).
\end{proof}

By \eqref{eq:first} \(\E\mu^\eps(\omega_\infty)(V)\le C_\eps\area(V)\). So almost surely no point of \(\Pi^\eps_\infty\) is on a dyadic line, and the times of the points are different and not equal to a given number.

\subsection{Changing finitely many marks}

For a set \(A\) of marks and a map \(\chi:A\to\{\text{open},\text{closed}\}\) let \(\sigma_\eta[A,\chi]\) be \(\omega^0_\eta\) with the elements of \(A\) put in the state \(\chi\). The next lemma is deterministic. It expresses a crossing of \(\sigma_\eta[A,\chi]\) through connections of the critical configuration.

\begin{lemma}\label{le:graph}
Let \(Q\in\cQ^*\), let \(e_1,\dots,e_n\in P^\eps(\omega^0_\eta)\), and let \(r,\rho\) be dyadic with \(10\eta\le r\le\rho/1000\) and \(\rho\le\eps\). For \(x\in D\) let \(B(x)\) be the closed square of side \(3r\) concentric with the square of the grid \(r\Z^2\) that contains \(x\), and \(A(x)\) the annulus between \(B(x)\) and the concentric square of side \(\rho/10\). Assume that
\begin{enumerate}[label=\textup{(g\arabic*)}]
\item the \(e_i\) have mutual distance \(\ge\rho\) and distance \(\ge\rho\) from \(\partial Q\);
\item no annulus \(A(e_i)\) contains six disjoint arms \(\Oo\Cc\Oo\Cc\Oo\Cc\) of \(\omega^0_\eta\).
\end{enumerate}
Let \(\sigma\) agree with \(\omega^0_\eta\) off \(\{e_1,\dots,e_n\}\), and let \(s_i\) be the state of \(e_i\) in \(\sigma\). Let \(\mathfrak G\) be the graph whose vertices are \(\partial_1\), \(\partial_3\) and those \(i\) with \(e_i\in[Q]\), where two vertices are joined if \(\omega^0_\eta\) has an open path in \([Q]\setminus\bigcup_k\inte B(e_k)\) that joins the corresponding sets \(\partial_1Q\), \(\partial_3Q\), \(B(e_i)\). Then \(\sigma\) crosses \(Q\) if and only if \(\mathfrak G\) has a path from \(\partial_1\) to \(\partial_3\) all of whose inner vertices \(i\) have \(s_i=\text{open}\).
\end{lemma}

Any convention for crossings may be used here, if it is the same for ``\(\sigma\) crosses \(Q\)'' and for the paths in \(\mathfrak G\). Conventions differ only within \(2\eta\) of \(\partial Q\), far from the \(e_i\). The edges of \(\mathfrak G\) are events of \(\omega^0_\eta\).

\begin{proof}
As \(e_i\in P^\eps(\omega^0_\eta)\), \(Z_{\omega^0}(e_i)\ge\eps-\eta\). By (g2) at most two open clusters of \(\omega^0_\eta\cap A(e_i)\) cross \(A(e_i)\). The open arms of the two endpoints of \(e_i\) cross \(A(e_i)\) in different clusters, since otherwise the endpoints would be joined in \(\sB(e_i,\eps/2)\setminus\{e_i\}\). This gives the following.

\((*)\) \emph{Exactly two clusters \(K_i,K_i'\) cross \(A(e_i)\), and each of them is joined to one endpoint of \(e_i\) by open elements different from \(e_i\) inside the outer square of \(A(e_i)\).}

On \(\Tr\) read this for two open neighbours of \(e_i\) in different clusters. A third such neighbour, with an arm across \(A(e_i)\) in a third cluster, is excluded by (g2).

\emph{If.} Let \(\partial_1,i_1,\dots,i_m,\partial_3\) be a path in \(\mathfrak G\) with all \(s_{i_k}\) open, and let \(\pi_0,\dots,\pi_m\) be open paths of \(\omega^0_\eta\) for its steps. The last piece of \(\pi_{k-1}\) and the first piece of \(\pi_k\) at \(B(e_{i_k})\) cross \(A(e_{i_k})\), because the other ends of these paths are at distance \(\ge\rho/2\). So by \((*)\) both are joined to endpoints of \(e_{i_k}\) inside the outer square, without use of \(e_{i_k}\). No other \(e_i\) is in this square, and the paths \(\pi_k\) do not meet the interiors of the boxes. So all these open elements are open in \(\sigma\), and so is \(e_{i_k}\). Hence \(\sigma\) crosses \(Q\).

\emph{Only if.} Let \(\pi\) be a \(\sigma\)-open crossing of \(Q\). Between visits to different boxes, and before and after a visit to \(B(e_i)\), \(\pi\) crosses \(A(e_i)\). Let \(s_i\) be closed, and consider a piece of \(\pi\) that enters the outer square of \(A(e_i)\), visits \(B(e_i)\) and leaves the outer square. It crosses \(A(e_i)\) twice, in clusters \(K,\hat K\in\{K_i,K_i'\}\), since inside the outer square \(\sigma\) and \(\omega^0_\eta\) agree except at \(e_i\). If \(K\ne\hat K\), the piece and \((*)\) join the two endpoints of \(e_i\) inside the outer square without \(e_i\), against \(Z_{\omega^0}(e_i)\ge\eps-\eta\). So \(K=\hat K\), and we replace the part of the piece between two points of \(K\) by a path in \(K\subset A(e_i)\), which avoids \(B(e_i)\). After finitely many replacements the crossing visits only boxes with \(s_i\) open. Its parts between consecutive visits to different boxes, and at the ends, lie outside the interiors of all boxes, so they are open in \(\omega^0_\eta\). They are steps of \(\mathfrak G\).
\end{proof}

\begin{lemma}\label{le:good}
Let \(e_1,\dots,e_n\) be the elements of \(\Pi^\eps_\eta\). For \(\eta\le r/10\) the probability that \textup{(g1)} or \textup{(g2)} fails is at most \(\delta_\eps(\rho)+CM^2r^{-2}(r/\rho)^{2+\beta}\), where \(\delta_\eps(\rho)\to0\) as \(\rho\to0\) and \(\delta_\eps(\rho)\), which depends on \(Q\), \(L\) and \(M\), does not depend on \(\eta\le\rho\).
\end{lemma}

\begin{proof}
For (g2) use (E5) for the annuli \(A(x)\) of all \(O(M^2r^{-2})\) grid squares. For (g1), the expected number of marks within \(\rho\) of \(\partial Q\) is at most \(C_{\eps,Q}L\rho\) by \eqref{eq:first}. By independence of disjoint sets and (E2) the expected number of pairs \(e\ne f\) in \(X\cap P^\eps(\omega^0_\eta)\cap D_M\) with \(|e-f|\le\rho\) is at most
\[
 \frac{CM^2q^2}{\eta^2}\sum_{\text{dyadic }s\le\rho}\Bigl(\frac s\eta\Bigr)^2\alpha_4(\eta,s)^2\alpha_4(s,\eps)\le C_\eps M^2L^2\sum_{s\le\rho}\frac{s^2}{\alpha_4(s,1)}\le C_\eps M^2L^2\rho^\beta. \qedhere
\]
\end{proof}

\begin{proposition}\label{pr:cutoff}
Take a coupling in which the convergence of Lemma~\ref{le:poisson} is almost sure. Number the marks of \(\Pi^\eps_\infty\) in the order of their times as \(m_1,\dots,m_n\) and those of \(\Pi^\eps_\eta\) so that they converge to \(m_1,\dots,m_n\). For \(A\subset\{1,\dots,n\}\) and \(\chi:A\to\{\text{open},\text{closed}\}\), \(\sigma_\eta[A,\chi]\) converges in probability in \(\cH_D\) to an element \(\Phi^\eps[A,\chi]\). It is a measurable function of \(\omega_\infty\), the numbered positions of the marks, \(A\) and \(\chi\). The function does not depend on the lattice, in this sense: if \(\omega_\infty\) together with the numbered positions has the same law for two lattices, possibly with different windows \(L\), then the functions agree almost surely.
\end{proposition}

\begin{proof}
A coupling as required exists by Skorokhod's theorem, where the lattice configurations are carried along as in Step 4 of the proof of Lemma~\ref{le:conn}. Let \(Q\in\cQ^*\). We apply Lemma~\ref{le:graph} to the marks in \(A\) only. The other marks keep the state that they have in \(\omega^0_\eta\) and play no role.

For fixed dyadic \(r\) the boxes \(B(e_i)\) are constant for small \(\eta\), since the points of \(\Pi^\eps_\infty\) are not on dyadic lines. There are finitely many possible positions of the boxes, and for each of them the graph \(\mathfrak G\) is given by finitely many events \(\Conn_\eta\): for two boxes let \(U\) be the interior of \([Q]\) minus the other boxes, and for \(\partial_1,\partial_3\) use collars as in Section~\ref{sec:conn}. By Lemma~\ref{le:conn} their indicators converge in probability to those of the events \(\Conn_\infty\). Let \(g_{Q,r}(\omega_\infty,\Pi^\eps_\infty,A,\chi)\) be the indicator of the event that the graph defined by the events \(\Conn_\infty\) has a path as in Lemma~\ref{le:graph}. Put \(g_{Q,r}=0\) if two of the boxes meet or one of them meets \(\partial Q\). By Lemmas \ref{le:graph} and \ref{le:good}
\[
 \limsup_{\eta\to0}\Prob\bigl(\1[\sigma_\eta[A,\chi]\text{ crosses }Q]\ne g_{Q,r}\bigr)\le\delta_\eps(\rho)+CM^2r^\beta\rho^{-2-\beta} .
\]
Choose first \(\rho\) and then \(r\) small. So \(g_{Q,r}\) is a Cauchy sequence in probability as \(r\to0\), with a limit \(g_Q\), and \(\1[\sigma_\eta[A,\chi]\text{ crosses }Q]\to g_Q\) in probability. The formulas for \(g_{Q,r}\) do not mention the lattice, and they use the marks only through their numbered positions. So \(g_Q\) depends only on the joint law of \(\omega_\infty\) and these positions.

\(\cH_D\) is compact, so the laws of the \(\sigma_\eta\) are tight. Let \(\sigma_\infty\) be a limit in law along a subsequence, jointly with all the data and all \(g_Q\), \(Q\in\cQ^*\), realized as an almost sure limit. If \(g_Q=1\), then \(Q\in\sigma_\eta\) for infinitely many \(\eta\) of a subsequence, so \(Q\in\sigma_\infty\). If \(Q\in\sigma_\infty\) and \(Q'<Q\), \(Q'\in\cQ^*\), then \(Q'\in\sigma_\eta\) for all small \(\eta\), so \(g_{Q'}=1\). So almost surely, for every quad \(Q\), \(Q\in\sigma_\infty\) if and only if \(g_{Q'}=1\) for all \(Q'<Q\) in \(\cQ^*\). Here ``if'' uses that \(\sigma_\infty\) is closed. So \(\sigma_\infty\) is a function of the data, the same for each subsequence. This gives convergence in probability.
\end{proof}

\subsection{Proof of Theorem~\ref{th:main}}

\emph{Near-critical case.} Fix \(L\) and a coupling as in Proposition~\ref{pr:cutoff}, for all dyadic \(\eps\) at the same time. Let \(\omega^{\lambda,\eps}_\eta\) be \(\omega^0_\eta\) with some of the marks \((e,v)\in\Pi^\eps_\eta\) changed: for \(\lambda>0\) the marks with \(v\le\lambda\) are put in the state open, and for \(\lambda<0\) the marks with \(v<|\lambda|\) are put in the state closed. These are the rules of \(\omega^\lambda_\eta\) (Section~\ref{sec:stab}). So \(\omega^\lambda_\eta\) and \(\omega^{\lambda,\eps}_\eta\) agree at all marks, for every \(\lambda\in[-L,L]\). As a function of \(\lambda\), \(\omega^{\lambda,\eps}_\eta\) is piecewise constant and right-continuous, and it jumps only at the points \(\pm v\), \((e,v)\in\Pi^\eps_\eta\). Its finitely many values converge in probability by Proposition~\ref{pr:cutoff}, and the jump times converge to different limits. So \(\lambda\mapsto\omega^{\lambda,\eps}_\eta\) converges in probability in \(\Sk([-L,L])\) to a process \(Y^\eps\), given by \(Y^\eps(\lambda)=\Phi^\eps[\{i:v_i\le\lambda\},\text{open}]\) for \(\lambda>0\), \(Y^\eps(0)=\Phi^\eps[\emptyset]\) and \(Y^\eps(\lambda)=\Phi^\eps[\{i:v_i<|\lambda|\},\text{closed}]\) for \(\lambda<0\).

\(\omega^\lambda_\eta\) and \(\omega^{\lambda,\eps}_\eta\) are in \(\Omega_L\), and they agree at every \(e\in D_M\) with \(Z_{\omega^0}(e)\ge3\eps\), because such an \(e\) is in \(P^\eps(\omega^0_\eta)\). Corollary~\ref{co:metric} holds for all pairs in \(\Omega_L\) at the same time. So for each \(\delta>0\), uniformly in \(\eta\le\eps/4\),
\begin{equation}\label{eq:uniform}
 \Prob\Bigl(\sup_{|\lambda|\le L}d_\cH(\omega^\lambda_\eta,\omega^{\lambda,\eps}_\eta)>\delta\Bigr)\le\psi_\delta(3\eps) .
\end{equation}
So for \(\eps'<\eps\) the probability that \(\sup_\lambda d_\cH(\omega^{\lambda,\eps}_\eta,\omega^{\lambda,\eps'}_\eta)>2\delta\) is at most \(\psi_\delta(3\eps)+\psi_\delta(3\eps')\). Both processes jump at points of \(\Pi^{\eps'}_\eta\) only, so this passes to the limit \(\eta\to0\), and \((Y^\eps)\) is a Cauchy sequence in probability for the uniform distance. Let \(Y\) be its limit, a c\`adl\`ag process. By \eqref{eq:uniform} \(\lambda\mapsto\omega^\lambda_\eta\) converges in probability to \(Y\) in \(\Sk([-L,L])\). For fixed \(\lambda\), almost surely no \(Y^\eps\) jumps at \(\lambda\), so \(\omega^\lambda_\eta\to Y(\lambda)\) in probability.

\emph{The constant.} \(Y\) is a function of the data \((\omega_\infty,(\Pi^\eps_\infty)_\eps)\) in the window \([0,L]\), and by Proposition~\ref{pr:cutoff} this function does not depend on the lattice. The map \(v\mapsto\kappa v\) turns a Poisson process on \(D_M\times[0,L]\) with intensity \(2\kappa\mu^\eps(\omega_\infty)\otimes dv\) into one on \(D_M\times[0,\kappa L]\) with intensity \(2\mu^\eps(\omega_\infty)\otimes dv\). So the data of \(\Z^2\) in the window \(L\) have the law of the data of \(\Tr\) in the window \(\kappa L\) with all times divided by \(\kappa\). This keeps the positions and the order of the marks. \(Y^\eps\) uses only the order of the \(v_i\) and of \(|\lambda|\). So the limit on \(\Z^2\) has the law of \(\lambda\mapsto W(\kappa\lambda)\), \(|\lambda|\le L\), where \(W\) is the limit on \(\Tr\) for the window \(\kappa L\). \(L\) is arbitrary, and convergence on \([-L,L]\) for all \(L\) gives convergence in \(\Sk(\R)\).

\emph{Dynamical case.} Let \(\omega^\eps_\eta(t)\) be \(\omega^0_\eta\) with each marked element put in the state of its last mark up to time \(t\). The rest is the same, with the intensity \(c_{\mathbb L}\mu^\eps(\omega_\infty)\otimes du\otimes(\text{fair coin})\). \qed

\subsection{Remarks}

(1) The near-critical parameter \(\lambda'\) of \cite{GPSnc} is defined by \(p=\frac12+\frac12\lambda'\re+O(\re^2)\), so the limit there is \(W(\lambda'/2)\).

(2) The lattice enters through \eqref{eq:pivlimit} only. If the constant there depended on \(\eps\), the limit on \(\Z^2\) would not be a time change of the one on \(\Tr\).

(3) No bound is applied to the law of a configuration in which only the marks are changed. This law is not a product measure. All arm events are read in \(\omega^0\), or concern the existence of a configuration in \(\Omega_L\) with some property, which is an event of independent pairs.

(4) Properties of the laws of \(W\) and \(W^{\mathrm{dyn}}\) pass to \(\Z^2\) with \(\kappa\lambda\) and \(\kappa t\) in place of \(\lambda\) and \(t\), for example the conformal covariance and the Markov property proved in \cite[Sections 10 and 11]{GPSnc}. We only quote them.
\section{The minimal spanning tree: preparations}\label{sec:tree}

\subsection{The space of trees}\label{sec:treespace}

\(\hat{\mathbb C}\) is the plane with the point \(\infty\) and the spherical metric, which is at most twice the Euclidean metric. The outside of \(D_R\) has diameter \(\le C/R\). An \emph{immersed tree} with \(\ell\) leaves is a continuous map from a finite reference tree with \(\ell\) leaves to \(\hat{\mathbb C}\), up to reparametrization. Edges of the reference tree may be mapped to points. The distance of two immersed trees is the uniform one, after passing to a common reference tree. \(\Omega\) is the space of families \(F=(F^{(\ell)})_{\ell\ge1}\), where \(F^{(\ell)}\) is a closed set of immersed trees with \(\ell\) leaves, subject to the consistency conditions of an \emph{essential spanning forest} \cite[Definition~2.2]{GPSmst}, \cite{ABNW}, with the metric
\[
 d_\Omega(F,F')=\sum_{\ell\ge1}2^{-\ell}\,d_{\mathrm{Hausdorff}}(F^{(\ell)},F'^{(\ell)}) .
\]
This space is complete. We regard \(\MST_\eta\) as an element of \(\Omega\): \(\MST_\eta^{(\ell)}\) is the closure of the set of the finite subtrees \(T(x_1,\dots,x_\ell)\) spanned by vertices \(x_1,\dots,x_\ell\). Repetitions are allowed, and \(T(x,\dots,x)\) is a constant map.

\begin{lemma}[moving a leaf]\label{le:leaf}
Let \(T\) be an immersed tree with leaves \(x_1,\dots,x_\ell,y\), and let the path in \(T\) from \(x_\ell\) to \(y\) have diameter \(\le d\). Then the distance of \(T(x_1,\dots,x_\ell)\) and \(T(x_1,\dots,x_{\ell-1},y)\) is at most \(2d\).
\end{lemma}

\begin{proof}
Let \(\gamma\) be the path from \(x_\ell\) to \(y\). Change \(T\) into \(\tilde T\): \(\gamma\) is mapped to the point \(x_\ell\), and each branch of \(T\) that starts at a point \(b\) of \(\gamma\) starts with a shortest arc from \(x_\ell\) to \(b\) in the spherical metric. The points of this arc have distance \(\le d\) from \(b\), so this moves points by at most \(d\). In \(\tilde T\) the leaves \(x_\ell\) and \(y\) are the same point, so \(\tilde T(x_1,\dots,x_\ell)=\tilde T(x_1,\dots,x_{\ell-1},y)\). Both subtrees of \(T\) are moved by at most \(d\).
\end{proof}

\subsection{Paths in the tree}

With \(V_e=(U_e-\frac12)/\re\) we have \(\omega^\lambda=\{e:V_e\le\lambda\}\). A \(\lambda\)-\emph{cluster} is an open cluster of \(\omega^\lambda\). On \(\Z^2\) the following two facts are used all the time.
\begin{itemize}[leftmargin=2.6em]
\item[(T1)] The largest label on the tree path from \(u\) to \(v\) is at most the largest label on every other path from \(u\) to \(v\).
\item[(T2)] The tree path between two points of an open cluster of \(\omega^\lambda\) stays in this cluster. The same holds for clusters of \(\{V<t\}\).
\end{itemize}
Indeed, an edge \(f\) not in the tree is the maximum of the cycle that it closes with the tree. The proof is part of the next lemma. On \(\Tr\) the edge \(xy\) has the label \((V_x\vee V_y,V_x\wedge V_y)\), and (T1) and (T2) hold for the largest site label on the paths.

\begin{lemma}\label{le:circuits}
\begin{enumerate}[label=\textup{(\alph*)}]
\item For \(R,\alpha>0\) there is \(R'\) such that for small \(\eta\), with probability \(\ge1-\alpha\), every tree path between two points of \(D_R\) stays in \(D_{R'}\).
\item Almost surely \(\MST_\eta\) is one tree, and \textup{(T1)}, \textup{(T2)} hold.
\end{enumerate}
\end{lemma}

\begin{proof}
Let \(R_k=8^kR\), and let \(J_k\) be the event that \(\omega^0\) has an open circuit \(O\) in \(A(0;R_k,2R_k)\) and a closed circuit in \(A(0;2R_k,4R_k)\). The \(J_k\) are independent and \(\Prob(J_k)\ge c\) by (E1). For a large box \(\Lambda\) let \(\MST(\Lambda)\) be the minimal spanning tree of the finite graph in \(\Lambda\). It is a tree, and (T1), (T2) hold for it. On \(J_k\) the open cluster \(\cK\) of \(O\) in \(\omega^0\) lies in \(D_{4R_k}\). Suppose that the path of \(\MST(\Lambda)\) from \(u\) to \(v\), both in \(D_R\), leaves \(D_{4R_k}\), and let \(b\) and \(b'\) be its first and last vertex on \(O\). By (T2) with \(\lambda=0\) the path from \(b\) to \(b'\) stays in \(\cK\), and the rest is inside \(O\), a contradiction. So the path stays in \(D_{4R_k}\).

Let \(\Lambda_n\) increase to the plane. \(\MST(\Lambda_n)\cap\Lambda_m\) decreases in \(n\), since more cycles are considered. Almost surely some \(J_k\) occurs. So for all large \(n\) the path of \(\MST(\Lambda_n)\) from \(u\) to \(v\) stays in \(D_{4R_k}\), hence it is the same path for all large \(n\), and it is in \(\MST_\eta\). So \(\MST_\eta\) is connected, and it has no cycle. (T1) and (T2) pass to the limit in the same way. This proves (b), and (a) follows with \(R'=4\cdot8^KR\) and \((1-c)^K\le\alpha\). On \(\Tr\) two crossing site paths share a site, and the proof is the same.
\end{proof}

\subsection{High and low levels}

\begin{lemma}\label{le:high}
For \(a,M,\alpha>0\) there is \(\lambda_0\) such that for \(\lambda\ge\lambda_0\) and small \(\eta\), with probability \(\ge1-\alpha\), all rectangles of size \(2a\times a\) and \(a\times2a\) in \(D_M\) with vertices in \(\frac a4\Z^2\) are crossed in the long direction by open paths of \(\omega^\lambda\). The same holds with closed paths for \(\lambda\le-\lambda_0\).
\end{lemma}

\begin{proof}
All events are monotone in \(\lambda\), so it is enough to take \(\lambda=\pm\lambda_0\).

\emph{On \(\Tr\).} For \(p>\frac12\) let \(L(p)\) be the characteristic length of \cite{Nolin} for a fixed small parameter, in lattice units. Let \(\pi(m)\) be the critical probability of four alternating arms from a site to distance \(m\) at mesh \(1\), let \(n=1/\eta\), \(p=\frac12+\lambda\re\), so that \(p-\frac12=\lambda/(n^2\pi(n))\) up to a constant factor, and let \(0<\theta<1\). By (E2), \(m^2\pi(m)\ge c\theta^2n^2\pi(n)\) for all \(m\ge\theta n\). For \(m\le n\) this holds as \(\pi(m)\ge c\pi(n)\), and for \(m>n\) as \((m/n)^2\alpha_4(n,m)\ge c\). By \cite[Proposition~32]{Nolin}, \((p-\frac12)L(p)^2\pi(L(p))\le C\). So if \(L(p)\ge\theta n\), then \(\lambda\le C\theta^{-2}\). Hence \(L(p)\le\theta/\eta\) for \(\lambda>C\theta^{-2}\). By \cite[Lemma~37]{Nolin}, applied to closed sites, a rhombus of side \(ca/\eta\) is crossed by a closed path between two given opposite sides with probability at most \(C\exp(-ca/\theta)\). So with probability close to \(1\), if \(\theta\) is small, it is crossed in the other direction by an open path, and by \cite[Theorem~2]{Nolin} the same holds for parallelograms of a fixed shape in the long direction. A bounded number of such crossings contains a crossing of a \(2a\times a\) rectangle in the long direction. There are finitely many rectangles, so this proves the claim for \(\lambda>0\). For \(\lambda<0\) exchange the colours.

\emph{On \(\Z^2\).} For each of the finitely many rectangles \(\cR\), regarded as a quad to be crossed in the long direction, let \(\cR^+>\cR\) be a slightly longer and narrower rectangle. The set \(\{\omega:\cR^+\in\omega\text{ for all }\cR\}\) is closed. So by the result on \(\Tr\), applied to the rectangles \(\cR^+\), and by Theorem~\ref{th:main}(c) in \(D_{M+1}\), there is \(\lambda_1\) such that \(W(\lambda_1)\) contains all \(\cR^+\) with probability \(\ge1-\alpha/2\). Let \(\cU_\cR\) be an open set of quads that contains \(\cR^+\) and consists of quads \(Q\) with \(\cR\le Q\). The set \(\{\omega:\omega\cap\cU_\cR\ne\emptyset\text{ for all }\cR\}\) is open. On \(\eta\Z^2\) \(\omega^\lambda_\eta\) converges in law to \(W(\kappa\lambda)\). So with \(\lambda=\lambda_1/\kappa\) the probability that \(\omega^\lambda_\eta\) crosses all \(\cR\) is at least \(1-\alpha\) for small \(\eta\).

For closed paths use duality. The dual edges of the closed edges of \(\omega^{-\lambda}_\eta\) form a configuration on \(\eta\Z^2+(\frac\eta2,\frac\eta2)\) with the law of \(\omega^\lambda_\eta\). The shift by \((\frac\eta2,\frac\eta2)\) does not matter, because there is room between \(\cR^+\) and \(\cR\).
\end{proof}

\subsection{Two consequences of stability}

\begin{lemma}[at most two clusters at a mark]\label{le:six}
Let \(\varpi\le1\) and \(2\eta\le t\le\varpi/2\). The probability that there is \(e\in X\cap D_M\) such that some \(\sigma'\in\Omega_L\) has four alternating arms from \(e\) to distance \(\varpi\) and some \(\sigma\in\Omega_L\) has six disjoint arms \(\Oo\Cc\Oo\Cc\Oo\Cc\) in \(A(e;t,\varpi)\) is at most \(C(M,L,\varpi)\,t^{2\beta_L}\). In particular it tends to \(0\) with \(\eta\) if \(t=2\eta\).
\end{lemma}

\begin{proof}
Let \(W^k\) be the event that some \(\sigma\in\Omega_L\) has \(k\) disjoint alternating arms in \(A(e;t,\varpi)\), or an arm of a given colour if \(k=1\). The pairs \((\omega^0(z),\1\{z\in X\})\) are independent. The arms of one \(\sigma\) use disjoint sets of elements, and the pairs on the elements of an arm show that some \(\sigma\in\Omega_L\) has this arm. The same holds for four of the arms together. So six arms give disjoint occurrences of \(W^4\) and of two events \(W^1\). By Reimer's inequality and Lemmas \ref{le:stab} and \ref{le:onearm}, \(\Prob(W^6)\le C(L)\alpha_4(t,\varpi)(t/\varpi)^{2\beta_L}\). Four arms from \(e\) to distance \(t\) in some \(\sigma'\) depend on other elements and have probability \(\le C(L)\alpha_4(\eta,t)\). So the expected number of such \(e\) is at most \(CM^2\eta^{-2}q\,C(L)\alpha_4(\eta,t)\alpha_4(t,\varpi)(t/\varpi)^{2\beta_L}\le C(M,L)(t/\varpi)^{2\beta_L}/\alpha_4(\varpi,1)\).
\end{proof}

\begin{lemma}[four arms at the boundary of a square]\label{le:fourcircle}
Fix \(r\) and \(\varpi\), and let \(\eta\le\delta\le h\le\varpi\). Consider the squares of side between \(\varpi/4\) and \(\varpi/2\) with centres at the centres of the squares of the grid \(r\Z^2\) in \(D_M\), one square for each centre. The probability that some square \(b\) of the grid \(\delta\Z^2\) which meets the boundary of one of them has, for some \(\sigma\in\Omega_L\), four alternating arms around \(b\) from distance \(5\delta\) to distance \(h\) is at most \(C(L)M^2r^{-2}(\varpi/\delta)(\delta/h)^{1+c_0}\). For fixed \(r,\varpi,h\) it tends to \(0\) as \(\delta\to0\).
\end{lemma}

\begin{proof}
There are at most \(CM^2r^{-2}\varpi/\delta\) such squares \(b\). Use Lemma~\ref{le:stab} and \eqref{eq:upper4}.
\end{proof}
\section{A finite graph that approximates the tree}\label{sec:compare}

\subsection{The graph and its forest}

Let \(\nu\in(0,1)\) be a tolerance. Put \(s=c_1\nu\), \(R_1=1/(c_1\nu)\) and \(R_2=R_1+10\), with a small absolute constant \(c_1\). We choose, in this order, \(M\), \(\lambda<0\), \(\lambda'>0\), \(\eps\) and \(\varpi\). Each of them may be any value beyond a bound that depends on the earlier choices only:
\begin{equation}\label{eq:params}
 M\ge M_*(\nu),\quad\lambda\le\lambda_*(\nu,M),\quad\lambda'\ge\lambda'_*(\nu,M,\lambda),\quad\eps\le\eps_*(\nu,M,\lambda),\quad\varpi\le\varpi_*(\nu,M,\lambda,\lambda',\eps).
\end{equation}
\(M\) is an integer, and \(\eps\) and the scale \(\eps_1\) below are dyadic. \emph{With high probability} (w.h.p.) means with probability \(\ge1-\nu/100\) for each statement and for small \(\eta\).

The \emph{marks} of this section are
\[
 \cM=\cM(\lambda,\lambda',\eps)=\{e\in D_M:\lambda<V_e\le\lambda',\ e\in P^\eps(\omega^0)\} .
\]
The importance is the one in the critical configuration. The vertices of the graph \(\mathbf G_\eta\) are the \(\lambda\)-clusters. Its edges are the marks: \(e\in\cM\) joins the two \(\lambda\)-clusters that are next to \(e\) and reach distance \(\varpi/4\) from \(e\). On \(\Z^2\) these are the \(\lambda\)-clusters of the two endpoints of \(e\). By Lemma~\ref{le:importance} with \(r_0=\eps/2\) and the window \(L=|\lambda|\vee\lambda'\), if \(\varpi\le\varpi_*\), w.h.p.
\begin{equation}\label{eq:varpi}
 Z_\sigma(e)\ge\varpi\qquad\text{for all }e\in X\cap P^\eps(\omega^0)\cap D_M\text{ and all }\sigma\in\Omega_L .
\end{equation}
So for \(\sigma=\omega^\lambda\) two different clusters of \(\sB(e,\varpi)\setminus\{e\}\) next to \(e\) reach distance \(\varpi/4\), and by Lemma~\ref{le:six} with \(t=2\eta\) there is no third one w.h.p., since three of them would give six arms from \(e\) to distance \(\varpi/4\). So \(\mathbf G_\eta\) is well defined. The two clusters can be joined outside \(\sB(e,\varpi)\), so they can belong to one \(\lambda\)-cluster. Then \(e\) is a \emph{loop} of \(\mathbf G_\eta\). A loop counts as a cycle. Marks are closed in \(\omega^\lambda\), as \(V_e>\lambda\).

\(\MSF(\mathbf G_\eta)\) is the set of marks that are not the maximum of a cycle of \(\mathbf G_\eta\), in the order of the labels \(V_e\). It is a forest. Fix \(s'\in(6s,7s)\). Let \(\cT_\eta\) be the component of \(\MSF(\mathbf G_\eta)\) that has two marks in \(D_{R_2}\) at distance \(>s'\). If there is none or more than one, take the component that contains the mark of \(\MSF(\mathbf G_\eta)\) with the smallest label. For a vertex \(\mathcal C\) of \(\cT_\eta\) let \(p_{\mathcal C}\) be the position of the mark of \(\cT_\eta\) at \(\mathcal C\) with the smallest label. Draw a mark \(e\) of \(\cT_\eta\) between \(\mathcal C\) and \(\mathcal C'\) as the polygon \(p_{\mathcal C}\to x_e\to p_{\mathcal C'}\), where \(x_e\) is the position of \(e\). \(F_\eta\in\Omega\) is the family of all subtrees of \(\cT_\eta\) spanned by finitely many of its vertices, with repetitions allowed, drawn in this way. If \(\MSF(\mathbf G_\eta)\) has no mark, let \(F_\eta\) be a fixed element of \(\Omega\) with finite sets \(F^{(\ell)}\).

\begin{proposition}\label{pr:compare}
Under \eqref{eq:params}, \(\limsup_{\eta\to0}\Prob(d_\Omega(\MST_\eta,F_\eta)>\nu)\le\nu\) on \(\eta\Z^2\) and on \(\eta\Tr\).
\end{proposition}

This is the counterpart of \cite[Proposition~4.7]{GPSmst}. The rest of this section proves it on \(\Z^2\). The changes for \(\Tr\) are in Section~\ref{sec:onT}.

\subsection{Small clusters and rings}

\emph{Step 1.} By Lemma~\ref{le:circuits}(a) choose \(M_*\) such that w.h.p. all tree paths between points of \(D_{R_2+12}\) stay in \(D_{M-1}\).

\emph{Step 2: small clusters.} By Lemma~\ref{le:high} for \(\lambda\to-\infty\), for \(\lambda\le\lambda_*\) w.h.p. there are closed circuits of \(\omega^\lambda\) in all annuli \(A(z;s/8,3s/16)\) and \(A(z;s/4,3s/8)\), \(z\in\frac s{16}\Z^2\cap D_{M+2}\). So each \(\lambda\)-cluster that meets \(D_{M+2}\) has diameter \(\le s\).

\emph{Step 3: rings.} By Lemma~\ref{le:high} choose \(\lambda_1>0\) such that w.h.p. \(\omega^{\lambda_1}\) has open circuits in all \(A(z;s/3,s)\), \(z\in\frac s3\Z^2\cap D_{R_2+5}\). Let \(L'=|\lambda|\vee\lambda_1\). By Lemma~\ref{le:importance} with the window \(L'\) and \(r_0=s/8\) there is \(\eps_1\) such that w.h.p. \(Z_{\omega^0}(e)\ge4\eps_1\) for each \(e\in D_M\) with \(|V_e|\le L'\) and \(Z_\sigma(e)\ge s/8\) for some \(\sigma\in\Omega_{L'}\). By the same lemma with \(r_0=\eps_1/2\) there is \(\varpi_1\le\eps_1\) such that w.h.p. \(Z_{\omega^\lambda}(e)\ge\varpi_1\) for each \(e\in P^{\eps_1}(\omega^0)\cap D_M\) with \(|V_e|\le L'\). Put \(\varrho=\varpi_1/4\).

Let \(\tilde\omega\) be \(\omega^\lambda\) with the marks of \(\cM(\lambda,\lambda_1,\eps_1)\) opened. \emph{Claim: w.h.p. \(\tilde\omega\) has an open circuit \(O_z\) in each \(A(z;s/6,2s)\), \(z\in\frac s3\Z^2\cap D_{R_2+5}\), and each vertex of \(O_z\) lies in a \(\lambda\)-cluster of diameter \(\ge\varrho\).}

Take the configuration equal to \(\omega^{\lambda_1}\) in \(A(z;s/3,s)\) and to \(\tilde\omega\) elsewhere. It has an open circuit in \(A(z;s/3,s)\). Change it into \(\tilde\omega\) at the elements of \(A(z;s/3,s)\), one after the other. The changed elements have \(V_e\in(\lambda,\lambda_1]\) and \(e\notin P^{\eps_1}(\omega^0)\), so \(Z_{\omega^0}(e)<3\eps_1\). Suppose that at some \(e\) the last open circuit in \(A(z;s/6,2s)\) around \(\sB(z,s/6)\) is lost. Before the change an open circuit uses \(e\), and it gives two open arms from \(e\) to distance \(\ge s/8\). After the change a closed path joins the two boundaries of \(A(z;s/6,2s)\) and uses \(e^*\), which gives two closed arms to distance \(\ge s/6-2\eta\). So \(Z_\sigma(e)\ge s/8\) for a \(\sigma\in\Omega_{L'}\), and \(Z_{\omega^0}(e)\ge4\eps_1\), a contradiction.

Let \(O_z\) be such a circuit. If it contains no mark, it is part of one \(\lambda\)-cluster, of diameter \(\ge s/3\). Otherwise each vertex of \(O_z\) belongs to a maximal \(\lambda\)-open part of \(O_z\), possibly a single vertex, that contains an endpoint of a mark \(e\). This endpoint has a \(\lambda\)-open arm to distance \(\varpi_1-\eta\). This proves the claim.

\subsection{Tree paths between large clusters use marks only}

\emph{Step 4.} Let \(a=\varrho/30\). By Lemma~\ref{le:high} choose \(\lambda_2\ge\lambda_1\) such that w.h.p. all \(2a\times a\) and \(a\times2a\) rectangles with vertices in \(\frac a4\Z^2\) in \(D_{R_2+12}\) are crossed in the long direction by \(\omega^{\lambda_2}\). The crossings form a connected net \(\mathcal N\), and each connected set of open edges of diameter \(\ge\varrho\) that meets \(D_{R_2+10}\) meets \(\mathcal N\). By Lemma~\ref{le:importance} with the window \(|\lambda|\vee\lambda_2\) and \(r_0=\varrho/3\) there is \(r_1\) such that w.h.p. \(Z_{\omega^0}(e)\ge r_1\) for each \(e\in D_M\) with \(|V_e|\le|\lambda|\vee\lambda_2\) and \(Z_\sigma(e)\ge\varrho/3\) for some \(\sigma\in\Omega_{|\lambda|\vee\lambda_2}\). Let \(\lambda'_*=\lambda_2\) and \(\eps_*=\min(\eps_1,r_1/4)\). These depend on \(\nu\), \(M\) and \(\lambda\) only, and \(\cM(\lambda,\lambda_1,\eps_1)\subset\cM(\lambda,\lambda',\eps)\).

\begin{lemma}\label{le:path}
On \(\Z^2\) w.h.p. the following holds. Let \(\mathcal C\ne\mathcal C'\) be \(\lambda\)-clusters of diameter \(\ge\varrho\) that meet \(D_{R_2+10}\), and let \(\pi\) be the tree path from \(\mathcal C\) to \(\mathcal C'\) that has only its end points in \(\mathcal C\cup\mathcal C'\). Then each edge \(e\) of \(\pi\) with \(V_e>\lambda\) is in \(\cM(\lambda,\lambda',\eps)\).
\end{lemma}

\begin{proof}
\(\mathcal C\) and \(\mathcal C'\) meet \(\mathcal N\), so they are joined by a \(\lambda_2\)-open path. By (T1) all labels on \(\pi\) are \(\le\lambda_2\). By Steps 1 and 2 \(\pi\subset D_M\). Let \(e=uv\) be an edge of \(\pi\) with \(V_e>\lambda\), \(u\) on the side of \(\mathcal C\). \(\MST_\eta\setminus\{e\}\) has two components \(T_u\ni u\) and \(T_v\ni v\). By (T2) \(\mathcal C\subset T_u\) and \(\mathcal C'\subset T_v\). An edge \(f\ne e\) of \(\eta\Z^2\) between \(T_u\) and \(T_v\) is not in the tree and closes a cycle that contains \(e\). So \(V_f>V_e>\lambda\).

Let \(\sigma\) be \(\omega^\lambda\) with all edges of \(\pi\setminus\{e\}\) opened. The edge \(e\) is closed in \(\sigma\). The changed edges have labels in \((\lambda,\lambda_2]\), so \(\sigma\in\Omega_{|\lambda|\vee\lambda_2}\). Each opened edge joins two points of \(T_u\) or two points of \(T_v\). So all edges between \(T_u\) and \(T_v\) are closed in \(\sigma\). So \(u\) and \(v\) are in different open clusters of \(\sigma\), one of which contains \(\mathcal C\) and the other \(\mathcal C'\). Both reach distance \(\ge\varrho/3\) from \(e\). So \(Z_\sigma(e)\ge\varrho/3\) and \(Z_{\omega^0}(e)\ge r_1\ge3\eps\). Hence \(e\in P^\eps(\omega^0)\).
\end{proof}

\emph{Step 5: large clusters.} Work on the intersection of the events of Steps 1--4 and \eqref{eq:varpi}. \emph{For \(\mathcal C,\mathcal C'\) as in Lemma~\ref{le:path}, \(\pi\) is the path of \(\MSF(\mathbf G_\eta)\) from \(\mathcal C\) to \(\mathcal C'\).} By Lemma~\ref{le:path} and (T2), \(\pi\) is a path of \(\lambda\)-clusters and marks, so a path in \(\mathbf G_\eta\). If a mark \(e\) of \(\pi\) were the maximum of a cycle of \(\mathbf G_\eta\), its endpoints would be joined by a path of edges with labels \(<V_e\), and \(e\) would not be in \(\MST_\eta\). So all marks of \(\pi\) are in \(\MSF(\mathbf G_\eta)\), which is a forest.

So all \(\lambda\)-clusters of diameter \(\ge\varrho\) that meet \(D_{R_2+10}\) are in one component \(\cT^0\) of \(\MSF(\mathbf G_\eta)\). \emph{We show \(\cT^0=\cT_\eta\).} \(\cT^0\) contains \(\lambda\)-clusters of the rings near \((-R_2/2,0)\) and \((R_2/2,0)\). On the path between them consecutive marks have distance \(\le s+2\eta\), by Step 2. So \(\cT^0\) has two marks in \(D_{R_2}\) at distance \(\ge R_2/3>s'\). Let \(\cT^1\) be another component, with marks \(m_1,m_2\in D_{R_2}\) at distance \(>s'\). Let \(z\in\frac s3\Z^2\) with \(m_1\in\sB(z,s/6)\). Then \(m_2\notin\sB(z,2s)\). The path of \(\cT^1\) from \(m_1\) to \(m_2\) is a path of \(\omega^\lambda\)-open edges and marks. It crosses \(O_z\), so it shares a vertex with \(O_z\), and this vertex is in a \(\lambda\)-cluster of diameter \(\ge\varrho\) that meets \(D_{R_2+10}\). This cluster is in \(\cT^0\), a contradiction.

\subsection{Comparison of the two families of trees}

\emph{Step 6: from \(\MST_\eta\) to \(F_\eta\).} Let \(T=T(x_1,\dots,x_\ell)\) be a subtree of \(\MST_\eta\). We find a tree in \(F_\eta^{(\ell)}\) at distance \(\le C\ell(s+1/R_1)\), with \(C\) absolute.

(a) \emph{Leaves outside \(D_{R_1}\).} If \(T\) does not meet \(D_{R_1}\), it is within \(C/R_1\) of the constant tree at a point \(p_{\mathcal C}\notin D_{R_1}\) with \(\mathcal C\in\cT_\eta\). Such points exist, as \(\cT_\eta\) contains the clusters of the rings. Otherwise let \(o\in T\cap D_{R_1}\). For \(x_i\notin D_{R_1}\) replace \(x_i\) by the first vertex in \(D_{R_1}\) on the tree path from \(x_i\) to \(o\). The path up to this vertex has spherical diameter \(\le C/R_1\). By Lemma~\ref{le:leaf} the total cost is \(\le C\ell/R_1\). So let \(x_i\in D_{R_1+1}\) for all \(i\).

(b) \emph{Leaves in large clusters.} Let \(z_i\in\frac s3\Z^2\) with \(x_i\in\sB(z_i,s/6)\) and \(O_i=O_{z_i}\). If \(T\subset\sB(z_i,2s)\) for some \(i\), \(T\) is within \(Cs\) of the constant tree at \(p_{\mathcal C}\), where \(\mathcal C\) is the \(\lambda\)-cluster of a vertex of \(O_i\). Otherwise for each \(i\) let \(y_i\) be a vertex of \(T\) outside \(\sB(z_i,2s)\) and \(a_i\) the first vertex on \(O_i\) of the tree path from \(x_i\) to \(y_i\). The path from \(x_i\) to \(a_i\) lies in \(\sB(z_i,2s)\). By Lemma~\ref{le:leaf} the distance of \(T\) and \(T(a_1,\dots,a_\ell)\) is \(\le Cs\ell\).

(c) \emph{Collapse.} Let \(\mathcal C_i\) be the \(\lambda\)-cluster of \(a_i\), which has diameter \(\ge\varrho\), and \(T^a=T(a_1,\dots,a_\ell)\). By (T2) the intersection of \(T^a\) with each \(\lambda\)-cluster is empty or connected. By Step 5 its edges with \(V_e>\lambda\) are marks of \(\cT_\eta\), and collapsing each \(\mathcal C\cap T^a\) to a point gives the subtree of \(\cT_\eta\) spanned by \(\mathcal C_1,\dots,\mathcal C_\ell\). Map \(\mathcal C\cap T^a\) to \(p_{\mathcal C}\), and each mark \(e\in T^a\) between \(\mathcal C\) and \(\mathcal C'\) to the polygon \(p_{\mathcal C}\to x_e\to p_{\mathcal C'}\). This moves points by \(\le Cs\) and gives the tree of \(F_\eta^{(\ell)}\) with the leaves \(p_{\mathcal C_1},\dots,p_{\mathcal C_\ell}\).

\emph{Step 7: from \(F_\eta\) to \(\MST_\eta\).} Let \(T'\) be the tree of \(F_\eta\) with leaves \(p_{\mathcal C_1},\dots,p_{\mathcal C_\ell}\). Leaves outside \(D_{R_1}\) are treated as in Step 6(a) along the path in \(\cT_\eta\), on which consecutive points \(p_{\mathcal C}\) have distance \(\le3s\). So let \(p_{\mathcal C_i}\in D_{R_1+1}\) for all \(i\). Let \(O_i\) be the ring \(O_z\) with \(p_{\mathcal C_i}\in\sB(z,s/6)\). If \(T'\subset\sB(z,4s)\) for one of them, \(T'\) is within \(Cs\) of the constant tree at a vertex of \(O_i\). Otherwise a path of \(\cT_\eta\) goes from \(\mathcal C_i\) to a vertex of \(T'\) that is not contained in \(\sB(z,2s)\). As a path of \(\omega^\lambda\)-open edges and marks it starts at \(p_{\mathcal C_i}\) and shares a vertex with \(O_i\). So it visits a \(\lambda\)-cluster \(\tilde{\mathcal C}_i\) of diameter \(\ge\varrho\) that meets \(O_i\), and up to there it stays in \(\sB(z,4s)\). By Lemma~\ref{le:leaf} we may replace \(p_{\mathcal C_i}\) by \(p_{\tilde{\mathcal C}_i}\) at a cost \(\le Cs\). Let \(c_i\) be a vertex of \(\tilde{\mathcal C}_i\). By Step 5 the tree \(T(c_1,\dots,c_\ell)\subset\MST_\eta\) becomes the tree with leaves \(p_{\tilde{\mathcal C}_1},\dots,p_{\tilde{\mathcal C}_\ell}\) when it is collapsed as in Step 6(c). So the distance is \(\le Cs\ell\).

So the Hausdorff distance of \(\MST_\eta^{(\ell)}\) and \(F_\eta^{(\ell)}\) is \(\le C\ell(s+1/R_1)\), and \(d_\Omega(\MST_\eta,F_\eta)\le C\sum_\ell\ell2^{-\ell}(s+1/R_1)\le\nu\) if \(c_1\) is small. The exceptional events have total probability \(\le\nu\). This proves Proposition~\ref{pr:compare} on \(\Z^2\). \qed
\section{The finite tree is a function of the critical data}\label{sec:function}

\begin{proposition}\label{pr:function}
Let the parameters satisfy \eqref{eq:params}, with \(\varpi_*\) small enough, let \(L=|\lambda|\vee\lambda'\), and let \(\alpha>0\). There are \(\eps'<\eps\), finitely many triples \((S,S';U')\) of polygonal sets, and a rule, the same for both lattices, which assigns an element of \(\Omega\) to
\begin{itemize}
\item the positions of the marks of \(\Pi^\eps\) and \(\Pi^{\eps'}\), the order of their times \(v\), and the comparisons \(v\le|\lambda|\) and \(v\le\lambda'\),
\item the indicators of the events \(\Conn(S,S';U')\) for these triples.
\end{itemize}
Let \(\mathsf F_\eta\) be its value for the marks and the events \(\Conn_\eta\) at mesh \(\eta\), and \(\mathsf F\) its value for the limiting marks and the events \(\Conn_\infty\). Then \(\Prob(F_\eta\ne\mathsf F_\eta)\le\nu/10+\alpha\) for small \(\eta\), and \(\mathsf F_\eta\) converges in law in \(\Omega\) to \(\mathsf F\).
\end{proposition}

In this section Lemma~\ref{le:poisson} and the conventions of Section~\ref{sec:conn} are used with \(M+3\) in place of \(M\), so the configurations are considered in \(D_{M+6}\). The rest of the section is the proof of the proposition. Let \(e_1,\dots,e_n\) be the elements of \(P^\eps(\omega^0)\cap D_M\) with \(|V_e|\le L\). The laws of \(n\) are tight.

\paragraph{Scales.} We choose dyadic \(r\ll\varpi\), \(h\ll r\), \(\delta\ll h\), \(\eps'\ll\delta\) in this order, and then \(\rho'\) and \(r'\) below. \(B_i\) is the square of side \(3r\) concentric with the square of the grid \(r\Z^2\) that contains \(e_i\), \(\hat B_i\) is the concentric square of side \(\varpi/4\), up to a factor in \([1,\frac32]\) that makes it a union of \(r\)-grid squares, and \(\mathfrak S_i\) is the set of closed \(\delta\)-grid squares outside \(\hat B_i\) that have a side on \(\partial\hat B_i\). For \(a\in\mathfrak S_i\) let \(a^+\) be the concentric square of side \(3\delta\). \(|a-a'|\) is the distance of two squares. By \eqref{eq:varpi} and Lemmas \ref{le:good}, \ref{le:six} and \ref{le:fourcircle}, with probability \(\ge1-\nu/20-\alpha/4\) for small \(\eta\):
\begin{enumerate}[label=\textup{(h\arabic*)}]
\item the \(e_i\) have mutual distance \(\ge10\varpi\), and distance \(\ge10\varpi\) from \(\partial D_{R_2}\) and \(\partial D_M\);
\item \(Z_\sigma(e_i)\ge\varpi\) for all \(i\) and all \(\sigma\in\Omega_L\);
\item for all \(i\) and all \(\sigma\in\Omega_L\) there are no six disjoint arms \(\Oo\Cc\Oo\Cc\Oo\Cc\) in \(\hat B_i\setminus B_i\);
\item for all \(a\in\bigcup\mathfrak S_i\) and all \(\sigma\in\Omega_L\) there are no four alternating arms around \(a\) from distance \(3\delta\) to distance \(h\);
\item for all squares \(b\) of the grid \(h\Z^2\) that meet \(\bigcup\partial\hat B_i\) and all \(\sigma\in\Omega_L\) there are no four alternating arms around \(b\) from distance \(5h\) to distance \(\varpi/100\).
\end{enumerate}
For (h1) \(\varpi_*\) has to be small. For (h3) use Lemma~\ref{le:six} with \(t=3r\) and \(\varpi/16\) in place of \(\varpi\): \(A(e_i;3r,\varpi/16)\subset\hat B_i\setminus B_i\), and by (h2) \(e_i\) has four arms to distance \(\varpi/16\). For (h4) and (h5) use Lemma~\ref{le:fourcircle}, for (h5) with \(h\) and \(\varpi/100\) in place of \(\delta\) and \(h\). The last bound is at most \(C_{M,L,r,\varpi}h^{c_0}\), which is small if \(h\) is small depending on \(r\).

As in the proof of Lemma~\ref{le:graph}, (h2) and (h3) give for \(\sigma\in\Omega_L\): exactly two open clusters of \(\sigma\cap(\hat B_i\setminus B_i)\) cross \(\hat B_i\setminus B_i\). Call this pair \(\mathsf K_i(\sigma)\). Each of the two is joined to one of the two sides of \(e_i\) (endpoints on \(\Z^2\), open neighbours on \(\Tr\)) in \(\hat B_i\setminus\{e_i\}\), and they are not joined to each other in \(\hat B_i\setminus\{e_i\}\). For \(K\in\mathsf K_i(\sigma)\) let \([K]_\sigma\) be the open cluster of \(\sigma\) in \(U=D_{M+2}\) that contains \(K\). We write \(S\lra S'\) \emph{in} \(U'\) if \(S\) and \(S'\) are joined by an open path as in the definition of \(\Conn(S,S';U')\).

\paragraph{(1) Signs.} \(V_e>0\) if and only if \(e\) is closed in \(\omega^0\), almost surely. \emph{Claim: with probability tending to \(1\) as \(\delta\to0\) and then \(h\to0\), for all \(i\): \(e_i\) is open in \(\omega^0\) if and only if there are \(a,a'\in\mathfrak S_i\) with \(|a-a'|\ge h\) such that for \(\omega^0\) \(a\lra a'\) in the interior of \(\hat B_i\cup a\cup a'\), and not in the interior of \((\hat B_i\setminus B_i)\cup a\cup a'\).}

\emph{If.} Suppose that \(e_i\) is closed and \(a\lra a'\) in \(\hat B_i\) by a path through \(B_i\). It enters and leaves \(B_i\) through clusters of \(\mathsf K_i(\omega^0)\). They are the same, since the two are not joined in \(\hat B_i\setminus\{e_i\}\). So \(a\lra a'\) in \(\hat B_i\setminus B_i\).

\emph{Only if.} Let \(e_i\) be open, \(\mathsf K_i(\omega^0)=\{K,K'\}\), \(a\) touched by \(K\) and \(a'\) by \(K'\). If \(|a-a'|<h\), then \(K\) and \(K'\) give three arms \(\Oo\Cc\Oo\) in a half-plane from a square of side \(3h\) at \(\partial\hat B_i\) to distance \(\varpi/100\). Let \(|a-a'|\ge h\). \(a\) and \(a'\) are joined in \(\hat B_i\) through \(e_i\). Suppose that they are also joined in \(\hat B_i\setminus B_i\), by a path in a cluster \(K''\) of \(\hat B_i\setminus B_i\). Say \(K''\ne K\), the case \(K''\ne K'\) being the same. Then two different clusters of \(\hat B_i\setminus B_i\) touch \(a\) and reach distance \(h/2\) from it. This gives three arms \(\Oo\Cc\Oo\) in a half-plane from \(a\) to distance \(h/2\), or in a quarter-plane, which is contained in one. By (E3) and the number of possible squares the probabilities of the two exceptional events are at most \(C_{M,r,\varpi}h^{\beta}\) and \(C_{M,r,\varpi}\delta^{-1}(\delta/h)^{1+\beta}\). This proves the claim. So the set \(\cM\) of marks among the \(e_i\) is determined by the \(v_i=|V_{e_i}|\) and finitely many events \(\Conn\) of \(\omega^0\).

\paragraph{(2) The graph of a configuration.} For \(\sigma\in\Omega_L\) let \(\Gr(\sigma)\) be the graph with vertices \([K]_\sigma\), \(K\in\mathsf K_i(\sigma)\), \(e_i\in\cM\), and with an edge \(e_i\) between the two clusters \([K]_\sigma\), \(K\in\mathsf K_i(\sigma)\), for each \(e_i\in\cM\). It is a loop if they are equal. For \(\sigma=\omega^\lambda\) this is \(\mathbf G_\eta\) without the \(\lambda\)-clusters at which there is no mark: a \(\lambda\)-cluster next to \(e_i\) that reaches distance \(\varpi/4\) crosses \(\hat B_i\setminus B_i\), and conversely by (h2). By Step 2 of Section~\ref{sec:compare} \(\lambda\)-clusters that meet \(D_{M+1}\) lie in \(U\).

Let \(\mathfrak a_i(\sigma)=\{a\in\mathfrak S_i:a\lra B_i\text{ in }U\text{ for }\sigma\}\). For \(a\in\mathfrak a_i(\sigma)\) and \(a'\in\mathfrak a_j(\sigma)\) let \(a\sim a'\) if \(i=j\) and \(|a-a'|<4h\), or if \(|a-a'|\ge4h\) and \(a\lra a'\) in \(U\) for \(\sigma\). So \(\Conn\) is used for disjoint squares only. \emph{Claim: on \textup{(h1)--(h5)} this is an equivalence relation on \(\bigcup\mathfrak a_i(\sigma)\), the union over the \(i\) with \(e_i\in\cM\). Its classes correspond to the vertices of \(\Gr(\sigma)\), and \(e_i\) joins the classes that meet \(\mathfrak a_i(\sigma)\).}

Let \(a\in\mathfrak a_i(\sigma)\). As \(a\) lies outside \(\hat B_i\), a path from \(a\) to \(B_i\) ends with a crossing of \(\hat B_i\setminus B_i\), so it is in \([K]_\sigma\) for some \(K\in\mathsf K_i(\sigma)\). This cluster has diameter \(\ge\varpi/20\) and touches \(a\). By (h4) no other cluster of \(\sigma\) in \(U\) of diameter \(\ge3h\) touches \(a\). Call it \([a]\). Conversely each \(K\in\mathsf K_i(\sigma)\) touches some \(a\in\mathfrak S_i\), and then \([a]=[K]_\sigma\). We show \(a\sim a'\) if and only if \([a]=[a']\). Let \(|a-a'|\ge4h\). If \([a]=[a']\), then \(a\lra a'\). If \(a\lra a'\), the cluster of the path has diameter \(\ge4h\) and touches both, so it is \([a]\) and it is \([a']\). Let \(|a-a'|<4h\). Then \(i=j\) by (h1), and \([a]\) and \([a']\) both come within \(5h\) of one \(h\)-grid square that meets \(\partial\hat B_i\), and have diameter \(\ge\varpi/20\). If they were different, there would be four alternating arms, against (h5). This proves the claim.

\paragraph{(3) From \(\omega^\lambda\) to a cut-off configuration.} In \(D_{M+3}\) let \(\sigma'\) be \(\omega^0\) with all elements of \(P^{\eps'}(\omega^0)\) with \(|V_e|\le|\lambda|\) closed. Outside \(D_{M+3}\) let \(\sigma'=\omega^0\). As \(\lambda<0\), \(\omega^\lambda\subset\sigma'\subset\omega^0\) in \(D_{M+3}\), and both are in \(\Omega_L\).

\emph{Claim: with probability tending to \(1\) as \(\eps'\to0\) with \(\delta\) fixed, for all \(a\in\mathfrak S_i\) and \(a'\in\mathfrak S_j\) with \(|a-a'|\ge4h\), if \(a\lra a'\) in \(U\) for \(\sigma'\), then \(a^+\lra a'^+\) in \(U\) for \(\omega^\lambda\).} Change \(\sigma'\) into \(\omega^\lambda\) at the elements \(x\in D_{M+1}\setminus(a^+\cup a'^+)\), one after the other. The changed elements have \(|V_x|\le|\lambda|\) and \(x\notin P^{\eps'}(\omega^0)\), so \(Z_{\omega^0}(x)<3\eps'\). Suppose that \(a\lra a'\) in \(U\) is lost at \(x\). Before, \(x\) has open arms to \(a\) and \(a'\), at distance \(\ge\delta/2\). After, there is a closed curve in \(U\) that separates \(a\) from \(a'\) and uses \(x\): a path with both ends on \(\partial U\), at distance \(\ge1-\eta\) from \(x\), or a circuit around \(a\) or around \(a'\), which contains a point at distance \(\ge\delta/2\) from \(x\). So \(x\) has four alternating arms to distance \(\delta/2-2\eta\) in a configuration of \(\Omega_L\). By Lemma~\ref{le:importance} this has small probability if \(\eps'\) is small. So \(a\lra a'\) in \(U\) for the configuration that is \(\omega^\lambda\) in \(D_{M+1}\setminus(a^+\cup a'^+)\).

By Step 2 of Section~\ref{sec:compare} \(\omega^\lambda\) has closed circuits in \(A(z;s/8,3s/16)\) and in \(A(z;s/4,3s/8)\), for a grid point \(z\) with \(|z-a|\le s/16\). These annuli have distance \(s/16\), which is much larger than \(\delta\). So \(a'^+\) meets at most one of the two circuits, and \(a^+\) meets none. The other circuit is still closed in the present configuration. It surrounds \(a\), and \(a\lra a'\). So \(a'\) is inside it and the connecting path stays inside it, so in \(D_{M+1}\). The part of the path between its last visit to \(a^+\) and the next visit to \(a'^+\) is open in \(\omega^\lambda\). This proves the claim.

\emph{So \(\Gr(\omega^\lambda)=\Gr(\sigma')\), as graphs with the edge set \(\cM\).} As \(\omega^\lambda\subset\sigma'\), each \(K\in\mathsf K_i(\omega^\lambda)\) lies in some \(K^{\sigma'}\in\mathsf K_i(\sigma')\).

\emph{The two clusters \(K_1,K_2\) of \(\mathsf K_i(\omega^\lambda)\) lie in different ones.} Suppose that both lie in \(\mathsf A\), \(\mathsf K_i(\sigma')=\{\mathsf A,\mathsf B\}\). Let \(\sigma''\) be \(\omega^\lambda\) with all elements of \(\mathsf B\) opened. Then \(\omega^\lambda\subset\sigma''\subset\sigma'\) in \(D_{M+3}\), so \(\sigma''\in\Omega_L\). \(\mathsf A\) and \(\mathsf B\) are different clusters of \(\sigma'\cap(\hat B_i\setminus B_i)\), so they are not joined in \(\sigma''\), and \(\sigma''=\omega^\lambda\) on \(\mathsf A\). So \(K_1\), \(K_2\) and \(\mathsf B\) are three different crossing clusters of \(\sigma''\) in \(\hat B_i\setminus B_i\). This gives six arms, against (h3).

So \([K]_{\omega^\lambda}\mapsto[K^{\sigma'}]_{\sigma'}\) is a well-defined surjection of the vertices that respects the edges. It is injective. Let \(K\in\mathsf K_i(\omega^\lambda)\) and \(\tilde K\in\mathsf K_j(\omega^\lambda)\), and let \(K^{\sigma'}\) and \(\tilde K^{\sigma'}\) be in one cluster of \(\sigma'\). Let \(K\) touch \(a\in\mathfrak S_i\) and \(\tilde K\) touch \(a'\in\mathfrak S_j\). If \(|a-a'|<4h\), then \(i=j\), and \([K]_{\omega^\lambda}=[\tilde K]_{\omega^\lambda}\) by (h5) as before. Let \(|a-a'|\ge4h\). Then \(a\lra a'\) for \(\sigma'\), so \(a^+\lra a'^+\) for \(\omega^\lambda\) by a path \(\pi\). The cluster of \(\pi\) and \([K]_{\omega^\lambda}\) both touch \(a^+\) and have diameter \(\ge3h\), so they are equal by (h4), and the same holds for \(\tilde K\).

\paragraph{(4) From \(\sigma'\) to \(\omega^0\).} Let \(m_1,m_2,\dots\) be the elements of \(P^{\eps'}(\omega^0)\cap D_{M+3}\) with \(|V|\le|\lambda|\). They are closed in \(\sigma'\). Let \(\rho'\ll\delta\wedge\eps'\) and \(r'\ll\rho'\) be dyadic, and let \(B'_k\) be the square of side \(3r'\) concentric with the \(r'\)-grid square of \(m_k\). As in Lemma~\ref{le:good}, with probability \(\ge1-\alpha/10\) for small \(\rho'\) and then small \(r'\), the \(m_k\) have mutual distance \(\ge\rho'\) and distance \(\ge\rho'\) from the lines of the \(\delta\)-grid and from \(\partial U\), and there are no six arms \(\Oo\Cc\Oo\Cc\Oo\Cc\) of \(\omega^0\) around the \(r'\)-grid squares of \(D_{M+3}\) from distance \(3r'\) to \(\rho'/10\). \emph{Then for disjoint \(S,S'\in\{B_i\}\cup\bigcup\mathfrak S_i\): \(S\lra S'\) in \(U\) for \(\sigma'\) if and only if \(\omega^0\) has an open path from \(S\) to \(S'\) in \(U\setminus\bigcup\{\inte B'_k:m_k\notin S\cup S'\}\).} This is the proof of Lemma~\ref{le:graph}, with \(S,S'\) in place of \(\partial_1Q,\partial_3Q\) and all \(s_k\) closed. The elements in \(S\) and \(S'\) do not matter. \(S\) and \(S'\) are unions of \(\delta\)-grid squares, so the boxes \(B'_k\) with \(m_k\notin S\cup S'\) are at distance \(\ge\rho'/2\) from them.

\paragraph{(5) Conclusion.} Up to an event of probability \(\le\nu/20+\alpha\) the graph \(\Gr(\omega^\lambda)\), the set \(\cM\) and the order of the labels \(V_{e_i}=\pm v_i\) are given by the positions and times of the points of \(\Pi^\eps\) and \(\Pi^{\eps'}\) and by finitely many events \(\Conn(S,S';U')\) for \(\omega^0\), with polygonal \(S,S',U'\) that are determined by the squares of the \(r\)-, \(\delta\)- and \(r'\)-grids which contain the points. There are finitely many such sets in \(D_{M+3}\). The rule builds an element of \(\Omega\) from these data as \(F_\eta\) was built from \(\mathbf G_\eta\), \(\cM\) and the labels. If the data are not consistent, its value is a fixed element.

Almost surely the points of \(\Pi^\eps_\infty\) and \(\Pi^{\eps'}_\infty\) are not on dyadic lines and not on \(\partial D_{R_2}\), and they have different times, also different from \(|\lambda|\) and \(\lambda'\). By Lemmas \ref{le:poisson} and \ref{le:conn} the data converge jointly in law, and in a suitable coupling the discrete part is constant for small \(\eta\). For all but countably many \(s'\in(6s,7s)\) almost surely no two points of \(\Pi^\eps_\infty\) have distance exactly \(s'\). We fix such an \(s'\). The rule uses the positions continuously and the rest through discrete choices. So \(\mathsf F_\eta\to\mathsf F\) in law. This proves Proposition~\ref{pr:function}. \qed
\section{The comparison on the triangular lattice}\label{sec:onT}

We prove Proposition~\ref{pr:compare} on \(\eta\Tr\). Now the elements are sites, marks are sites, and the edge \(xy\) has the label \((V_x\vee V_y,V_x\wedge V_y)\). Steps 1 and 2 of Section~\ref{sec:compare} are the same with sites in place of edges. Three things change: the choice of scales, the statement about rings, and Lemma~\ref{le:path}. The reason is that a mark can have up to three neighbouring clusters, and that the tree chooses one edge between a site and a cluster.

\begin{lemma}\label{le:cut}
Let \(y\) be a site, \(t=V_y\), and \(\cK\) a component of \(\{V<t\}\) that contains a neighbour of \(y\). The tree has exactly one edge between \(y\) and \(\cK\), the edge \(yy^*\), where \(y^*\) is the neighbour of \(y\) in \(\cK\) with the smallest label.
\end{lemma}

\begin{proof}
Each edge between \(\cK\) and its complement ends at a site outside \(\cK\) with label \(\ge t\). So its label is larger than \((t,V_{y^*})\), or it is \(yz\) with \(z\in\cK\) and \(V_z\ge V_{y^*}\). So \(yy^*\) is the minimum of a cut and is in the tree. For another neighbour \(z\in\cK\) of \(y\), \(yz\) is the maximum of the cycle formed by \(zyy^*\) and a path in \(\cK\).
\end{proof}

\subsection{A missing case in the proof of Lemma 4.6 of \texorpdfstring{\cite{GPSmst}}{[GPS]}}\label{sec:gap}

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=1.15]
\foreach \lab/\i/\j/\k in {7/0/0/n,6/1/0/x,5/2/0/c,3/3/0/c,1/0/1/z,11/1/1/x,13/2/1/n,9/3/1/n,14/0/2/n,0/1/2/b,15/2/2/n,12/3/2/n,10/0/3/n,4/1/3/b,8/2/3/n,2/3/3/o} {
  \coordinate (p\i\j) at ({\i+0.5*\j},{0.866*\j});
}
\foreach \i in {0,1,2,3} \foreach \j in {0,1,2,3} {
  \ifnum\i<3 \draw[black!25] (p\i\j) -- (p\the\numexpr\i+1\relax\j); \fi
  \ifnum\j<3 \draw[black!25] (p\i\j) -- (p\i\the\numexpr\j+1\relax); \fi
  \ifnum\i<3 \ifnum\j>0 \draw[black!25] (p\i\j) -- (p\the\numexpr\i+1\relax\the\numexpr\j-1\relax); \fi\fi
}
\draw[ink,line width=1.6pt] (p12) -- (p11) -- (p01) -- (p10) -- (p20);
\draw[dualc,dashed,line width=1.1pt] (p11) -- (p20);
\foreach \lab/\i/\j in {7/0/0,6/1/0,13/2/1,9/3/1,14/0/2,15/2/2,12/3/2,10/0/3,8/2/3} \node[circle,draw=black!55,fill=white,inner sep=0pt,minimum size=14pt,font=\scriptsize] at (p\i\j) {\lab};
\foreach \lab/\i/\j in {5/2/0,3/3/0,1/0/1,0/1/2,4/1/3,2/3/3} \node[circle,draw=ink,fill=ink!25,inner sep=0pt,minimum size=14pt,font=\scriptsize] at (p\i\j) {\lab};
\node[circle,draw=black!55,fill=white,inner sep=0pt,minimum size=14pt,font=\scriptsize] at (p11) {11};
\node[left,font=\small] at ($(p01)+(-0.25,0)$) {\(\mathcal C_0\)};
\node[below,font=\small] at ($(p10)+(0,-0.22)$) {\(x\)};
\node[font=\small] at ($(p11)+(0.36,0.2)$) {\(y\)};
\node[font=\small] at ($(p12)+(-0.42,0.42)$) {\(\mathcal C\)};
\node[below,font=\small] at ($(p20)+(0.5,-0.22)$) {\(\mathcal C'\)};
\end{tikzpicture}
\caption{A patch of \(\Tr\) with sixteen labels, given by their order, and a level \(\lambda\) between \(5\) and \(6\). The \(\lambda\)-open sites are blue. The tree path from \(\mathcal C\) to \(\mathcal C'\) (thick) goes through \(y\), the single site \(\mathcal C_0\) and \(x\). The site \(y\) is also a neighbour of \(\mathcal C'\) (dashed). When the labels on the path are lowered to \(\lambda\), \(\mathcal C\) and \(\mathcal C'\) are joined through \(y\), and \(x\) is not pivotal.}
\label{fig:gap}
\end{figure}

We refer to arXiv version~3 of \cite{GPSmst}. Lemma~4.6 there compares the tree path between two macroscopic \(\lambda\)-clusters with the path in a cut-off forest. The main step of its proof is that the tree path does not go through very small \(\lambda\)-clusters. There a site \(x\) of the path, next to a small \(\lambda\)-cluster \(\mathcal C_0\), is considered. All labels above \(\lambda\) on the path are lowered to \(\lambda\), and it is used that \(x\) then has four alternating arms to a macroscopic distance. This does not hold in the following case. Let the path visit \(\mathcal C\), \(y\), \(\mathcal C_0\), \(x\), \(\mathcal C'\) in this order, with \(V_x<V_y\). After the change \(y\) is open. If \(y\) is also a neighbour of \(\mathcal C'\), or of a cluster that is joined to \(\mathcal C'\) by \(\lambda\)-open sites and sites of the path other than \(x\), then \(\mathcal C\) and \(\mathcal C'\) are joined through \(y\) without \(x\), and \(x\) is not pivotal. By Lemma~\ref{le:cut} the tree uses the neighbour of \(y\) with the smallest label, and this one can lie in \(\mathcal C_0\). Figure~\ref{fig:gap} shows an example. In such a case \(y\) can have four long arms before the change, so the site \(y\) does not help either. The case is unlikely, because it needs two close sites which both have four arms. We use this two-point estimate below. So the statement of Lemma~4.6 in \cite{GPSmst} and the theorems that rest on it stand (see the remark after the proof of Lemma~\ref{le:pathT}).

\subsection{Two unlikely events and the scales}

For a window \(L\) and scales \(0<\varsigma\le\vartheta\le1\) consider the events
\begin{itemize}[leftmargin=3.4em]
\item[(S1)] for some \(y\in X\cap D_M\) some \(\sigma\in\Omega_L\) has four alternating arms from \(y\) to distance \(\varsigma/10\), and some \(\sigma\in\Omega_L\) has six disjoint arms \(\Oo\Cc\Oo\Cc\Oo\Cc\) from \(y\) to distance \(\varsigma/10\);
\item[(S2)] there are \(x\ne y\) in \(X\), \(y\in D_M\), with \(d=|x-y|\le\varsigma\), such that some \(\sigma\in\Omega_L\) has \(Z_\sigma(y)\ge\vartheta\), and \(d\le30\eta\) or some \(\sigma'\in\Omega_L\) has \(Z_{\sigma'}(x)\ge d/4\).
\end{itemize}
We write (S2)\(_{\vartheta,\varsigma}\) if the scales matter. In (S1) the first condition follows from the second one. For fixed \(\varsigma\) \(\Prob(\text{S1})\to0\) as \(\eta\to0\), by Lemma~\ref{le:six} with \(t=2\eta\). For (S2) let \(d\) be of the order of a dyadic scale. There are four arms from \(y\) to distance \(d/4\), four arms from \(x\) to distance \(d/4\) and four arms around \(y\) from distance \(2d\) to \(\vartheta\), in disjoint sets of sites, each for some \(\sigma\in\Omega_L\). So by Lemma~\ref{le:stab}, (E2) and \eqref{eq:sum}
\begin{equation}\label{eq:twopoint}
 \Prob\bigl((\text{S2})_{\vartheta,\varsigma}\bigr)\le\frac{CM^2q^2}{\eta^2}\sum_{\text{dyadic }d\le\varsigma}\Bigl(\frac d\eta\Bigr)^2C(L)\alpha_4(\eta,d)^2\alpha_4(d,\vartheta)+o(1)\le\frac{C(M,L)\,\varsigma^2}{\alpha_4(\varsigma,1)\alpha_4(\vartheta,1)}+o(1),
\end{equation}
where the pairs with \(d\le30\eta\) give the term \(o(1)\). This is small if \(\varsigma\) is small depending on \(\vartheta\), \(M\) and \(L\).

\emph{Scales on \(\Tr\).} Let \(\lambda_1\), \(L'\) and \(\eps_1\) be as in Step 3 of Section~\ref{sec:compare}, and \(\varpi_1\) with \(Z_{\omega^\lambda}(y)\ge\varpi_1\) w.h.p. for each \(y\in P^{\eps_1}(\omega^0)\cap D_M\) with \(|V_y|\le L'\). Let \(\varsigma_1\le\varpi_1/20\) be such that (S2)\(_{\varpi_1,\varsigma_1}\) has probability \(\le\nu/100\) for the window \(L'\). Put \(\varrho=\varsigma_1/4\). Then let \(\lambda_2\) and \(r_1\) be as in Step 4. Let \(\varsigma_2\le\varrho/20\) be such that (S2)\(_{\varrho/3,\varsigma_2}\) has probability \(\le\nu/100\) for the window \(|\lambda|\vee\lambda_2\). Put \(\lambda'_*=\lambda_2\), \(\eps_*=\min(\eps_1,r_1/4,\varsigma_2)\) and take \(\varpi_*\le\min(\varpi_1,2\varsigma_2)\). All bounds have the form \eqref{eq:params}.

\subsection{Rings}

Let \(\tilde\omega\) and the circuits \(O_z\) be as in Step 3. They exist by the same proof, with the flip of a site.

\begin{lemma}\label{le:rings}
On \(\Tr\) w.h.p. each \(\lambda\)-open site of a ring \(O_z\) is in a \(\lambda\)-cluster of diameter \(\ge\varrho\). Each other site \(y\) of \(O_z\) is a mark of \(\cM(\lambda,\lambda_1,\eps_1)\), the \(\lambda\)-clusters that \(y\) joins in \(\mathbf G_\eta\) have diameter \(\ge\varrho\), and the tree has an edge from \(y\) to a site \(y^*\) in a \(\lambda\)-cluster of diameter \(\ge\varrho\).
\end{lemma}

\begin{proof}
Marks \(y\ne y'\) of \(O_z\) have \(Z_{\omega^\lambda}\ge\varpi_1\), so \(|y-y'|>\varsigma_1\) outside (S2)\(_{\varpi_1,\varsigma_1}\). So a maximal \(\lambda\)-open part of \(O_z\) connects two sites at distance \(>\varsigma_1-2\eta\), or \(O_z\) has at most one mark and the part has diameter \(\ge s/3-2\eta\). This is the first claim. By Lemma~\ref{le:six} for the distance \(\varpi/4\) and by \(Z_{\omega^\lambda}(y)\ge\varpi_1\), exactly two clusters of \(\sB(y,\varpi_1)\setminus\{y\}\) next to \(y\) reach distance \(\varpi/4\), and these two reach distance \(\varpi_1-\eta\). They can be parts of one \(\lambda\)-cluster. This is the second claim.

Let \(\cK\) be the component of \(\{V<V_y\}\) that contains one of these two \(\lambda\)-clusters, \(\mathcal W\). The neighbour of \(y\) in \(\mathcal W\) has label \(\le\lambda\), so the site \(y^*\) of Lemma~\ref{le:cut} has \(V_{y^*}\le\lambda\). Suppose that the \(\lambda\)-cluster of \(y^*\) stays within distance \(\varsigma_1/2\) of \(y\). Let \(\sigma_0\) be \(\omega^\lambda\) in \(\sB(y,3\varsigma_1/4)\) and \(\{V<V_y\}\) outside. In \(\sigma_0\) the cluster of \(y^*\) is its \(\lambda\)-cluster. In \(\{V<V_y\}\) it is \(\cK\), which reaches distance \(\varpi_1-\eta>\varsigma_1\) from \(y\). Change \(\sigma_0\) into \(\{V<V_y\}\) in \(\sB(y,3\varsigma_1/4)\), site by site. Sites with labels in \((\lambda,V_y)\) are opened. Let \(x\) be the first site after whose change \(y^*\) is joined to \(\partial\sB(y,\varsigma_1)\), and \(d=|x-y|\le3\varsigma_1/4\). \(x\ne y\), as \(y\) is closed in both configurations. \(x\) has an open arm to \(y^*\), an open arm to \(\partial\sB(y,\varsigma_1)\), of length \(\ge\varsigma_1/4\ge d/3\), and before the change it lies on a closed circuit around the cluster of \(y^*\). This circuit surrounds \(y^*\), which is a neighbour of \(y\). So it contains a point at distance \(\ge d-2\eta\) from \(x\), which cuts it into two closed arms from \(x\). So \(Z(x)\ge d/3-2\eta\ge d/4\) for a configuration of \(\Omega_{L'}\), or \(d\le30\eta\). This is (S2)\(_{\varpi_1,\varsigma_1}\).
\end{proof}

\subsection{Tree paths between large clusters}

\begin{lemma}\label{le:pathT}
On \(\Tr\) w.h.p. the following holds. Let \(\mathcal C\ne\mathcal C'\) be \(\lambda\)-clusters of diameter \(\ge\varrho\) that meet \(D_{R_2+10}\), \(\pi\) the tree path between them that has only its end points in \(\mathcal C\cup\mathcal C'\), and \(y\in\pi\) with \(V_y>\lambda\). Then
\begin{enumerate}[label=\textup{(\Alph*)}]
\item some \(\sigma\in\Omega_{|\lambda|\vee\lambda_2}\) has \(Z_\sigma(y)\ge\varrho/3\);
\item both neighbours of \(y\) on \(\pi\) are \(\lambda\)-open, and their \(\lambda\)-clusters reach distance \(\ge\varsigma_2/2\) from \(y\).
\end{enumerate}
So \(y\in\cM(\lambda,\lambda',\eps)\), the two \(\lambda\)-clusters that \(y\) joins in \(\mathbf G_\eta\) are those of its neighbours on \(\pi\), and \(\pi\) is the path of \(\MSF(\mathbf G_\eta)\) from \(\mathcal C\) to \(\mathcal C'\).
\end{lemma}

\begin{proof}
As in the proof of Lemma~\ref{le:path} all labels on \(\pi\) are \(\le\lambda_2\) and \(\pi\subset D_M\). We work outside (S1) with \(\varsigma=\varsigma_2\) and outside (S2)\(_{\varrho/3,\varsigma_2}\), for the window \(|\lambda|\vee\lambda_2\). We use induction over the sites \(y\in\pi\) with \(V_y>\lambda\) in decreasing order of \(V_y\). Let \(t=V_y\) and let \(z_1,\dots,z_m\) be the sites of \(\pi\) with label \(>t\), in the order of \(\pi\). (A) and (B) hold for them. Let \(\sigma=\{V<t\}\cup\{z_1,\dots,z_m\}\), which is in \(\Omega_{|\lambda|\vee\lambda_2}\). \(y\) is closed in \(\sigma\).

\emph{Pieces.} By (A) for the \(z_i\) and (S2), \(y\) is not a neighbour of a \(z_i\), and \(z_i\) and \(z_{i+1}\) are not neighbours. So \(\pi\) without \(z_1,\dots,z_m,y\) consists of \(m+2\) nonempty pieces, each in one component of \(\{V<t\}\). These components \(H_0,\dots,H_{m+1}\) are different, because by (T2) the tree path between two sites of one component stays in it. Each piece contains a neighbour of some \(z_i\), or the end point of \(\pi\) in \(\mathcal C\) or in \(\mathcal C'\). So by (B) for the \(z_i\), and since \(\mathcal C\) and \(\mathcal C'\) are contained in components of \(\{V<t\}\), each \(H_j\) has diameter \(\ge\varsigma_2/2-\eta\).

Let \(y\) be between \(H_k\) and \(H_{k+1}\). \emph{Left} are \(H_0,\dots,H_k\) and the \(z_i\) before \(y\), \emph{right} are the others. In \(\sigma\) the left part is connected and contains \(\mathcal C\), and the right part is connected and contains \(\mathcal C'\).

\emph{Left and right are not joined in \(\sigma\).} Different components of \(\{V<t\}\) are not neighbours. So a connection would contain one of the following.

(1) A left \(z_i\) and a right \(z_j\) that are neighbours. This is excluded by (A) and (S2).

(2) A left \(H_i\) next to a right \(z_j\), or a right \(H_i\) next to a left \(z_j\). The two neighbours of \(z_j\) on \(\pi\) are in two components on the side of \(z_j\), and by (B) these reach distance \(\ge\varsigma_2/2\) from \(z_j\). \(H_i\) is a third component next to \(z_j\), of diameter \(\ge\varsigma_2/2-\eta\), so it reaches distance \(\ge\varsigma_2/5\). Three different open clusters of \(\{V<t\}\) next to \(z_j\) that reach distance \(\varsigma_2/5\) give six alternating arms from \(z_j\) to distance \(\varsigma_2/10\). This is excluded by (S1).

(3) A component \(H\) of \(\{V<t\}\) that is not visited by \(\pi\) and is next to a left \(z_i\) and to a right \(z_j\). By (A) and (S2) \(|z_i-z_j|>\varsigma_2\). So \(H\) reaches distance \(\ge\varsigma_2-\eta\) from \(z_i\). With the two components next to \(z_i\) on \(\pi\) these are three. This is excluded by (S1).

\emph{(A) for \(y\).} So the neighbours of \(y\) on \(\pi\) are in two different clusters of \(\sigma\), one containing \(\mathcal C\) and one containing \(\mathcal C'\). Both have diameter \(\ge\varrho\), so they reach distance \(\ge\varrho/2-\eta\) from \(y\). So \(Z_\sigma(y)\ge\varrho/3\).

\emph{(B) for \(y\).} Let \(y'\) be a neighbour of \(y\) on \(\pi\), say on the left. If \(V_{y'}>\lambda\), then \(y'\in X\) and \(|y-y'|\le\eta\), which is excluded by (A) for \(y\) and (S2). So \(V_{y'}\le\lambda\). Suppose that the \(\lambda\)-cluster of \(y'\) stays within distance \(\varsigma_2/2\) of \(y\). Let \(\sigma_0\) be \(\omega^\lambda\) in \(\sB(y,3\varsigma_2/4)\) and \(\sigma\) outside. In \(\sigma_0\) the cluster of \(y'\) is its \(\lambda\)-cluster. In \(\sigma\) it contains \(\mathcal C\), so it reaches \(\partial\sB(y,\varsigma_2)\), as \(\varrho\ge20\varsigma_2\). Change \(\sigma_0\) into \(\sigma\) in \(\sB(y,3\varsigma_2/4)\). Sites of \(X\) are opened, and not \(y\). As in the proof of Lemma~\ref{le:rings} there is a site \(x\ne y\) in \(X\), \(d=|x-y|\le3\varsigma_2/4\), with \(Z(x)\ge d/4\) for a configuration of \(\Omega_{|\lambda|\vee\lambda_2}\), or \(d\le30\eta\). With (A) for \(y\) this is excluded by (S2). This proves (B) and ends the induction.

\emph{Consequences.} By (A) and the choice of \(r_1\), \(Z_{\omega^0}(y)\ge r_1\ge3\eps\), so \(y\in P^\eps(\omega^0)\), and \(\lambda<V_y\le\lambda_2\le\lambda'\). The \(\lambda\)-clusters of the two neighbours of \(y\) on \(\pi\) are different by (T2), and they reach distance \(\varsigma_2/2\ge\varpi/4\). So they are the two \(\lambda\)-clusters that \(y\) joins in \(\mathbf G_\eta\), and \(\pi\) is a path in \(\mathbf G_\eta\). If \(y\) were the maximum of a cycle of \(\mathbf G_\eta\), its two neighbours on \(\pi\) would be joined in \(\{V<V_y\}\), as each mark on the cycle is next to both \(\lambda\)-clusters that it joins. By (T2) the tree path between them would avoid \(y\), a contradiction. So all marks of \(\pi\) are in \(\MSF(\mathbf G_\eta)\).
\end{proof}

\emph{Remark.} Of \(\varrho\) the proof uses only that \(\varrho\ge20\varsigma_2\) and that \(\lambda\)-clusters of diameter \(\ge\varrho\) meet the net \(\mathcal N\). So it works for every \(\varrho>0\), if \(\lambda_2\), \(r_1\) and \(\varsigma_2\) are chosen after \(\varrho\). All arm events in it are considered in small squares, so it also works on the torus, for which Lemma~4.6 of \cite{GPSmst} is stated. There the importance of a mark is taken in \(\omega^\lambda\) and not in \(\omega^0\). This makes no difference: by (A) and Lemma~\ref{le:importance} with \(\sigma''=\omega^\lambda\) also \(Z_{\omega^\lambda}(y)\ge r_1\).

\subsection{End of the proof on \texorpdfstring{\(\Tr\)}{T}}

Step 5 is the same. A path of \(\cT^1\) that crosses \(O_z\) shares a site with it. If this site is \(\lambda\)-open, it is in a \(\lambda\)-cluster of diameter \(\ge\varrho\) on the path. If it is a mark \(y\) on the path, the \(\lambda\)-clusters that \(y\) joins are on the path and have diameter \(\ge\varrho\) by Lemma~\ref{le:rings}. The same remark applies to Step 7. In Step 6(b), if \(a_i\) is a mark, replace it by the site \(y^*\) of Lemma~\ref{le:rings}. The tree path from \(a_i\) to \(y^*\) is one edge, so this costs \(2\eta\).

In Step 6(c) each site \(y\in T^a\) with \(V_y>\lambda\) is a mark and has exactly two neighbours in \(T^a\). It has at least two, since now \(a_i\in\omega^\lambda\). If it had three, there would be three leaves \(a_i\) whose paths to \(y\) arrive through three different neighbours of \(y\). By (B), applied to the three tree paths between the \(\lambda\)-clusters \(\mathcal C_i\) of these leaves, the \(\lambda\)-clusters of the three neighbours reach distance \(\varsigma_2/2\) from \(y\), and they are different by (T2). This is excluded by (S1). So the collapse gives a subtree of \(\cT_\eta\). This proves Proposition~\ref{pr:compare} on \(\Tr\). \qed
\section{Proof of Theorem~\ref{th:tree}}\label{sec:end}

\begin{lemma}\label{le:polish}
\(\Omega_c=\{F\in\Omega:\text{all }F^{(\ell)}\text{ are compact}\}\) is a Polish space. \(F_\eta\) and \(\mathsf F\) are in \(\Omega_c\), and \(\MST_\eta\in\Omega_c\) almost surely.
\end{lemma}

\begin{proof}
A Hausdorff limit of totally bounded closed sets in a complete space is totally bounded. So \(\Omega_c\) is closed in \(\Omega\), hence complete. The space of trees with \(\ell\) leaves is separable, and the finite subsets of a countable dense set are dense in its compact subsets. So \(\Omega_c\) is separable. For \(F_\eta\) and \(\mathsf F\) the sets \(F^{(\ell)}\) are finite. For \(\MST_\eta\) fix \(\eta\) and \(\delta>0\), and choose \(R\) with \(C/R\le\delta\). By the proof of Lemma~\ref{le:circuits} almost surely all tree paths between points of \(D_{R+1}\) stay in a finite box. As in Step 6(a) of Section~\ref{sec:compare} each \(T(x_1,\dots,x_\ell)\) is within \(C\ell\delta\) of a tree \(T(x_1',\dots,x_\ell')\) with \(x_i'\in D_{R+1}\), or of the constant tree at \(\infty\). These are finitely many trees. So \(\MST_\eta^{(\ell)}\) is totally bounded.
\end{proof}

The space \(\Omega\) itself is not separable, contrary to a remark in \cite[Section~2.1]{GPSmst}, because its elements may contain closed sets which are not compact. This has no consequences, as all families that occur lie in \(\Omega_c\).

\begin{proof}[Proof of Theorem~\ref{th:tree}]
Let \(\nu>0\). Choose the parameters in this order, so that \((M,\lambda,\lambda',\eps,\varpi)\) satisfies \eqref{eq:params} on \(\Z^2\) and \((M,\kappa\lambda,\kappa\lambda',\eps,\varpi)\) satisfies \eqref{eq:params} on \(\Tr\). This is possible, since each condition in \eqref{eq:params} is one-sided and depends on earlier choices only. The scales in the proof of Proposition~\ref{pr:function}, with \(\alpha=\nu/10\), and the number \(s'\) can be taken the same for both lattices. Then the triples and the rule of Proposition~\ref{pr:function} are the same for \(\Z^2\) with \((\lambda,\lambda')\) and for \(\Tr\) with \((\kappa\lambda,\kappa\lambda')\), since the rule uses \(\lambda\) and \(\lambda'\) only through the comparisons.

By Lemma~\ref{le:poisson} the limiting data of \(\Z^2\) in the window \(L\) have the law of the data of \(\Tr\) in the window \(\kappa L\) with all times divided by \(\kappa\), as in the proof of Theorem~\ref{th:main}. The rule depends on the times only through their order and these comparisons. So the law of \(\mathsf F\) for \(\Z^2\) with the parameters \((M,\lambda,\lambda',\eps,\varpi)\) equals the one for \(\Tr\) with \((M,\kappa\lambda,\kappa\lambda',\eps,\varpi)\). By Propositions \ref{pr:compare} and \ref{pr:function} the laws of \(\MST_\eta\) on \(\eta\Z^2\) and of \(\MST_{\eta'}\) on \(\eta'\Tr\) are at Prokhorov distance \(\le5\nu+o(1)\) from this law, as \(\eta,\eta'\to0\).

So both families of laws on \(\Omega_c\) are Cauchy for the Prokhorov distance. As \(\Omega_c\) is Polish, they converge, and the two limits agree. This gives convergence in law in \(\Omega\).
\end{proof}

\section{Remarks}

\emph{Properties of the limit tree.} The limit on \(\Z^2\) is the limit on \(\Tr\). So the rotation invariance and the geometric properties proved in \cite{GPSmst}, for example that all degrees are at most \(4\), hold for it. We quote them. Their proofs use Lemma~4.6 there, with the additional step of Section~\ref{sec:onT}.

\emph{What is not covered.} We give no rates of convergence, since the convergence of the loops in \cite{OAI} comes without one. We do not treat tori or invasion percolation, for which \cite{GPSmst} has results on \(\Tr\), or domains with boundary conditions. We use that the critical configuration is a product measure, in the form of Reimer's inequality and of the independence of the changed elements. So the argument does not apply to random-cluster models with \(q\ne1\).

\emph{Other lattices.} The proof uses the following properties of \(\Z^2\): the convergence of the critical loops to \(\mathrm{CLE}_6\), the critical arm estimates (E1)--(E5) and \eqref{eq:upper4} with the separation of arms, self-duality, and the symmetry of Section~\ref{sec:switch}, which replaces the exchange of colours on \(\Tr\). We make no claim for other lattices.

\section*{AI assistance}
AI tools were used to develop the proofs, search the literature, run numerical checks of Lemmas \ref{le:chords} and \ref{le:graph} and of the constant \(\kappa\), carry out separate informal checks of the arguments and of the parts of \cite{OAI} used here, and draft the manuscript. These checks do not constitute peer review or formal verification.

\end{document}